\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,xcolor,enumitem}
\usepackage[hmargin=22.5mm,vmargin=21mm,headheight=14pt]{geometry}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{dthm}{Theorem}

\theoremstyle{definition}
\newtheorem*{holhyp}{Hypothesis (Hol)}
\newcommand{\Hol}{\textup{(Hol)}}
\newcommand{\cK}{\mathcal K}
\newcommand{\cN}{\mathcal N}
\newcommand{\Dt}{\widetilde D}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\reg}{\mathrm{reg}}
\allowdisplaybreaks[1]
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\F}{\mathbf F}
\newcommand{\A}{\mathbf A}
\newcommand{\OO}{\mathcal O}
\newcommand{\bQ}{\overline{\Q}}
\newcommand{\bF}{\overline{\F}}
\newcommand{\eps}{\varepsilon}
\newcommand{\rb}{\overline r}
\newcommand{\Nm}{\mathrm N}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\disc}{\mathfrak d}

\newcommand{\hex}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}

\newcommand{\qq}{\mathfrak q}
\newcommand{\bb}{\mathfrak b}
\newcommand{\mm}{\mathfrak m}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\ordv}{\operatorname{ord}}
\newcommand{\Mat}{\mathrm M}
\newcommand{\PGL}{\mathrm{PGL}}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\cD}{\mathcal D}
\newcommand{\cC}{\mathcal C}

\newcommand{\cP}{\mathcal P}

\newcommand{\wt}{\mathbf a}
\newcommand{\St}{\mathrm{St}}
\newcommand{\Sym}{\operatorname{Sym}}

\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\PS}{\mathrm{PS}}
\newcommand{\SC}{\mathrm{SC}}

\newcommand{\la}{\mathfrak l}
\newcommand{\ccf}{c_{\boldsymbol 4}}
\newcommand{\vfour}{\boldsymbol 4}
\newcommand{\bfz}{\boldsymbol 0}

\newcommand{\Fr}{\F_r}

\newcommand{\G}{\mathcal G}
\newcommand{\cS}{\mathcal S}

\newcommand{\ad}{\operatorname{ad}}
\newcommand{\Sp}{\operatorname{Spec}}
\newcommand{\eis}{\mathfrak e}
\newcommand{\m}{\mathfrak m}

\newcommand{\Tot}{\mathbf T}

\newcommand{\cts}{\mathrm{cts}}

\newcommand{\coker}{\operatorname{coker}}
\newcommand{\cdim}{\operatorname{cdim}}
\newcommand{\red}{\mathrm{red}}
\newcommand{\mP}{\mathfrak m_P}

\begin{document}
\begin{center}
{\Large\bfseries Serre modularity over totally real fields}\\[8pt]
{\large Lassina Demb\'el\'e$^{1}$,\quad Luis V. Dieulefait$^{2}$,\quad Nuno Freitas$^{3}$,\quad Ariel Pacetti$^{4}$}\\[6pt]
{\small
$^{1}$Department of Mathematics, King's College London, Strand, London WC2R 2LS, United Kingdom\\[1pt]
$^{2}$Departament de Matem\`atiques i Inform\`atica, Universitat de Barcelona, 08007 Barcelona, Spain\\
\hspace*{1em}and Centre de Recerca Matem\`atica (CRM), 08193 Bellaterra, Spain\\[1pt]
$^{3}$Instituto de Ciencias Matem\'aticas (ICMAT--CSIC), 28049 Madrid, Spain\\[1pt]
$^{4}$CIDMA, Departamento de Matem\'atica, Universidade de Aveiro, 3810-193 Aveiro, Portugal\\[3pt]
\texttt{lassina.dembele@kcl.ac.uk}\quad \texttt{ldieulefait@ub.edu}\\[1pt]
\texttt{nuno.freitas@icmat.es}\quad \texttt{apacetti@ua.pt}
}\\[5pt]
\end{center}

\begin{abstract}
We reduce weak Serre modularity over totally real fields to descent
for strongly irreducible two-dimensional Tate factors with cyclotomic
determinant. We keep the field of modularity fixed while varying
a tame type at a single auxiliary place. Comparing adjacent weights
determines each trace up to a defect in parallel weight two. Modulo
the auxiliary prime the defect is a signed sum over reducible
residues. A cyclotomic modularity lifting theorem makes every defect
zero, whereas a Fourier summation formula forces a nonzero defect
in any counterexample. The only analytic hypothesis on the systems
is entireness of their untwisted completed standard $L$-functions.
We deduce it from the prime estimates of Goel and give independent
restrictions on possible poles by the method of Heilbronn and Stark.
\end{abstract}
\title[]{}
\maketitle

\section{Introduction}

For a number field $K$ write $G_K$ for its absolute Galois group.
We use arithmetic Frobenius on Tate modules and give the cyclotomic
character $\eps_p$ Hodge--Tate weight $-1$. Put $\omega_p=\bar\eps_p$.
Modularity refers to regular algebraic cuspidal Hilbert eigenforms,
with the corresponding Tate normalization. The weak form of Serre's
conjecture leaves the weight and level of the witness unrestricted.

\begin{thm}[Weak Serre modularity]\label{main}
Assume \Hol\ below. Let $K$ be a totally real field and $p_0$ a prime.
Every continuous absolutely irreducible representation
\[
               \overline r:G_K\longrightarrow\GL_2(\bF_{p_0})
\]
with determinant $-1$ on every real conjugation occurs on reduction
of a regular algebraic cuspidal Hilbert eigenform over $K$.
\end{thm}

At two the condition at the real places is vacuous. Our main
argument proves a descent theorem in characteristic zero.
For a totally real field $F$, let $\cK(F)$ consist of continuous
two-dimensional representations $V$ of $G_F$ over $\bQ_p$, for
any prime $p$, which are strongly irreducible, have determinant
$\eps_p$ and occur in $V_p(B)\otimes_{\Q_p}\bQ_p$ for an abelian
variety $B/F$. Strong irreducibility means absolute irreducibility
on every open subgroup. Potential modularity means modularity over
a finite totally real Galois extension.

\begin{dthm}[Descent]\label{desc}
Assume \Hol. Let $T/F$ be a finite Galois extension of totally real
fields and let $V\in\cK(F)$. If $V|_{G_T}$ is modular, then $V$
is modular over $F$.
\end{dthm}

\begin{holhyp}
For every totally real field $F$ and every potentially modular
$V\in\cK(F)$ the untwisted completed standard function $\Lambda(s,V)$
in unitary normalization is entire.
\end{holhyp}

The completion includes the conductor and the factors at infinity.
At a good place $v$ the two parameters are the Frobenius eigenvalues
divided by $\sqrt{\Nm v}$. Brauer induction gives the meromorphic
functional equation independently of \Hol. Once the function is
entire it also gives finite order and the required strip bounds.

\begin{prop}[Analytic input]\label{goel}
The estimates of \cite[Proposition~2.1 and Corollary~2.3]{Go}
imply \Hol.
\end{prop}

Appendix~\ref{app:A} proves Proposition~\ref{goel}. Thus the two
theorems apply on invoking those estimates. Their only use in the
descent argument is through \Hol. In fact we use entireness just
for the weight-two systems in the collections $\cC(q)$ of
Section~\ref{finish}.

\begin{cor}[Base change]\label{basechange}
Assume \Hol. For every finite extension $F'/F$ of totally real
fields and every $V\in\cK(F)$, the restriction $V|_{G_{F'}}$ is
modular over $F'$.
\end{cor}
\begin{proof}
Restriction carries $\cK(F)$ into $\cK(F')$ by base change of the
abelian variety. If the restriction is potentially modular, apply
Theorem~\ref{desc} over $F'$. The potential modularity needed here
is automatic by Proposition~\ref{auto-potential} below.
\end{proof}

\subsection{The four inputs}
\begin{itemize}[leftmargin=3.5em,align=left,font=\normalfont\bfseries]
\item[(A1)] Proposition~\ref{A:main} produces a nonmodular,
potentially modular Tate factor from a counterexample to
weak Serre modularity. This arithmetic reduction is independent of
the analytic hypothesis.
\item[(A2)] Hypothesis \Hol\ enters the summation formula in
Lemma~\ref{F:fe}. The location of zeros and holomorphy of twists
play no role in the deduction of descent.
\item[(B)] Theorems~\ref{B:bound}, \ref{B:brauer}, \ref{B:grid}
and Corollary~\ref{B:local} compare traces for nonsoluble residual
images over the field of modularity. The comparisons at primes
$p\ge7$ allow arbitrary ramification in the base field.
The comparison by residual class used to remove the auxiliary type
is needed only at split primes.
\item[(C)] The base case in Section~\ref{basecase} is the weight-two
case of Corollary~\ref{C:anylevel}. We apply it only to systems
with the first principal series or cuspidal auxiliary type,
after a fixed abelian restriction and a quadratic twist.
\end{itemize}

The external inputs include the prescribed lift theorem of Emerton,
Gee, Pan and Zhu \cite{egpz}, lifting at split primes by Tung
\cite{todd}, potential modularity results of Snowden \cite{sno},
and the lifting and patching results of \cite{mf,gem}. We use the
recent preprints as cited theorems. The analytic estimate of Goel
builds on work of OpenAI and Chen.

\subsection{Plan of the descent}
A counterexample of minimal Galois degree has a nonabelian simple
group. We preserve that group through the preparation of a family
over a soluble extension of the base. We count systems modular over
the fixed upper field but nonmodular over the base field. A
congruence at a prime where the residual image remains nonsoluble
over the upper field preserves both properties, subject to the
lifting hypotheses in Section~\ref{prep}. We call such congruences
safe links.

In Section~\ref{chains} we impose a regular tame type at one place
$\la_i$ above a varying prime $r$. Its large order controls the
images at the other coefficient primes. At $r$ the difference
between a cuspidal type and a principal series type is a difference
of adjacent weights. Two such differences determine all the
traces except at the single weight index $\bfz$. We measure the
missing value by a defect $\delta_f$. For the counting test it
is a second difference of three ordinary counts.

The rest of the proof gives opposite conclusions about this defect.
The base case excludes reducible reductions in the two families
that can contribute to it. Independently, the scalar coefficient
in Section~\ref{four} and the two Fourier tests of
Section~\ref{F:tests} force a nonzero defect if the initial family
is nonempty. This gives contact with Eisenstein in the precise
sense of a reducible semisimplification. Section~\ref{conclude}
combines the two conclusions.

\section{Reduction to the descent theorem}\label{reduction}
Let $K$ be totally real, let $p=p_0$ and let $\rb$ be as in
Theorem~\ref{main}. We first give the arithmetic reduction (A1).

\begin{defn}\label{A:def:pair}
Let $F$ be totally real. Consider an abelian variety $A/F$ and a
totally real field $E$ acting by $F$-endomorphisms up to isogeny.
We require
\[
 E=\End^0_F(A),\qquad [E:\Q]=\dim A,
\]
with $E$ fixed pointwise by Rosati. Choose an embedding
$\lambda:E\hookrightarrow\bQ_p$ and write
$V=V_p(A)\otimes_{E\otimes\Q_p,\lambda}\bQ_p$.
We consider the pairs $(A,\lambda)$ for which $V$ is strongly
irreducible and becomes modular over a totally real Galois extension.
The polarization pairs each plane with itself nondegenerately,
by self-adjointness, so every plane has determinant $\eps_p$.
Strong irreducibility means absolute irreducibility on every open
subgroup. We fix a coefficient isomorphism $\bQ_p\simeq\C$.
\end{defn}

\begin{prop}[Reduction to descent]\label{A:main}
If weak Serre modularity fails over $K$ in characteristic $p$, there
are a totally real cyclic extension $F/K$ and a pair as in
Definition~\ref{A:def:pair} over $F$ for which $V\in\cK(F)$ is
nonmodular and has a discrete series parameter at some finite place
away from $p$. One can take $[F:K]$ a power of two, possibly one,
and $F=K$ if $p=2$. In particular Theorem~\ref{desc} implies
Theorem~\ref{main}.
\end{prop}

The proof first constructs a lift with a prescribed discrete series
place. Restriction of scalars then realizes the lift with cyclotomic
determinant as a plane of an abelian variety over $F$.

\subsection{A finite discrete series place}\label{A:sec:local}

The need for an extra place arises when one realizes a Hilbert
eigenform in the first cohomology of a Shimura curve. It is convenient
to arrange the place before passing to a field of potential modularity.
We first treat the local issue peculiar to residual characteristic two.

\begin{lem}\label{A:lem:aux}
Let $L$ be a nonarchimedean local field of odd residue cardinality
$q\equiv-1\bmod 4$. An unramified representation
$G_L\to\SL_2(\bF_2)$ whose Frobenius has square one admits a lift
with determinant $\eps_2$, finite inertia, and irreducible Weil
representation. It remains irreducible over every unramified
extension of odd degree.
\end{lem}
\begin{proof}
Let $\tau$ generate the pro-two part of tame inertia and let $\Phi$
be an arithmetic Frobenius. Choose $i^2=-1$ and $a^2=-q$. Put
\[
         T=\begin{pmatrix}i&0\\0&-i\end{pmatrix},
 \qquad  P=a\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The rule $\tau\mapsto T$, $\Phi\mapsto P$ respects
$PTP^{-1}=T^{-1}=T^q$ and the determinants. Kill wild inertia and
the other tame factors. The image is bounded and the map extends
continuously. Frobenius exchanges the two inertia lines, as does
each of its odd powers.

In the displayed basis $T$ becomes scalar modulo the maximal ideal,
whereas $P$ becomes a nontrivial involution. This gives one of the
two possible residual conjugacy classes. For the other, choose $b$
with $0<v_2(b)<1$, enlarge the coefficient field accordingly, and
take the basis $e_1+e_2,b e_2$. In this basis the matrices are
\[
       \begin{pmatrix}i&0\\-2i/b&-i\end{pmatrix},
       \qquad a\begin{pmatrix}1&b\\0&-1\end{pmatrix}.
\]
Both preserve the indicated lattice and both reduce to the identity.
Thus we lift the actual unramified representation, including its
extension class.
\end{proof}

\begin{lem}\label{A:lem:dyadic}
For any finite extension $L/\Q_2$, a continuous
$G_L\to\SL_2(\bF_2)$ admits a potentially Barsotti--Tate lift
of determinant $\eps_2$.
\end{lem}
\begin{proof}
For reducible residue use \cite[Lemma~3.2]{sq}, with the sign of
the weights converted to our convention. More explicitly, on the
chosen residual line write the character as $\bar\mu$. The quotient
has character $\bar\mu^{-1}$. Multiply the Teichm\"uller lift of
$\bar\mu$ by a character of two-power order greater than two on
inertia. Such characters exist by local class field theory on the
free part of the principal units. The resulting weight-zero
character $\mu$ has $\mu^2$ nontrivial on inertia. The cited
extension lemma adjusts the unramified part of $\mu$ so that the
given extension lifts with characters $\eps_2\mu$ and $\mu^{-1}$.

We spell out the crystallinity check in this application of the
lemma. For the adjusted character put $D=\bQ_2(\eps_2\mu^2)$.
Over $L$ one has $H^0(L,D)=H^2(L,D)=0$, the second by duality
and the condition on inertia. Euler characteristic and the
Bloch--Kato dimension formula give
\[
      \dim H^1(L,D)=[L:\Q_2]=\dim H^1_f(L,D)
\]
since every weight is $-1$. A class in $H^1_f$ stays in $H^1_f$
on restriction, by its definition using $B_{\rm cris}$.
Over a field where $\mu$ becomes unramified the two characters
are crystalline, so this gives a crystalline extension. No
vanishing of $H^2$ over this last field is required.

For irreducible residue wild inertia acts trivially by normality.
The two tame eigenlines form an orbit of length two, since scalar
inertia would give a Frobenius-stable line. Thus the representation
is induced from a character of the unramified quadratic extension
$L'/L$. Choose a crystalline character of $G_{L'}$ with weights
$-1,0$ on the two extensions of every embedding of $L$, in either
order. Multiplication by the Teichm\"uller lift of the residual
discrepancy gives a potentially crystalline character lifting the
specified one. Induction has the required weights. The ratio of
$\eps_2$ to its determinant is a weight-zero character $\eta$
trivial on reduction.

There is a small point about correcting the determinant at two.
One need not take a square root of the ramified part of $\eta$.
Instead extend $\eta$, viewed by reciprocity as a character of
$L^\times$, to a character of $(L')^\times$ trivial on reduction.
For the units, factor through a finite quotient by a sufficiently
deep congruence subgroup of $(L')^\times$ and extend on the Sylow
two-subgroup using roots of unity of two-power order. Assign the
given value to the common uniformizer. The resulting character has
finite inertia. Multiplying the inducing character by it multiplies
the determinant by $\eta$, since transfer corresponds to the
inclusion $L^\times\hookrightarrow (L')^\times$.
\end{proof}

\begin{prop}\label{A:prop:lift}
Let $\rb$ be as in the main theorem, with nonsoluble image.
After a finite order twist of the residue there is a lift $r$ with
the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item It is finitely ramified, of parallel weight two, and
$\det r=\eps_p\nu$ with $\nu$ totally even of finite two-power
order, trivial for $p=2$.
\item It becomes modular over a totally real Galois extension of
$K$.
\item At a place $v\nmid p$ of $K$ split completely in the field of
$\nu$ it has a discrete series parameter.
\end{enumerate}
\end{prop}
\begin{proof}
Twist away the odd part of $\det\rb\,\bar\eps_p^{-1}$, using
invertibility of squaring on a group of odd order. Write $\nu$ for
the Teichm\"uller lift of the remaining character. Total oddness
gives total evenness of $\nu$. The image on $G_{K(\zeta_p)}$
remains nonsoluble since the quotient is abelian. It is absolutely
irreducible since a triangular group is soluble.

At $p=2$ prescribe the lifts of Lemma~\ref{A:lem:dyadic} above two
and of \cite[Lemma~3.1]{sq} at the odd ramified places. Choose
a fresh odd place $v$ by Chebotarev with Frobenius conjugate to
a real conjugation in the compositum of the residual field with
$K(i)$. We have $\Nm v\equiv-1\bmod4$, and we prescribe the lift
of Lemma~\ref{A:lem:aux}. Apply \cite[Theorem~4.2.1]{egpz} with
determinant $\eps_2$. We use components through the prescribed
points on which monodromy is zero, as in \cite[\S2.3]{sq}.
At $v$ the two characters of inertia are exchanged by Frobenius
on every such lift. Thus the parameter is irreducible. Potential
modularity follows from \cite[Proposition~2.5]{sq}, whose statement
is over an arbitrary totally real field and allows every distribution
of ordinary places above two. Its proof starts from an ordinary
residual witness and changes the pro-two Iwahori character precisely
at the places meant to be nonordinary, preserving the unit Hecke
eigenvalues at the other places. After a soluble extension the
residues above two are trivial and the two Barsotti--Tate lifts
have matching ordinary loci, as required in the last lifting step.

For $p$ odd, first suppose we are outside the exceptional case
of \cite[Definition~4.1.1]{egpz}. At the places of residual
ramification and those above $p$ choose the local points of
\cite[Propositions~7.7.1, 7.8.1 and \S7.9]{sno} with the indicated
determinant. The weight-two points are allowed to be potentially
semistable. To match the determinant, the ratio of
$\eps_p\nu$ to the initial local determinant has finite
$p$-power order. Twisting by its square root of $p$-power
order preserves the residue and gives the prescribed
determinant. Choose a new place $v$ by prescribing real conjugation
in the residual field with $\zeta_p$ adjoined. Then $\Nm v\equiv
-1\bmod p$, $\nu(v)=1$, and the eigenvalues on reduction are
$1,-1$. Take inertia
$\operatorname{diag}(\zeta_p,\zeta_p^{-1})$ and Frobenius
$\left(\begin{smallmatrix}0&-\Nm v\\1&0\end{smallmatrix}\right)$.
The tame relation holds and the reduction is the given unramified
representation. Apply \cite[Theorem~4.2.1]{egpz} again.
Irreducibility of the Weil representation follows as at two.

In the exceptional case use Lemma~\ref{A:lem:five} below. For every
odd $p$, apply \cite[Theorem~5.1.1]{sno} with the residual
and cyclotomic fields in the avoidance data. Over the resulting
totally real Galois extension we have a modular residual witness
of weight two and the cyclotomic restriction remains absolutely
irreducible. Apply \cite[Theorem~1.1]{KT} to the dual in its
weight convention. This proves \textup{(b)}. In the exceptional
case the last assertion of Lemma~\ref{A:lem:five} now gives
\textup{(c)}.
\end{proof}

\subsubsection{The exceptional image at five}

Here the local condition used to prove finiteness already supplies
the discrete series place. We spell out the change of base field
in the proof of \cite[Appendix~A]{SQold}, where the statement is
formulated over $\Q(\sqrt5)$.

\begin{lem}\label{A:lem:five}
Suppose $K$ is totally real, $p=5$, and the projective kernel
field $M/K$ of $\rb$ has group $S_5$ and contains $\zeta_5$.
With $\nu$ as in Proposition~\ref{A:prop:lift}, there is a finitely
ramified weight-two lift of determinant $\eps_5\nu$ and a place
$v\nmid5$ split in the field of $\nu$, at which the two Frobenius
eigenvalues have ratio $\Nm v$ or its inverse. Once the lift is
potentially modular its parameter there is special.
\end{lem}
\begin{proof}
The maximal abelian quotient of $S_5$ has order two. Thus
$K(\zeta_5)$ is precisely its sign field and is totally imaginary.
In particular $M$ is disjoint from every totally real Galois
extension of $K$. This is the field-theoretic property of
$\Q(\sqrt5)$ used in \cite[Proposition~A.2]{SQold}.

Choose the original local quotients at the primes above five and
the ramification of $\rb$ as in that proof, using
\cite[Propositions~7.3.1, 7.4.1, 7.7.1, 7.8.1 and \S7.9]{sno}.
They are reduced and flat over the coefficient ring $\OO$.
The framed relative dimensions are three away from five and
$3+[K_w:\Q_5]$ at $w\mid5$. Fix local extensions killing the finite
inertial types and trivializing the residual restrictions. The
resulting conditions at five are ordinary semistable or nonordinary
Barsotti--Tate. Away from five they are unramified or in the
Steinberg closure. Real approximation and Krasner's lemma allow
us to include these extensions at every relevant completion of a
totally real Galois extension that also contains the field of $\nu$.

Over this field first obtain a weight-two residual witness by
\cite[Theorem~5.1.1]{sno}. Use \cite[Lemma~9.2]{KT} to arrange
ordinary Iwahori level at the designated ordinary places, spherical
nonordinary level at the remaining places above five, Steinberg at
the chosen places away from five and unramifiedness elsewhere.
Make one totally real quadratic extension split at the controlled
places. The resulting field $B$ has even degree both over $K$ and
over $\Q$. The set $R$ of Steinberg places away from five has even
cardinality. All these restrictions preserve the projective image by
applying disjointness to the totally real normal closure $B^g/K$.
Use duals in the convention of \cite{KT}. The central character is
unramified and trivial on reduction. Its inverse square root of
five-power order gives the required correction to central character
one.

Write $L$ for the linear kernel field of $\rb$, $G=\Gal(L/K)$ and
$Z$ for its scalar subgroup. Then $N=\Gal(L/(L\cap B^g))$ satisfies
$NZ=G$. Since $Z$ has order prime to five, every element of order
five in $G$ belongs to $N$. Choose one such element. Chebotarev gives
a fresh $v$ split in $B^g$ with this Frobenius. The actual residual
matrix is nontrivial unipotent, $\Nm v\equiv1\bmod5$, and $\nu(v)=1$.
At $v$ impose $D^{\mathrm{St}(\mathrm{uni})}$ of
\cite[Proposition~6.6]{KT}, in the dual convention. The set $V_2$
of places above $v$ on $B$ is nonempty and even. Take $V_1$ empty.

For clarity, the level raising here is the fixed unipotent
level raising in \cite[proof of Proposition~A.2]{SQold}. It uses
\cite[Lemma~5.2 and proof of Theorem~9.1]{KT} at the places of
$V_2$. The degeneracy and trace maps commute with the operators
at five. Localize at the ordinary eigenvalues there and at the
zero reductions of the spherical traces on the nonordinary side.
At the small-level auxiliary place $a$ of \cite[Lemma~7.1]{KT}
use the projector from $U_{11}(a)$ to $U_0(a)$ throughout
the argument of \cite[Lemma~4.13]{Th16}. Its denominator
$(\Nm a-1)^2$ is prime to five. The initial spherical vector
is fixed by this projector, and the level-raising maps at
the other places commute with it. A special representation there
would have residual squared trace divided by determinant equal to
$(1+\Nm a)^2/\Nm a$, excluded in that lemma. Correct the unramified
central character as above. These arguments require evenness of
$[B:\Q]$, $\#R$ and $\#V_2$, all arranged over $B$.

By \cite[Theorem~7.2]{KT} in its published numbering,
the prepared deformation ring surjects
with nilpotent kernel onto a finite algebra over the ordinary
Iwasawa algebra. The ring is Noetherian, so the filtration by powers
of the kernel gives finiteness also for the deformation ring. Its
classical weight-two specialization is therefore finite over $\OO$.
Restriction induces a map from this specialization to the global
ring over $K$ with the added condition at $v$. Indeed one checks the
restricted types on the original reduced flat \emph{local} rings
by density of their characteristic-zero points. The ordinary
condition at the classical character forgets the line
\cite[Proposition~5.13]{Th16}. Each restricted ordinary point
admits a line with trivial inertial character after dualizing.
There is no need to choose such a line on the original ring.
At $v$ the local fields are unchanged. This check precedes the passage to
global quotients and allows global torsion. Restriction is finite
by \cite[Lemma~6.3.1]{sno}.

Finally, with $m$ controlled places including $v$, the completed
local tensor product has dimension $1+[K:\Q]+3m$. The presentation
in \cite[proof of Proposition~6.2.1]{sno} adds $r+m-1$ variables
and at most $r+[K:\Q]$ relations. Its invariant vanishing follows
from absolute irreducibility on $G_{K(\zeta_5)}$. Subtracting
$4m-1$ for the frames gives dimension at least one. As the global
ring is finite over $\OO$, it has a characteristic-zero point.
The condition at $v$ gives the asserted ratio. If the monodromy were
zero after potential modularity, purity at an unramified place
upstairs would give equal complex absolute values for positive
powers of these eigenvalues. Hence the monodromy is nonzero.
\end{proof}

\subsection{Real multiplication over the field of the determinant}

We descend a two-dimensional summand by restriction of scalars
and then determine the endomorphism algebra of a simple factor. The first
part of the argument is closely related to
\cite[Lemmas~9.4.3--9.4.4]{sno}.

\begin{lem}\label{A:lem:rm}
Let $F$ be totally real. Suppose that a strongly irreducible
representation $V$ of dimension two with determinant $\eps_p$
occurs in $V_p(B)\otimes_{\Q_p}\bQ_p$ for an abelian variety $B/F$.
Then there is a simple factor $A/F$ up to isogeny for which
$E=\End_F^0(A)$ is a totally real field of degree $\dim A$, fixed
by Rosati, and $V$ is the plane at one embedding of $E$.
\end{lem}
\begin{proof}
Choose an $F$-simple factor $A$ contributing $V$. Put
$D=\End_F^0(A)$ and initially write $E$ for its centre and
$h^2=[D:E]$. The algebra $D$ is a division algebra. Set
$H=H_1(A(\C),\Q)$ using one real embedding of $F$. By comparison
and Faltings' isogeny theorem, the commutant of $G_F$ after scalar
extension is
\[
             D\otimes_{\Q}\bQ_p
                  =\prod_{\sigma:E\hookrightarrow\bQ_p}
                                  M_h(\bQ_p).
\]
The representation is semisimple. The summand belonging to the
embedding giving $V$ therefore consists of $h$ copies of $V$.
As $H$ is an $E$-vector space, its rank over $E$ is $2h$.

Real conjugation commutes with $D$. On the specified summand it
has eigenvalues $1,-1$ with multiplicities $h,h$ by the determinant.
Thus the positive eigenspace on $H$ has dimension $h$ over $E$.
It is a nonzero vector space over $D$, so $h^2$ divides $h$.
Consequently $h=1$, $D=E$, and $[E:\Q]=\dim A$.

We justify that $E$ itself is totally real. At a good place
$v\nmid p$, the traces on the different planes are the images of one
element $a_v\in E$. Indeed composing Frobenius on the special fibre
with endomorphisms from an $E$-basis over $\Q$ gives rational traces,
and the trace pairing recovers $a_v$. Applying the same argument
to Frobenius squared gives the determinants in $E$. Since the
determinant on the specified plane is $q_v$, this is true on all
planes. The Weil bounds in their equality form give two eigenvalues
of modulus $\sqrt{q_v}$ and product $q_v$, so every conjugate of
$a_v$ is real.

The $a_v$ generate $E$. Otherwise two embeddings agreeing on the
subfield they generate would give isomorphic planes by Chebotarev
and semisimplicity. An intertwiner between the two summands
contradicts the displayed commutant. Hence $E$ is totally real.
The positive involution defined by any $F$-polarization fixes it
pointwise. Indeed on $E\otimes\R$ a permutation interchanging two
real factors violates positivity on their difference of idempotents.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{A:main}]
We can take the image of the counterexample nonsoluble. For odd $p$
the Fong--Swan theorem in the soluble case gives a totally odd
irreducible Artin lift. Apply automorphic induction or
Langlands--Tunnell as in \cite[proof of Theorem~2.5]{AKT}. At two
an irreducible soluble projective image is dihedral. Indeed
the exceptional soluble groups $A_4,S_4$ have a normal
four-group, and a normal two-subgroup would give a stable
line. Lift the inducing character by Teichm\"uller. At each
real place splitting in the inducing field, prescribe
opposite signs at the two real places above it, by a
quadratic twist of that character and weak approximation.
At a nonsplit real place conjugation exchanges the two
lines. This preserves the reduction and produces a totally
odd induction. In both cases the weight-one
witness yields a regular witness. We recall the argument
of \cite[proof of Lemma~2.2]{sq} since it also works at
ramified primes. For a sufficiently large even $k$ divisible
by $p-1$ use the level-one form of weight $k$ with trivial
character and expansion one modulo $p$ at all cusps
\cite[Theorem~8.10]{Sil}. In the unitary convention multiply
this form by $\Nm(\disc_K)^{-k/2}$, where $\disc_K$ is the
different, by \cite[Proposition~4.21(1)]{Sil}. Multiplication
by the resulting form preserves the normalized expansions
of the Artin newform on reduction, on each component.
The coefficients are integral by the Artin series and its
first ideal coefficient is one. The second term in the Hecke
formula at a good place $v\nmid p$ acquires the factor
$(\Nm v)^k$, equal to one on reduction. Hence the product
is a nonzero residual eigenform of regular weight $k+1$
in the cuspidal lattice. Lifting its eigensystem by
Deligne--Serre and using the unchanged residual determinant
gives the claim by Chebotarev.

Take the lift $r$ of Proposition~\ref{A:prop:lift}. It is strongly
irreducible. Indeed if the identity component of its algebraic
monodromy group acts by scalars, the projective image is finite,
contradicting the two distinct Hodge--Tate weights. Otherwise
reducibility on the identity component would supply two lines
permuted by the whole image, by reductivity and irreducibility.
The resulting soluble image is incompatible with its reduction.

Let $F=K^{\ker\nu}$ and put $V=r|_{G_F}$. The finite character
makes $F/K$ totally real cyclic of two-power degree and $V$ has
determinant $\eps_p$. Modularity over $F$ would imply modularity
over $K$ by cyclic descent for the given Galois representation
\cite[Lemma~2.2.2]{blggt}. A finite character twist would then
give a regular witness for the original residue. Thus $V$ is
nonmodular.

Choose a totally real Galois field $T/F$ of modularity of $V$,
using cyclic base change to include $F$ in the extension from
Proposition~\ref{A:prop:lift}. Strong irreducibility ensures
cuspidality. Let $w$ be one of the places of $F$ above the discrete
series place, and $D_w$ a decomposition group above it in $T/F$.
This group is soluble by the structure of finite local Galois
groups. Soluble descent gives modularity over $U=T^{D_w}$ with a
place having completion $F_w$. Thus the local parameter at this
place is still discrete series. Local--global compatibility and
\cite[Lemma~9.4.3]{sno} realize $V|_{G_U}$ in the Tate module of
an abelian variety $B'/U$. By induction $V$ occurs in the Tate
module of $\Res_{U/F}B'$. Lemma~\ref{A:lem:rm} gives the required
pair. If Theorem~\ref{desc} holds, its application to $V$ and
$T/F$ contradicts nonmodularity over $F$.
\end{proof}

\begin{prop}[Potential modularity of Tate factors]\label{auto-potential}
Every $V\in\cK(F)$ is potentially modular.
\end{prop}
\begin{proof}
Choose the simple factor $A$ and field $E$ of Lemma~\ref{A:lem:rm}.
The planes of $A$ at all embeddings of $E$ form a weakly compatible
system over $E$. Indeed the trace-pairing calculation in that lemma,
applied at each good place to Frobenius and its square, recovers
the same two coefficients in $E$ independently of the Tate prime.
The traces of the endomorphisms of the reduction used in the
calculation are independent of that prime. The planes are crystalline
at the places of good reduction above it and de Rham everywhere
above it. Their weights are $-1,0$ at every label, since the weights
of an abelian variety belong to $\{-1,0\}$ and the determinant is
cyclotomic. Each plane is absolutely irreducible by Faltings'
semisimplicity and the commutant calculation with $h=1$.
The determinant pairings give a totally odd polarization.
Thus \cite[Corollary~5.4.2]{blggt} supplies a totally real Galois
extension over which the system is automorphic.
\end{proof}

\section{A minimal counterexample and its field of modularity}\label{prep}

\subsection{Minimality over all base fields}
A triple $(F,T,V)$ consists of a finite totally real Galois
extension $T/F$ and a plane $V\in\cK(F)$ modular over $T$.
It is a counterexample to descent if $V$ is nonmodular over $F$.
If there is any counterexample, choose one minimizing $[T:F]$
over all triples, allowing both fields to vary.

\begin{prop}\label{minimal}
Let $(F,T,V)$ be minimal and put $G=\Gal(T/F)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every proper subgroup $H<G$, each plane in $\cK(T^H)$
which is modular over $T$ is modular over $T^H$. In particular
every plane in $\cK(F)$ modular over $T$ becomes modular over
each $M$ with $F\subsetneq M\subseteq T$.
\item The group $G$ is nonabelian simple.
\item For every soluble totally real Galois extension $F'/F$
one has $F'\cap T=F$ and $(F',TF',V|_{G_{F'}})$ is again
minimal with group $G$. This applies successively in a tower.
\end{enumerate}
\end{prop}
\begin{proof}
The first claim follows from $[T:T^H]=|H|<|G|$ and the stability
of $\cK$ under totally real restriction. If $1\ne N\lhd G$ is
proper, (i) gives modularity over $T^N$. The triple $(F,T^N,V)$
has smaller degree, contradicting minimality. The trivial group
is impossible. Soluble descent \cite[Lemma~2.2.2]{blggt} excludes
a cyclic group of prime order, since the determinant pairing gives
a polarization and the restriction stays irreducible.

The intersection in (iii) gives a soluble quotient of $G$ and
therefore equals $F$. Soluble base change over $T$ gives modularity
over $TF'$, while soluble descent over $F$ excludes modularity
over $F'$. The degree has not changed.
\end{proof}

\subsection{Preparation with the same Galois group}
A split special parameter at a finite place has nonzero monodromy
and semisimple characters $1,\eps_p$ in the Tate convention.

\begin{lem}\label{seed}
Starting with a minimal counterexample $(F_0,T_0,V)$, we can
choose the following data.

\begin{enumerate}[label=\textup{(\roman*)}]
\item A totally real soluble Galois extension $F/F_0$ with $d=[F:\Q]\ge2$ and a
finite set $S$ containing every place of $F$ above $2,3,5$
and every place above a rational prime $W\ge7$ split completely
in $F$. The set $S$ is a union of full sets of places
over rational primes. For every $p\ge7$ there is some
$w\in S$ with $p\nmid \Nm w(1+\Nm w)$.
\item A nonmodular regular strongly compatible system of
parallel weight two over $F$ with cyclotomic determinant,
split special at $S$ and good outside $S$.

\item The field $T=T_0F$ is a field of modularity of the new system
and $\Gal(T/F)\simeq\Gal(T_0/F_0)$. Its planes over $F$ give
minimal counterexamples with upper field $T$.
\end{enumerate}
\end{lem}
\begin{proof}
Use the compatible system of Proposition~\ref{auto-potential}
attached to $V$. Its algebraic monodromy group at the given
coefficient prime is connected. Indeed strong irreducibility
forces the derived group of the identity component to contain
$\SL_2$, and the determinant is infinite. Independence of component
groups \cite[Lemma~5.3.1]{blggt} then gives connected monodromy
at every coefficient place. Each member is absolutely irreducible,
hence stays so on every open subgroup. By compatibility all members
are modular over $T_0$.

Choose $h\ge7$ split completely in the normal closure of $T_0/\Q$,
good for the system, with the reduction $\rb$ of the $h$-adic member
absolutely irreducible on $G_{T_0(\zeta_h)}$. Apply
\cite[Proposition~5.3.2]{blggt} to the system over $T_0$.
Its density-one set meets the positive-density splitting set.
Write $F_0(\rb)$ for the fixed field of $\ker\rb$, and put
\[
                    \Omega=T_0 F_0(\rb,\zeta_h).
\]
Take all places above the rational primes below the ramification
of the system away from $h$, together with all places above
$2,3,5$. Choose a soluble totally real Galois extension $F/F_0$,
split above $h$ and linearly disjoint from $\Omega$ over $F_0$,
such that at all places over this set the residual restriction
is trivial and the norm is one modulo $h$. This is the soluble
preparation of \cite[\S4.1]{mf} with avoidance field $\Omega$.
At the prescribed finite places use the local extensions cutting
out the residual action and $\zeta_h$, which are soluble because
finite local Galois groups are soluble. At $h$ and at infinity
prescribe the trivial extension. If $F=\Q$ take a further real
quadratic extension split at the indicated places and disjoint
from $\Omega$.

By Proposition~\ref{minimal} the original plane remains nonmodular
over $F$ and is modular over $T=T_0F$. The prime $h$ splits
completely in $T$. Disjointness gives
$\Gal(F\Omega/F)\simeq\Gal(\Omega/F_0)$, identifying the subgroups
fixing $T(\zeta_h)$ and $T_0(\zeta_h)$. In particular
\[
                 \rb(G_{T(\zeta_h)})=\rb(G_{T_0(\zeta_h)}).
\]
The reduction over $F$ cannot be modular, since otherwise
\cite[Theorem~4.7]{todd} would make the original $h$-adic member
modular over $F$. In this and the following use of that theorem,
a twisting character occurs in the tensor product of two geometric
planes, one dualized. It is de Rham and finitely ramified, hence a
Tate power times a finite character by the unit theorem and class
field theory.

Choose a new $W\ge7$, different from $h$, split in the
normal closure over $\Q$ of the compositum of $F$, the
residual field and $\Q(\zeta_h)$. At a fixed $w_0\mid2$
we may require $W>1+\Nm w_0$ and $W\equiv1\bmod(1+\Nm w_0)$,
by adding a cyclotomic field. Add all places over $W$
to the previous finite set over $F$, obtaining $S$.
One of $w_0$ and a place over $W$ has the property
required in (i) for each $p\ge7$. At each $w\in S$ prescribe
the split special component. A point above the trivial local
residue has arithmetic Frobenius $\operatorname{diag}(\Nm w,1)$
and a generator of the pro-$h$ part of tame inertia acting by
$I+tE_{12}$, with $0\ne t\in h\Z_h$. The other inertia factors
act trivially. This satisfies the tame relation and selects a
component with generically nonzero monodromy. The determinant
fixes the two possible Frobenius traces $\pm(1+\Nm w)$ on the
special locus, so the chosen component has the positive sign.

At each place above $h$ take the semistable deformation problem
of weight two and trivial inertial type. Every component through
the original good point is crystalline. Indeed, on a component
with generically nonzero monodromy the Weil--Deligne relation
forces the two Frobenius eigenvalues to have ratio $h^{\pm1}$.
This closed condition on the characteristic polynomial would
hold at the good point, contrary to purity. Thus we can prescribe
a crystalline component in the sense of
\cite[Definition~2.1.2]{egpz}.

With determinant $\eps_h$ and no further ramification,
\cite[Theorem~4.2.1]{egpz} gives a lift $\rho_1$. Here the residue
is odd, the cyclotomic restriction is absolutely irreducible and
$h\ge7$. Its reduction excludes modularity over $F$. Over $T$
the original member supplies a modular residual witness. The
cyclotomic irreducibility just verified, splitting at $h$ and the
regular crystalline weights allow us to apply
\cite[Theorem~4.7]{todd} over $T$ to $\rho_1|_{G_T}$.
This proves modularity over the specified field $T$.

Purity over $T$ forces nonzero monodromy at every $w\in S$.
Otherwise the two unramified roots would have different absolute
values even after restriction. A potentially scalar representation
or an induction from a character cannot have such monodromy.
Thus $\rho_1$ is strongly irreducible and has connected monodromy.
Apply \cite[Lemma~2.6]{sq} in the dual convention to obtain the
strongly compatible system. Section~\ref{realization} puts its planes
in $\cK(F)$. Their nonmodularity over $F$ follows by compatibility,
and the degree is still minimal.
\end{proof}

Fix $F,S,T,W$ from the lemma. Let $L$ be the normal closure
of $T$ over $\Q$, and $F^g\subset L$ that of $F$. Both are
totally real. The prime $W$ splits completely in $F^g$.

\subsection{The universe of systems and safe links}\label{universe}

\begin{defn}
Put $\Sigma=\Hom(F,\bQ)$. The universe $\cN=\cN(F,T,S)$ consists
of regular strongly compatible rank-two systems over $F$ of
cyclotomic determinant, split special at $S$, modular over $T$
and nonmodular over $F$. Write $\cN_\wt$ for the systems of
labelled weights $-1-a_i,a_i$ for $\wt\in\Z_{\ge0}^\Sigma$.
In each test we impose good reduction outside $S$ except as
specified by the test.
\end{defn}

\begin{defn}
At a fixed coefficient embedding a prime $p\ge7$ outside the
rational primes below $S$ is \emph{safe} for a member if the
residual image on $G_T$ is nonsoluble. A safe link at $p$ is
a congruence between this member and a finitely ramified regular
de Rham representation of $G_F$ with determinant $\eps_p$.
A prime safe for all systems in a comparison is called admissible
for that comparison in Definition~\ref{B:good}.
\end{defn}

\begin{prop}[Closure under safe links]\label{closure}
If the other endpoint of a safe link is potentially modular, it
is nonmodular over $F$, modular over $T$ and belongs to a pure
compatible system. If it has the stated local conditions, that
system belongs to $\cN$. When $p$ splits completely in $T$, the
assumption of potential modularity can be omitted.
\end{prop}
\begin{proof}
This is Lemma~\ref{B:closure}. The same residual representation
prevents modularity over $F$ and gives a modular witness over $T$.
\end{proof}

\subsection{Counting and realization}\label{realization}
A good place
contributes the two unitary parameters multiplied by
$\sqrt{\Nm v}$ in the arithmetic polynomial. Count distinct
sets of good traces in $\bQ$, with distinct conjugates counted
separately. We write $D_f(H_\wt)$ for the sum of the products
of the indicated local traces, with
\[
         H_\wt=\prod_i h_{a_i}(X_i),\qquad
         h_a(2+u+u^{-1})=\sum_{j=-a}^a u^j .
\]
This notation includes the count with only good conditions
outside $S$, denoted by $D_1$. We will always specify any
extra ramified types. A compact test of exponent one is
understood to allow all systems with a vector fixed by the
kernel of reduction, weighted by the trace of the test.

For a fixed list of types the moments are algebraic in a
fixed number field. One can take the compositum of the
normal closure of $F$ and the fields of the types and test
coefficients. In fact conjugation permutes the weight labels,
conjugates the types and preserves both modularity over $T$
and nonmodularity over $F$. The spherical coefficients are
polynomials in the good traces. This observation allows us
to use individual types, keeping track of their conjugates
in the estimates of Section~\ref{B:interp}. We use the normalization
of Appendix~\ref{app:B} throughout.

Every member is strongly irreducible, by purity, regularity and
nonzero monodromy at $S$ as in Appendix~\ref{app:B}. In weight
$\bfz$ every system is realized as a Tate factor of a non-CM
abelian variety of $\GL_2$-type over $F$. Choose a special place
away from the given coefficient prime. It persists over $T$,
so the restricted plane occurs in the Tate module of a Hilbert
modular abelian variety by \cite[Lemma~9.4.3]{sno}. Frobenius
reciprocity puts the plane in the Tate module of its restriction
of scalars. Apply Lemma~\ref{A:lem:rm}. Nonzero monodromy
excludes CM. This also proves the realization used in
Lemma~\ref{seed}, whose argument up to this point supplies the
system independently of the count.

Consequently every weight-two member lies in $\cK(F)$ and becomes
modular over \emph{each} $M$ with $F\subsetneq M\subseteq T$ by
Proposition~\ref{minimal}. This applies to the whole collection
in the summation formula. In particular it would suffice to
establish \Hol\ for triples with a nonabelian simple group, a
split special place and modularity over all these intermediate
fields. Appendix~\ref{app:A} gives restrictions on poles in this
setting independently of the prime estimates.

\section{Safe chains in families}\label{chains}
We first add one auxiliary type and then remove it by a comparison
of counts in individual residual classes. This procedure compares
families of lifts at once. All arguments in this section are
independent of the residually reducible lifting theorem (C) and
of \Hol.

\subsection{The local tests}\label{marker}

Choose a fixed large rational prime $b$ and then arbitrarily
large rational primes $q$, distinct from $b$, split completely
in $F^g$ and outside the places in $S$. Fix $\bb\mid b$ and
$\qq\mid q$. For each $q$ we consider finitely many of the
following tests $f$.
\begin{itemize}
\item Outside $S$ take good conditions, with spherical
determinant shells at finitely many places.
\item Allow compact tests of exponent one at $\bb$ and $\qq$,
or positive Iwahori translations there.
\item At a fixed finite set disjoint from $S$ also allow the
special condition with both unramified signs, or a positive
Iwahori translation, in place of a spherical condition.
\end{itemize}
We use the last possibility for comparing spherical traces.
When computing these sums at a coefficient prime away
from the special place, we can separate the two signs.
At a place above the coefficient prime we use the sum.
Compact tests use trivial
central character. Their traces are linear combinations
of multiplicities of representations of the finite
projective linear group. All test coefficients are algebraic.

Write $\cP$ for the rational primes below the tests outside
$S$, including $b,q$ and the primes below every determinant
ideal under consideration. In particular every $p\in\cP$
is at least seven and is outside the rational primes below
$S$. We may enlarge $\cP$ by any finite set of rational
primes outside those below $S$.

\subsection{Choice of the auxiliary prime}\label{primechoice}

Let $E$ be the ray class field of $F$ for the modulus
$\bb\qq$ with no real places. This is a totally real abelian
extension of $F$. It will remove the square of a possible
residual character.

Let $U/F$ be the compositum of the quadratic extensions of
$F$ unramified outside the places over $\cP$ and infinity.
It is finite by finiteness of the class group and finite
generation of the group of units with the indicated primes
inverted. Take a normal closure of $LEU$ over $\Q$. Choose
arbitrarily large rational primes $r$ split completely in
this field, outside all the data, with
\begin{equation}\label{prchoice}
                  \ord_p(r^2-1)\le C\qquad (p\in\cP)
\end{equation}
for a fixed $C$. Indeed the split primes have positive
density. The union of the progressions $r\equiv\pm1\bmod p^{C+1}$
for the finitely many $p\in\cP$ has upper density at most
$\sum_{p\in\cP}2/\varphi(p^{C+1})$, which can be made smaller.
We always fix $b,q,\cP$ before $r$. In particular the field
$E$ may depend on $q$.

\subsection{The four types and two weight differences}\label{fourtypes}

Fix an embedding $\iota:\bQ\hookrightarrow\bQ_r$. For each
$i\in\Sigma$ let $\la_i$ be the place of $F$ defined by
$\iota i$. These are distinct, with residue field $\Fr$.
Write $m=(r-1)/2$ and let $\eta$ be the quadratic character
of the determinant on $\PGL_2(\Fr)$. For $k=1,2$ take the
following two irreducible representations of this group,
inflated to the maximal compact at $\la_i$. Use the
Teichm\"uller lift $[\,\cdot\,]$ and $\iota$ to specify
their characters.
\begin{itemize}
\item $\PS_k$ is the principal series induced from the
characters $x\mapsto[x]^k,[x]^{-k}$.
\item $\SC_k$ is the cuspidal representation with parameter
$x\mapsto[x/x^r]^k$ on $\F_{r^2}^\times/\Fr^\times$.
\end{itemize}
The two inertia characters have order
$(r-1)/\gcd(k,r-1)$ or $(r+1)/\gcd(k,r+1)$ respectively.
The types are regular for $r$ large. Each has multiplicity
one on the local representations with that type, by the
depth-zero inertial correspondence. For $\PS_k$ the
characters of inertia are preserved by Frobenius, and for
$\SC_k$ they are exchanged. Write $D_f^{i,\tau}$ for the
trace with this extra condition $\tau$ at $\la_i$, keeping
good conditions at all other places above $r$.

\begin{lem}\label{virtual}
Use $h_j$ also for the reduction of
$\Sym^{2j}\otimes\det^{-j}$ in the Grothendieck group
in characteristic $r$. In this group
\begin{equation}\label{identity}
      [\PS_k]=h_k+\eta h_{m-k},\qquad
      [\SC_k]=h_{k-1}+\eta h_{m-k}.
\end{equation}
In particular their difference in the order cuspidal
minus principal series is the polynomial $\Delta_k=h_{k-1}-h_k$.
One has
\begin{equation}\label{bez}
                 \Delta_1(X)^2+\Delta_2(X)=2 .
\end{equation}
\end{lem}
\begin{proof}
On a regular semisimple class let $z$ be the Teichm\"uller
eigenvalue ratio. By the character formulas of \cite{gre},
on a split class the principal series value is $z^k+z^{-k}$
and the cuspidal value is zero. On a nonsplit class the
principal series value is zero and the cuspidal value
is $-z^k-z^{-k}$. In the split case $\eta=z^m$ and
$z^{2m}=1$. Thus
\[
           h_{k-1}+\eta h_{m-k}
              =\sum_{j=1-k}^{2m-k}z^j=0 .
\]
In the nonsplit case $\eta=z^{m+1}$ and $z^{2m+2}=1$.
Now the same sum of characters omits exactly the exponents
$k,-k$ from a full period. Adding $z^k+z^{-k}$ gives
the principal series formula in both cases. At the identity
the dimensions are $r+1,r-1$ as required. This covers all
$r$-regular classes, including both involutions.
Finally $\Delta_k(2+z+z^{-1})=-(z^k+z^{-k})$, which gives
\eqref{bez}.
\end{proof}

\subsection{Control away from the auxiliary prime}\label{other}

We will use two different sets of coefficient primes.
The finite set $\cP$ includes the primes at which we need
a local trace comparison. A second set of positive density
will give finite support in the weights. Every assertion in
this subsection holds at every coefficient embedding.

We explain once how to pass from nonsolubility over $F$
to nonsolubility over $T$. A nontrivial normal subgroup of
a finite nonsoluble projective image in dimension two is
nonsoluble, as explained after the finiteness lemma for
the trace comparison. For each of the coefficient primes
different from $r$ used below, the added type has nontrivial
projective inertia on reduction, by \eqref{prchoice} for
$p\in\cP$ and by $\ell>r+1$ for the interpolation primes. Since $\la_i$ splits in
$T/F$, this inertia belongs to the projective image on
$G_T$. For coefficient prime $r$ itself, even without an
added type, projective inertia is nontrivial at every
place above $r$. Indeed its determinant is $\omega_r$
and a scalar inertia character would be Frobenius invariant,
of order dividing $r-1$, with square of order $r-1$.
Thus it suffices throughout to work over $F$.

\begin{lem}\label{fixedimages}
For all sufficiently large $r$ as above and all weights,
every system counted with any of the four extra types has
nonsoluble residual image at each $p\in\cP$.
\end{lem}
\begin{proof}
Fix $p$. At $\la=\la_i$ the projective inertia has order
tending to infinity on reduction at $p$, since reduction
removes just the $p$-part and \eqref{prchoice} bounds
that part. In the cuspidal case the reduction is irreducible
already at $\la$, by the exchange of the two lines.

In the principal series case, suppose there were a global
constituent of dimension one. Apply reciprocity to $2$.
At $\la$ the value of the character on $2$ has order tending
to infinity. Indeed the order of $2^k$ modulo $r$ tends to
infinity and its $p$-part is bounded. The same holds for
the inverse character. The other contributions have bounded
order. At a place above $p$ a residual character kills the
principal units, so its values on units have order dividing
the size of the residue field minus one. At any place $w$
over $2$ we have a split special condition, so the two
possible Frobenius values are $1,\Nm w$ in $\F_p^\times$.
Inertia acts trivially on a character there. At $\bb,\qq$
away from $p$ the orders on units divide $b^2-1,q^2-1$,
respectively, by the list of types with principal congruence
invariants. Other special places away from $p$ contribute
trivially on units. This contradicts the product formula.

For either type the order of projective inertia excludes
the exceptional small projective images. By Dickson's
classification the only possible soluble image left is
dihedral. In this case the representation is induced from
a character of a quadratic extension $K/F$. Projective
inertia at $\la$ is cyclic of order greater than two and
lies in the rotation group. At special places away from
$p$ the inertia is unipotent, so its image in the quadratic
quotient is also trivial. Consequently $K\subset U$. In
particular $\la$ splits in $K$, ruling out the cuspidal
case since Frobenius there would exchange the lines.

In the principal series case choose $w\in S$ with
$p\nmid \Nm w(1+\Nm w)$ as in Lemma~\ref{seed}. The
nonzero trace at $w$ forces $w$ to split in $K$, since the
trace of an induction vanishes off the inducing subgroup.
Write $\sigma$ for the involution of $K/F$ and choose an
element $u$ generating a positive power of one of the
primes over $w$. We can choose $u$ once for each of the
finitely many possible $K$. Apply reciprocity in $K$ to
the inducing character on $u$. At the two primes over
$\la$ its unit characters are inverse. Their joint
contribution has the order of the reduction, up to inversion,
of the $k$-th power of $u/\sigma u$ at one prime over
$\la$, with its $p$-part removed. This order tends to
infinity. Indeed $u/\sigma u$ has nonzero valuation over
$w$, so no positive power is one and only finitely many
primes can kill any bounded positive power. Use
\eqref{prchoice} again. At the prime dividing $u$ the value
is a power of one of $1,\Nm w$ on Frobenius. The other
contributions have bounded order by the preceding unit
argument over $K$, allowing also signs at infinity.
This is the desired contradiction.
\end{proof}

\begin{lem}\label{splitimages}
Let $\ell>W+1$ be split completely in $F$ with
$(W/\ell)=-1$. For any system in the count an absolutely
irreducible reduction at $\ell$ has nonsoluble image.
The same conclusion holds for large split $\ell$ without
the symbol condition if the system is crystalline at one
place above $\ell$ with bounded weight there.
\end{lem}
\begin{proof}
A soluble irreducible residue has a modular witness by
the soluble case in the proof of Proposition~\ref{A:main}.
It suffices to check irreducibility on $G_{F(\zeta_\ell)}$,
since then \cite[Theorem~4.7]{todd} would make the system
modular. A reducible restriction would give the self-twist
$\omega_\ell^{(\ell-1)/2}$ by Clifford theory. Indeed the
quotient is cyclic of order $\ell-1$, and the scalar case
of the restriction would make the original representation
reducible. The twist is negative on Frobenius above $W$ in
the first case, while the trace there is $1+W\ne0$.

In the second case the twist is nontrivial on inertia. A
self-twist would force the ratio of the two inertial characters
to have order two. After shifting weights by a Tate twist the
gap $2a+1$ at the indicated place is in the Fontaine--Laffaille
range. The ratio up to inversion is $\omega_\ell^{2a+1}$ or
$\omega_{\ell,2}^{(\ell-1)(2a+1)}$ on tame inertia, where
$\omega_{\ell,2}$ has niveau two \cite{fl}. Its order tends
to infinity for bounded $a$.
\end{proof}

\begin{prop}\label{grid}
For each of our tests $f$ there is a finite set
$\cD_f\subset[0,4]^\Sigma$ of algebraic points on which all
$D_f^{i,\tau}$ are supported for sufficiently large $r$.
For any fixed determinant ideal a single such set works
independently of the test places and of $q$. The denominator
bound and all the local conclusions of
Theorem~\ref{B:grid} and Corollary~\ref{B:local} at $p\in\cP$
hold for these traces.
\end{prop}
\begin{proof}
Take rational primes $\ell$ split in $F^g$, with $(W/\ell)=-1$,
outside the finite data and larger than $r+1$. The density
is $1/(2[F^g:\Q])$, since $W$ is unramified in $F^g$.
At a cuspidal type the exchange of inertia lines gives
irreducibility. In the principal series case put
\[
  n_r=\operatorname{ord}_{\Fr^\times}(2^k),\qquad
  B=(b^2-1)(q^2-1).
\]
The reciprocity argument on $2$ in Lemma~\ref{fixedimages}
now requires $n_r\mid B(\ell-1)$ for a global constituent.
This is because $\ell$ is split and the unit characters at
the places above $\ell$ have order dividing $\ell-1$.
Discard $\ell\equiv1\bmod n_r/\gcd(n_r,B)$. For fixed $b,q$
the density discarded tends to zero as $r$ increases.
Thus for all sufficiently large $r$ we retain density
at least $1/(4[F^g:\Q])$ in both cases. Apply
Lemma~\ref{splitimages}.

The moments of each individual test and their coefficient
conjugates meet the hypotheses of Theorem~\ref{B:grid}.
In particular the field of a type can vary with $r$, since
the common bound on the degree of the support uses only
the density just obtained. The comparison at the specified
primes follows from Lemma~\ref{fixedimages}.
\end{proof}

We may take the sets $\cD_f$ to contain $\vfour=(4,\ldots,4)$
and to be invariant under all coefficient conjugations, with
labels permuted when necessary. We denote the coefficient
at $\vfour$ by $\ccf$, taking it to be zero when absent.

\subsection{Control at the auxiliary prime}\label{remove}

Here $r$ itself is the coefficient prime. We use only a
fixed finite list of weights at a time. We start with the
one label at which regular tame inertia is allowed.

\begin{lem}\label{digits}
Let $a\ge0$ be bounded and let the local condition at
$\la_i$ be one of the four types in Section~\ref{fourtypes}.
If the reduction at $\iota$ is reducible locally, each
constituent on inertia is $\omega_r^x$ for an integer $x$
bounded independently of $r$.
\end{lem}
\begin{proof}
We first describe the simple constituents of the reduction
of the algebraic coefficient $h_a$ tensored with the smooth
type. For $r$ large they all have one of the forms
\begin{equation}\label{digitsforms}
                           h_j,\qquad \eta h_{m-j}
              \qquad(0\le j\le a+2).
\end{equation}
Indeed use \eqref{identity} and the Clebsch--Gordan rule
$h_a h_b=\sum_{l=|a-b|}^{a+b}h_l$. The terms of index
greater than $m$ are handled by
\[
             \eta h_{m+t}=\eta h_{m-t}+h_t+h_{t-1}
                           \qquad(1\le t\le a).
\]
To see this on Brauer characters, the difference on the
left after subtracting $\eta h_{m-t}$ consists of the
two end intervals of exponents, shifted by $m$ on the
split torus and by $m+1$ on the nonsplit torus. Modulo
$2m$ and $2m+2$ respectively these intervals are
$[-t,t-1]$ and $[1-t,t]$ in either order. The dimensions
give the same identity at the identity element.
All the terms of \eqref{digitsforms} are simple since
the symmetric powers have degree at most $r-1$.

By geometric Breuil--M\'ezard
\cite[Theorem~1.2 and Remark~1.3]{todd}, at least one of
these constituents has nonzero cycle for the local residue.
Indeed a lift gives a nonempty potentially crystalline ring,
whose special fibre has a nonzero top cycle. For $h_j$ a
nonzero cycle gives a crystalline lift with weights
$-1-j,j$. For $\eta h_{m-j}$ use weight index $m-j$
and scalar quadratic type. Its crystalline compact type
is the quadratic character of the determinant. The
algebraic times smooth reduction is again simple, so
the nonzero cycle gives a lift with this scalar type.
Twisting it away by the quadratic character lifting
$\omega_r^m$ gives a crystalline lift of the quadratically
twisted residue. All these conditions have determinant
$\eps_r$. In particular there is no change of the
determinant space in this use of the cycle formula.

For a crystalline lift of index $l$, $2l+1\le r$, a
reducible reduction has inertial exponents $-l,1+l$ by
\cite[Theorem~3.1.4]{gls} after a Tate shift. We use the
convention in which the cyclotomic exponent is the
negative of the Hodge--Tate number. The cited theorem
includes the endpoint $2l+1=r$. Thus the first case
gives $-j,1+j$, and the second gives
$m-(m-j),m+1+(m-j)$, or $j,1-j$ modulo $r-1$.
This proves the assertion.
\end{proof}

\begin{prop}[The possible reducible residues]\label{lastimage}
Fix a finite list of weights and tests. For all sufficiently
large $r$ as in \eqref{prchoice} the following hold at $\iota$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The prime $r$ is safe if a good label above $r$ has
positive index. This includes every nonzero index without
auxiliary type and every index with $a_j>0$ for some $j\ne i$
when the type is at $\la_i$.
\item In parallel weight two, with or without a type, failure
of safety is equivalent to reducibility. In that case
\begin{equation}\label{eisform}
       \rb^{\rm ss}=\alpha\omega_r^c\oplus
                      \alpha^{-1}\omega_r^{1-c},\qquad c\in\{0,1\},
\end{equation}
where $\alpha$ is unramified above $r$, has finite conductor
dividing $\bb\qq$, and $\alpha^2|_{G_E}=1$ for the fixed ray class
field $E$ of Section~\ref{primechoice}.
\end{enumerate}
\end{prop}
\begin{proof}
At least one place above $r$ has a good condition since $d\ge2$.
By Lemma~\ref{splitimages} and the normal subgroup argument of
Section~\ref{other}, absolute irreducibility over $F$ implies safety.
Suppose that $\xi$ is a one-dimensional constituent over $F$.

At the place corresponding to a label $i$, write the
inertial character as $\omega_r^{x_i}$. At a good place
Fontaine--Laffaille gives $x_i=-a_i$ or $1+a_i$. At the
possible remaining place use Lemma~\ref{digits}. Thus
we can take the tuple $(x_i)$ in a fixed finite set.

Away from $r$, $\xi$ is unramified except possibly at
$\bb,\qq$. Its inertia there is tame of order dividing
$b^2-1,q^2-1$ respectively. Put $B=(b^2-1)(q^2-1)$.
Apply global reciprocity for $\xi^B$ on a unit $u$.
With $\mathfrak m_r$ the maximal ideal of the valuation ring
of $\bQ_r$ this gives
\[
               \prod_i i(u)^{B x_i}\equiv1\bmod\mathfrak m_r .
\]
We suppress $\iota$ on algebraic numbers. The use of $B$
also kills all real signs. Choose finitely many generating
units. The congruences are equalities in characteristic zero
for every sufficiently large $r$, because there are only
finitely many fixed algebraic numbers to consider. Dirichlet's
unit theorem gives $x_i=c$ independent of $i$.

With arithmetic reciprocity, $\omega_r$ on units of $\Q_r$
is the inverse of reduction. At $w\mid2$ the character $\xi$
on arithmetic Frobenius has value $(\Nm w)^{b_w}$ with
$b_w\in\{0,1\}$. Apply the same reciprocity to $2$. We get
\[
       2^{\,B(dc-\sum_{w\mid2} b_w f(w/2)\ord_w(2))}
                                  \equiv 1\bmod\mathfrak m_r .
\]
Again the exponent is bounded, so it is zero for large
$r$. The sum lies between $0$ and $d$. It follows that
$c=0$ or $1$, contradicting the exponents at the indicated
good place of positive index in case (i).

In case (ii) put $\alpha=\xi\omega_r^{-c}$. It is unramified
at $r$ and tame at $\bb,\qq$. Its square kills all real
conjugations, so $\alpha^2$ factors through $\Gal(E/F)$. The determinant
now gives \eqref{eisform}.
\end{proof}

\begin{lem}[Fixed weight-two families]\label{fixedtwo}
For a fixed test $f$, the weight-two systems without the auxiliary
type form a finite list independent of $r$. Outside a finite set
of rational primes every reduction of every system on this list is
absolutely irreducible. In particular every sufficiently large
auxiliary prime $r$ is safe for these systems.
\end{lem}
\begin{proof}
Finiteness is Lemma~\ref{B:finite}. For the auxiliary primes
there is a direct proof. Choose one good place $v$ split completely
in $E$, away from the test. By \eqref{eisform} a reducible
reduction for $r$ large would give
\[
           a_v^2\equiv (1+\Nm v)^2\pmod{\mathfrak m_r},
\]
since $\alpha(\Frob_v)^2=1$. Purity gives
$|a_v|\le2\sqrt{\Nm v}<1+\Nm v$. Only finitely many rational
primes can divide any of the finitely many nonzero algebraic
differences. This proves the claim needed for the comparison.

For the assertion at arbitrary primes, take the simple factor $A$
of Lemma~\ref{A:lem:rm}, with $E_A=\End_F^0 A$. Exclude two and
the primes dividing the discriminant of $E_A$ or the index of
$\End_F A$ in $\OO_{E_A}$. At $\lambda\mid\ell$ the summand
$A[\lambda]$ has dimension two over $k_\lambda$ by the rank-two
calculation of that lemma. A geometric invariant line must be
defined over $k_\lambda$, since it is an eigenline of a real
conjugation with distinct eigenvalues $1,-1$. Denote the
corresponding $F$-subgroup by $H$. By Faltings' finiteness of
the $F$-isogeny class \cite{Fal}, there are only finitely many
possibilities for $A/H$ up to $F$-isomorphism. Fix an isogeny
back to $A$ for each and exclude primes dividing their degrees.
The composite $A\to A/H\to A$ now has kernel precisely $H$ on
$A[\lambda]$, impossible since every $F$-endomorphism acts there
by a scalar. The good Frobenius polynomials determine the
semisimplified reduction at each coefficient embedding, so this
argument applies to every stable lattice. Take the union of the
finite exclusions.
\end{proof}

The finite list in this proof is fixed before $r$ varies.
For a family carrying a type at $\la_i$ both the place and
the type vary with $r$. The argument gives no uniform exclusion
for such a family.

\subsection{Removing the auxiliary type}\label{transfer}

For a fixed test $f$, write
\[
  E_{i,k}(P)=D_f^{i,\SC_k}(P)-D_f^{i,\PS_k}(P),
    \qquad \Delta_{i,k}=\Delta_k(X_i).
\]
The functional $E_{i,k}$ depends on $r$ and the coefficient
embedding. Let $\mathcal Q_i$ be the span over $\bQ$ of
the basis elements $H_\wt$ with $a_j>0$ for some $j\ne i$.

\begin{lem}\label{cong}
For fixed $P\in\mathcal Q_i$ and $k=1,2$ we have, for all
sufficiently large $r$ in our set,
\begin{align}
  D_f(P\Delta_{i,k})&\equiv E_{i,k}(P)\pmod{\mathfrak m_r},
                                              \label{first}\\
            2D_f(P)&\equiv E_{i,2}(P)
                  +E_{i,1}(P\Delta_{i,1})\pmod{\mathfrak m_r}.
                                              \label{second}
\end{align}

\end{lem}
\begin{proof}
Tensor \eqref{identity} with the algebraic coefficients in
$P$, at the place $\la_i$ and the other places over $r$.
Multiplication by a polynomial in $X_i$ preserves
$\mathcal Q_i$. Thus Proposition~\ref{lastimage}(i)
gives the image condition in the comparison
Theorem~\ref{B:brauer}.

For each choice of local data away from $r$ the comparison
gives equality of the counts in each residual class, by
the Brauer character identity. We can separate the signs
and types before comparing. At a good place the spherical
coefficient is an integral polynomial in the Frobenius trace
and the norm, hence is constant on the class modulo
$\mathfrak m_r$. The same holds for the trace
$\alpha^j+\beta^j$ of a positive Iwahori translation at a
good point with roots $\alpha,\beta$, and for the powers
of the sign at a special point. At compact tests the
multiplicities are fixed by the separated local data.
All test and polynomial coefficients are integral after
a fixed finite exclusion. Multiplying by these local
traces and summing proves \eqref{first}. Apply it also
with $P\Delta_{i,1}$ in place of $P$ and use \eqref{bez}
to obtain \eqref{second}.
\end{proof}

\begin{prop}[Interpolation away from parallel weight two]\label{unmarked}
For each $f$ there is a unique linear combination $\Dt_f$ of
evaluations on $\cD_f$ such that
\[
                 \Dt_f(H_\wt)=D_f(H_\wt)
                     \qquad(\wt\ne\bfz).
\]
It is independent of any enlargement of the finite support or
of the set of comparison primes.
\end{prop}

\begin{proof}
If $P\in\mathcal Q_i$ vanishes on $\cD_f$, the right side
of \eqref{second} is zero. Therefore $2D_f(P)$, a fixed
algebraic number, lies in $\mathfrak m_r$ for arbitrarily
large $r$. It is zero. This proves factorization on
$\mathcal Q_i$ through evaluation on the indicated set.

The span $\mathcal Q_+$ of the $H_\wt$ with every $a_i>0$
already maps onto the space of functions on this finite
set. Here is a useful way to see this. In one variable
the functional taking the coefficient of $h_0$ is
\[
        P\longmapsto
          \frac1\pi\int_0^\pi P(2+2\cos t)(1-\cos t)\,dt .
\]
This follows immediately from the cosine expansion of
$h_a$. Given any nonempty finite set in $[0,4]$, the square
of the monic polynomial with these roots has strictly
positive integral. Subtracting a multiple of that square
from an interpolating polynomial leaves its values
unchanged and makes its $h_0$ coefficient zero. All these
operations are over $\bQ$ for algebraic points, since the
integral is just a coefficient. Apply this one variable
at a time on the product of the coordinate sets.

Consequently the finite linear combinations of evaluations
obtained for different $i$ agree on all polynomials, as
they agree on $\mathcal Q_+$. Write $\widetilde D_f$
for this unique functional. Since $d\ge2$, for every nonzero
index we can choose $i$ different from a label with
positive index. This puts $H_\wt$ in $\mathcal Q_i$ and proves the assertion
away from $\bfz$.

For two choices of comparison data apply the interpolation
argument on the union of their supports. Equality on
$\mathcal Q_+$ forces equality on this union. In particular
$f\mapsto\Dt_f$ is linear on finite linear combinations of tests.
\end{proof}

\begin{defn}[The weight-two defect]\label{defect}
For each test put $\delta_f=D_f(1)-\Dt_f(1)$. This is a fixed
algebraic number. If $[H_{\bfz}]P$ denotes the constant basis
coefficient of $P$ in the basis $(H_\wt)$, then
\[
              D_f(P)=\Dt_f(P)+\delta_f[H_{\bfz}]P.
\]
The coefficient $[H_{\bfz}]P$ need not equal $P(0)$.
\end{defn}

\begin{cor}\label{pass}
Fix an algebraic point $X\in[0,4]^\Sigma$. A fixed linear identity with
algebraic coefficients among the coefficients of evaluation
at $X$ for finitely many tests passes from the families
with an auxiliary type to the interpolated functionals $\Dt_f$,
provided it holds for each of the four types for all
sufficiently large $r$.
\end{cor}
\begin{proof}
Include all tests in the choice of $\cP$ and take the
union of their finite supports in
Propositions~\ref{grid} and \ref{unmarked}, adjoining $X$.
Choose $P\in\mathcal Q_+$ which is one at $X$ and zero at
all other points in the union. Then $P\Delta_{i,1}$ gives
$\Delta_1(X_i)$ times the same values. Apply
\eqref{second} to the proposed identity using this $P$.
Each term on the right, summed with the coefficients of
the identity, vanishes. The left side is twice a fixed
algebraic number. Since $r$ is arbitrarily large, the
assertion follows.
\end{proof}

\subsection{Rationality of the support}

There is an extra consequence of the comparison at nonsplit
primes. All the labelled coordinates come from a single element
of the base field.

\begin{cor}\label{rational}
For a test $f$ of determinant ideal $\aaI$ there are unique
coefficients $c_f(x)$ such that
\begin{equation}\label{ratform}
 \Dt_f(P)=
   \sum_{\substack{x\in\aaI^{-1}\\0\le i(x)\le 4\ (i\in\Sigma)}}
                      c_f(x)\,P\big((i(x))_{i\in\Sigma}\big).
\end{equation}
For $c_f(x)\ne0$ and $x\ne0$, the integral ideal
$(x)\aaI$ has even valuation at every place outside $S$.
\end{cor}
\begin{proof}
Fix a point $X$ of nonzero coefficient in
Proposition~\ref{unmarked}. We can test it at any rational
prime $p$ outside the primes below $S$. Enlarge $\cP$ to
include $p$ \emph{before} choosing $r$. The interpolated
functional is independent of these choices by
Proposition~\ref{unmarked}.
For each embedding $\iota:\bQ\hookrightarrow\bQ_p$ and
each $v\mid p$ there must be a single $x_v\in F_v$ such that
\begin{equation}\label{samev}
             \iota X_i=(\iota i)(x_v)
                  \qquad\text{for all }i\text{ giving }v .
\end{equation}
Here $\iota i$ also denotes the corresponding embedding of
the completion. Indeed for any of the four auxiliary types
all these coordinates are obtained from the same
$x_v=(\tr g_v)^2/\det g_v$ by the local support assertion
of Corollary~\ref{B:local} and Proposition~\ref{grid}.
If this were impossible for $X$, the vanishing of its
coefficient would pass by Corollary~\ref{pass}. Likewise
we may require $\ord_v(\det g_v)=\ord_v\aaI$.

Let $M_0/\Q$ be a finite Galois field containing the images
of $F$ and the coordinates of $X$. For each
$\sigma\in\Gal(M_0/\Q)$ choose an unramified prime $p$ away
from all the data and an embedding $\iota$ inducing a place
of $M_0$ with Frobenius $\sigma$, by Chebotarev. Then
$i$ and $\sigma i$ give the same $v$. Applying a local
Frobenius lift to \eqref{samev} gives
\[
                        \sigma X_i=X_{\sigma i}.
\]
Thus $X_i$ is fixed by the stabilizer of $i$, so lies in
$i(F)$. Transitivity on the labels shows that $X_i=i(x)$
for one $x\in F$ and every $i$.

The denominator bound of Theorem~\ref{B:grid} passes to this
support by Corollary~\ref{pass}, since a point violating the
bound has zero coefficient for every auxiliary type. Thus
$x\in\aaI^{-1}$. The indicated set is finite since
$\aaI^{-1}$ is a lattice in $\R^\Sigma$. Interpolation
gives uniqueness. If $x\ne0$, at every $v\notin S$ we have
$\ord_v x+\ord_v\aaI=2\ord_v(\tr g_v)$, proving the last
assertion.
\end{proof}

\subsection{The uniform identity with defect}
For the test $1$ put $n(a)=D_1(h_a(X_i))$ at one fixed label
$i$. Write $M=\ccf(\Dt_1)$ for the coefficient of evaluation at
$\vfour=(4,\ldots,4)$. Here $n(0)=D_1(1)$.

\begin{lem}[A second difference]\label{seconddiff}
There is a positive integer $N$, independent of $i$, such that
for every $k\ge1$
\[
                  n(kN)=2kNM+\Dt_1(1).
\]
In particular
\begin{align*}
 M&=\frac{n(2N)-n(N)}{2N},&
 \Dt_1(1)&=2n(N)-n(2N),\\
 \delta_1&=n(0)-2n(N)+n(2N).
\end{align*}
\end{lem}
\begin{proof}
By Corollary~\ref{rational} each support parameter $x$ for $\Dt_1$
is an algebraic integer with all conjugates in $[0,4]$. The roots
of $Y^2-(x-2)Y+1$ are algebraic integers all of whose conjugates
have absolute value one. They are roots of unity by Kronecker's
theorem. Take $N$ divisible by all their orders. For $x\ne4$,
write $i(x)=2+z+z^{-1}$ with $z^N=1$ and $z\ne1$. Then
$\sum_{j=-kN}^{kN}z^j=1$, while $h_{kN}(4)=2kN+1$.
Since the index is nonzero, we may evaluate $n(kN)$ using
$\Dt_1$. This gives the first identity. Taking $k=1,2$ and
solving for the two coefficients gives the remaining formulas.
\end{proof}

For a type $\tau$ at $\la_i$ let $D_{f,\red}^{i,\tau}(1)$ be
the partial sum over the systems with reducible residual
semisimplification over $\bF_r$ at $\iota$. Keep all the local
multipliers of $f$. Use the subscript $\mathrm{irr}$ for the
complement.

\begin{thm}[Uniform identity with defect]\label{uniform}
For every fixed test $f$ the same interpolant $\Dt_f$ gives
the trace at every nonzero weight index. For every $i\in\Sigma$
and all sufficiently large $r$ chosen in Section~\ref{primechoice},
\begin{equation}\label{defcong}
 \delta_f\equiv D_{f,\red}^{i,\PS_1}(1)
                  -D_{f,\red}^{i,\SC_1}(1)\pmod{\mathfrak m_r}.
\end{equation}
For $f=1$ the left hand side is the integer second difference of
Lemma~\ref{seconddiff}, and the right hand side is a difference
of counts.
\end{thm}
\begin{proof}
The first assertion is Proposition~\ref{unmarked}. Put
\[
 E^{\mathrm{irr}}_{i,1}(1)
 =D_{f,\mathrm{irr}}^{i,\SC_1}(1)-D_{f,\mathrm{irr}}^{i,\PS_1}(1)
\]
and similarly for the reducible part. Write $\mathbf e_i$ for
the index with a single one at $i$ and zeros elsewhere.
At weight two each
absolutely irreducible residue here is safe by
Proposition~\ref{lastimage}. All terms without a type at indices
$\bfz$ and $\mathbf e_i$ are safe by Lemma~\ref{fixedtwo} and
Proposition~\ref{lastimage}(i).

Fix the away-from-$r$ conditions, separating signs and types.
In each safe residual class Theorem~\ref{B:brauer} applies to
$[\SC_1]-[\PS_1]=h_0-h_1$ by \eqref{identity}. This gives an
equality of integral multiplicities within the class before
reduction. Multiply by the reduced test values, constant on
that class as in Lemma~\ref{cong}, and then sum over the safe
classes. No reducible class has been used. We obtain
\begin{equation}\label{safecong}
 E^{\mathrm{irr}}_{i,1}(1)\equiv D_f(1)-D_f(h_1(X_i))
                                      \pmod{\mathfrak m_r}.
\end{equation}

On the other hand choose $P\in\mathcal Q_+$ equal to one on
$\cD_f$, independently of $r$. Since $d\ge2$ we have
$P\in\mathcal Q_i$ and $P\Delta_{i,1}\in\mathcal Q_i$.
Proposition~\ref{grid}, \eqref{first} and interpolation give
\begin{align*}
 E_{i,1}(1)=E_{i,1}(P)
  &\equiv D_f(P\Delta_{i,1})=\Dt_f(P\Delta_{i,1})\\
  &=\Dt_f(\Delta_{i,1})=\Dt_f(1)-D_f(h_1(X_i))
                                     \pmod{\mathfrak m_r}.
\end{align*}
Subtracting \eqref{safecong} gives
$E^{\red}_{i,1}(1)\equiv-\delta_f$, which fixes the sign in
\eqref{defcong}. All exclusions here concern finitely many
weights after $P$ has been fixed. The finiteness of $\Sigma$
allows the same lower bound on $r$ for all labels.
\end{proof}

\begin{cor}\label{redcontact}
If $\delta_f\ne0$, then for each label $i$ and every sufficiently
large allowed $r$ there is a weight-two system with type $\PS_1$
or $\SC_1$ at $\la_i$ and residual semisimplification
\eqref{eisform}.
\end{cor}
\begin{proof}
A fixed nonzero algebraic number is a unit at every embedding
above all but finitely many rational primes. Apply
\eqref{defcong} and Proposition~\ref{lastimage}(ii).
\end{proof}

At good places the residual trace in \eqref{eisform} is the sum
of the two corresponding character values. This is the sense in
which the system is congruent to Eisenstein. No assertion about
the dimension of an Eisenstein space is needed.

\section{The cyclotomic base case}\label{basecase}

Here is the only use in the descent argument of a modularity
lifting theorem with reducible residual semisimplification.
We give the precise form needed, in the Tate convention.

\begin{thm}[Base case \textup{(C)}]\label{in:C}
Fix a totally real field $E$ and a finite set $B$ of finite
places of $E$. For every sufficiently large rational prime $r$
split completely in $E$, let $\rho$ be a continuous absolutely
irreducible two-dimensional representation of $G_E$ over a finite
extension of $\Q_r$, potentially Hilbert modular of parallel weight
two. Suppose
\[
             \det\rho=\eps_r,\qquad
             \bar\rho^{\rm ss}\simeq 1\oplus\omega_r .
\]
If $\rho$ is unramified outside $B$ and the places above $r$,
with nonzero monodromy at some place of $B$, it is modular.
\end{thm}
\begin{proof}
Apply Corollary~\ref{C:anylevel} with condition \textup{(a)}
of Corollary~\ref{C:abelian} to the dual in the convention of
Appendix~\ref{app:C}.
\end{proof}

\begin{prop}\label{nodefect}
For every fixed test $f$, the two weight-two families with type
$\PS_1$ or $\SC_1$ at $\la_i$ have no reducible reductions at
$\iota$ once $r$ is sufficiently large. Consequently $\delta_f=0$
and $D_f=\Dt_f$ on all polynomials.
\end{prop}
\begin{proof}
Suppose such a reduction occurs. Its two characters have the form
\eqref{eisform}. The field $E$ from Section~\ref{primechoice}
kills $\alpha^2$, even when $\alpha$ has nontrivial signs at the
real places. Lift $\alpha|_{G_E}$ to a quadratic or trivial
character $\nu$ in characteristic zero. Restrict the $r$-adic
plane to $G_E$ and twist it by $\nu$. The residual characters
become $\omega_r^c,\omega_r^{1-c}$, the determinant remains
$\eps_r$ and the weights are unchanged.

Take $B$ to consist of all places of $E$ over $S,\bb,\qq$ and
the other possible special places of the test. Both $E$ and $B$
are fixed before $r$ varies. The twist is unramified at finite
places away from $\bb,\qq$. Nonzero monodromy persists above $S$.
The twisted plane remains strongly irreducible and is modular
over $TE$ by soluble base change from $T$ and twisting. Since
$r$ splits completely in $E$, Theorem~\ref{in:C} applies for all
sufficiently large $r$. Untwisting and soluble descent give
modularity over $F$, a contradiction.

Both terms in \eqref{defcong} therefore vanish for arbitrarily
large $r$. The fixed algebraic number $\delta_f$ is zero.
\end{proof}

The base case is applied neither to the unmarked family nor
to a type of index two. The latter types enter only through the
second adjacent difference for weights in $\mathcal Q_i$.
No restriction on the local type above $r$ is required in
Theorem~\ref{in:C}.

\section{The coefficient at the scalar point}\label{four}
We now work independently of Section~\ref{basecase}. The
coefficients of evaluation in this section are those of
$\Dt_f$. In particular $M=\ccf(\Dt_1)$ is independent of
$b$ and $q$.

We use the same finite average both to extract $M$ and to
compare compact types. For $X=2+z+z^{-1}$ put
\[
 E_N(X)=\frac{1}{N^2}\sum_{a=0}^{N-1}h_a(X)
       =\frac{1}{N^2}\left(\sum_{j=0}^{N-1}z^j\right)
                     \left(\sum_{k=0}^{N-1}z^{-k}\right).
\]
Indeed $z^j$ occurs $N-|j|$ times in either numerator
for $|j|<N$. When $z^N=1$ the average is one at $X=4$
and zero elsewhere.

\begin{lem}\label{avg}
One has $M\ge0$. If $\delta_1=0$ and $D_1(1)>0$, then $M>0$.
In fact $M=0$ implies $\delta_1=D_1(1)$.
\end{lem}
\begin{proof}
The formula for $n(kN)$ in Lemma~\ref{seconddiff} and the
nonnegativity of these counts give $M\ge0$. With the same $N$,
$E_N(X_i)$ selects the scalar point since $i(x)=4$ implies
$x=4$. Hence
\[
        M=\Dt_1(E_N(X_i))=
        \frac{1}{N^2}\left(\Dt_1(1)+\sum_{a=1}^{N-1}n(a)\right).
\]
If $\delta_1=0$ the first summand is $D_1(1)$. If $M=0$, then
$\Dt_1(1)=n(N)\ge0$ by Lemma~\ref{seconddiff}. Every term in the
parentheses is then nonnegative and their sum is zero, so
$\Dt_1(1)=0$.
\end{proof}

For $v\notin S$ put $Q=\Nm v$. Use the local notation
$B_j=\sum_{a=0}^j\alpha^a\beta^{j-a}$ at good places,
and $C_j=\alpha^j+\beta^j$ for $j>0$, with $\alpha\beta=Q$.
Denote by $J_v$ the special condition with both signs and
by $G_v$ the good condition with no operator. In the next
formulas $P$ denotes a product of spherical tests and
special conditions of both signs at other places. There
are no extra compact tests. In $\ccf(B_jP)$ and similar
expressions we suppress the symbol $\Dt$. A linear combination
of tests, for example $C_j=B_j-QB_{j-2}$ for $j\ge2$ on good
points, is interpreted by linearity.

\begin{prop}\label{squares}
For every ideal $\aaI$ prime to $S$, the spherical trace
at determinant $\aaI$ satisfies
\[
                 \ccf(\Dt_{\aaI})=M\,1_{\aaI\text{ a square}} .
\]
\end{prop}
\begin{proof}
We claim the three identities
\begin{align}
  \ccf(B_jP)&=0 &&(j\text{ odd}), \label{odd}\\
  \ccf(C_jP)&=-\ccf(J_vP) &&(j>0\text{ even}), \label{c}\\
  \ccf(J_vP)&=(Q-1)\ccf(G_vP)
             &&(P\text{ only counts}). \label{spec}
\end{align}
With each of the four auxiliary types these are the
comparisons of \eqref{B:even}, \eqref{B:special} and the preceding odd case
at the prime below $v$. The required residual condition
is Lemma~\ref{fixedimages}. To recall the argument, an
odd determinant valuation excludes four from the image of
$(\tr g)^2/\det g$. A positive Iwahori translation has
unit trace and positive determinant valuation, also
excluding four. For even $j$ its special contribution
is the $j$-th power of the sign, giving \eqref{c}.
For \eqref{spec}, take $i$ above $v$ and $N$ divisible
by $Q^2-1$. The factor $E_N(X_i)$ preserves the value
at four and kills every nonidentity $p$-regular projective
class at $v$, where $p$ is the prime below $v$. Thus
the virtual type $\mathrm{St}-1$ selecting the special
points contributes its dimension $Q-1$ to the scalar
coefficient. This comparison uses only counts.
Corollary~\ref{pass} at $\vfour$ removes the type in all
three identities.

An odd exponent gives zero by \eqref{odd}. For even $j\ge2$,
$B_j=C_j+Q B_{j-2}$. Repeated use of \eqref{c} gives
\[
  \ccf(B_{2k}P)=Q^k\ccf(G_vP)
                  -(1+Q+\cdots+Q^{k-1})\ccf(J_vP).
\]
Apply this at all places of the ideal, retaining the already
introduced special conditions in $P$. The resulting terms
are pure counts. Their scalar coefficients satisfy
\eqref{spec} at each special place. The multiplier for every
$v^{2k}$ is therefore
$Q^k-(1+\cdots+Q^{k-1})(Q-1)=1$.
\end{proof}

\section{Contact with Eisenstein}\label{F:tests}
We prove that entireness forces a nonzero defect whenever the
initial weight-two count is positive. We first give a criterion
for collections specified by local parameters. We then apply
it to the universe of Section~\ref{universe}. The argument in
this section does not invoke the base case.

\subsection{Two local tests in parallel weight two}

Write $D$ for the absolute discriminant of $F$.
For the moment allow an arbitrary finite set $S$ of finite places and put
$\mathfrak s=\prod_{w\in S}w$. Consider cuspidal local parameters
in the following sense. Each system $\pi$ in our collection is
a restricted tensor product of irreducible tempered generic
representations of $\GL_2(F_v)$ with trivial central character,
unramified at almost all places. At infinity take discrete series
of weight two, and at every $w\in S$ take the untwisted Steinberg
representation. We use $z$ for the arithmetic variable, related to
the unitary variable by $s=z-1/2$. Thus the local $L$-factor at
$w\in S$ is $(1-(\Nm w)^{-z})^{-1}$. No global automorphy of
$\pi$ is supposed.

Fix a degree-one prime $\bb$ above an odd rational prime $b$ and
take a sequence of degree-one primes $\qq$ above distinct odd
rational primes $q$ tending to infinity. These places are outside
$S$, with $b\ne q$ and $bq$ prime to $D$. For each $q$ consider
a finite collection $\mathcal C(q)$ of the above systems,
unramified away from $S,\bb,\qq$ and admitting principal congruence
invariants of exponent one at $\bb$ and $\qq$. Multiplicities are
allowed. Suppose $\#\mathcal C(q)\ll q^A$ for a fixed $A$.

\subsection{Local functions}

Use Haar measure giving $K_v=\GL_2(\OO_v)$ volume one. For a test
function $\phi$ on $\Mat_2(F_v)$ with compact support, locally
constant, write
\[
 Z_v(z,\phi,\pi_v)
   =\sum_{m\in\Z} (\Nm v)^{-mz}
            \operatorname{Tr}\pi_v\big(\phi\,1_{\ordv_v\det=m}\big),
 \qquad
 \pi_v(f)=\int_{\GL_2(F_v)} f(g)\pi_v(g)\,dg .
\]
Each summand uses a compactly supported function on the group.
At an unramified place the spherical calculation of Godement
and Jacquet gives
\[
           Z_v(z,1_{\Mat_2(\OO_v)},\pi_v)=L_v(z-1/2,\pi_v).
\] The integral is zero on ramified
representations for this test.

In the following table the argument is an integral matrix, and
$X$ denotes its reduction. Extend all functions by zero off integral
matrices. Write $\Delta(X)=(\tr X)^2-4\det X$ and let $\eta_q$ be
the quadratic character of $\F_q$ extended by zero.
\[
\begin{array}{c|c|c}
 v&\phi_v&\phi_v^*\\ \hline
 \qq & 1_{\Delta(X)=0} &
 q^{-1}1_{X=0}+q^{-2}1_{\tr X=0}\eta_q(-\det X)\\[2pt]
 \bb & 1-\dfrac{b}{b-1}1_{\tr X\ne0} &
 \dfrac{1}{b-1}1_{X\ \mathrm{nonzero\ scalar}}
\end{array}
\]
The two columns are related by additive Fourier transform and
a change of scale. This will give a functional equation between
their spectral sums.

For an integral ideal $\aaI$ prime to $S$ let $A_q(\aaI)$ be the sum
over $\mathcal C(q)$ of the products of the coefficients at
$\ordv_v\aaI$ of the local integrals at all $v\notin S$.
Use $\phi_v$ at the two test places and $1_{\Mat_2(\OO_v)}$
elsewhere. Write $A_q^*(\aaI)$ for the sum using the star column.
At almost all places the coefficient of order zero is one. The
two places with special tests are included even when they do not
divide $\aaI$.

\begin{thm}\label{F:crit}
The following requirements on the collections $\mathcal C(q)$
are incompatible.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Each member satisfies the untwisted entireness condition
of \Hol. For abstract local parameters we also require that
the completed standard function in unitary normalization be of
finite order and satisfy the functional equation given by its
local constants.
\item There is a constant $M>0$ independent of $q$ such that for
$\Nm\aaI<q/4^d$,
\begin{equation}\label{F:short}
 A_q(\aaI)=M\,1_{\aaI\text{ is a square}}\,
       \begin{cases}
           -1/(b-1)&\bb\nmid\aaI,\\
           1&\bb\mid\aaI .
       \end{cases}
\end{equation}
\item For $\Nm\aaI<q^2/4^d$ we have $A_q^*(\aaI)=0$.
\end{enumerate}
\end{thm}

In each of the last two conditions the ideals are prime to $S$.
One could replace $4^d$ by any fixed positive constant. What matters
is that the second range has length proportional to $q^2$ while
the scale in the functional equation is a fixed multiple of $q^2$.

\begin{rem}
For the Tate factors of our application, the meromorphic
functional equation and finite order in the entire case follow
from the Brauer identity \eqref{A:eq:brauer}. Thus \Hol\ alone
supplies the additional analytic assertion in (i). The use of
entireness is in Lemma~\ref{F:fe}. No estimate uniform over
twists is needed.
\end{rem}

\subsection{The local Fourier calculation}

Use a nontrivial unramified additive character at each of the two test
places and self-dual measure on matrices, with pairing $\tr(XY)$.
Either choice of sign in the transform gives the same answer below.

\begin{lem}\label{F:ft}
For $v=\qq,\bb$ with uniformizer $\varpi_v$ one has
\[
                  \widehat\phi_v(Y)=\phi_v^*(\varpi_vY).
\]
In particular $\phi_\qq^*$ vanishes for $\ordv_\qq\det=1$.
\end{lem}
\begin{proof}
A function inflated from matrices over the residue field transforms
to a function on $\varpi_v^{-1}\Mat_2(\OO_v)$, constant modulo
$\Mat_2(\OO_v)$. Its values there are given by the finite Fourier
transform divided by $(\Nm v)^4$. At $\bb$ the first function is
the average of all nontrivial additive characters of $\tr X$.
This proves the assertion there.

At $\qq$ write $X=aI+U$, $Y'=cI+V$ over $\F_q$, with $U,V$
traceless. The sum over $a$ requires $c=0$ and gives $q$.
Use coordinates
\[
 U=\begin{pmatrix}x&y\\z&-x\end{pmatrix},
 \qquad V=\begin{pmatrix}r&s\\t&-r\end{pmatrix},
 \qquad Q(U)=x^2+yz .
\]
Then $\Delta(X)=4Q(U)$ and $\tr(UV)=2xr+yt+zs$. For a
nontrivial additive character $\psi$ of $\F_q$ and its quadratic
Gauss sum $G$ we have
\begin{align*}
 \sum_{Q(U)=0}\psi(\tr(UV))
 &=q^{-1}\sum_{h\in\F_q}\sum_U\psi(hQ(U)+\tr(UV))\\
 &=q^2 1_{V=0}
       +G\sum_{h\ne0}\eta_q(h)\psi(-Q(V)/h)\\
 &=q^2 1_{V=0}+q\eta_q(Q(V)).
\end{align*}
Indeed for $h\ne0$ the two off-diagonal variables give
$q\psi(-st/h)$ and the diagonal one gives
$\eta_q(h)G\psi(-r^2/h)$. The last equality uses
$G^2=\eta_q(-1)q$. Multiplication by $q/q^4$ gives the table.
A matrix with determinant of valuation one has nonzero singular
reduction. Both terms vanish there.
\end{proof}

\subsection{The summation formula}

Put $H=D^2\Nm\mathfrak s$ and
$G_d(z)=(2\pi)^{-dz}\Gamma(z)^d$. For $\Rea z$ large let
\[
 Z_q(z)=G_d(z)
          \prod_{w\in S}\frac{1}{1-(\Nm w)^{-z}}
              \sum_{(\aaI,\mathfrak s)=1} A_q(\aaI)(\Nm\aaI)^{-z}
\]
and similarly $Z_q^*(z)$. The real factor is the one for the
weight-two discrete series, up to a constant independent of $z$.

\begin{lem}\label{F:fe}
Under condition \textup{(i)} of Theorem~\ref{F:crit} both functions
are entire and rapidly decreasing on closed vertical strips for
each fixed $q$. There is a sign $\epsilon$ independent of $q$ such
that
\begin{equation}\label{F:eqfe}
          Z_q(z)=\epsilon\,H^{1-z}
                       (bq)^{2(2-z)} Z_q^*(2-z).
\end{equation}
\end{lem}
\begin{proof}
First work with an individual $\pi$. Each local integral is the
sum of finitely many matrix coefficient integrals, since the test
is bi-invariant by a common open compact group. The local zeta
theorem of Godement and Jacquet \cite{GJ} shows that division by
the local $L$-factor leaves a Laurent polynomial in $(\Nm v)^{-z}$.
Thus replacing the two local factors preserves entireness. The
quotient of gamma factors and the conductor normalization introduce
only a constant and a nowhere vanishing exponential. Strip decay
follows by absolute convergence sufficiently far to the right,
Stirling's formula, the functional equation on the left and
finite order in between.

More precisely let $s=z-1/2$ and let $P_v(z,\phi_v)$ denote the
quotient by $L_v(s,\pi_v)$. The local functional equation is
\[
          P_v(2-z,\widehat\phi_v)
                =\eps_v(s,\pi_v,\psi_v)P_v(z,\phi_v),
\]
using the contragredient on the left. Trivial central character
gives self-duality. In multiplying the global functional equation
by the two $P_v(z,\phi_v)$ this cancels both variable local
epsilon factors. The remaining factors give $\epsilon H^{1-z}$. Indeed
the different contributes $D^{2(1-z)}$, and each untwisted
special place has conductor exponent one. The archimedean
parameters and all the remaining root numbers are fixed.
At either test place the substitution $g\mapsto\varpi_vg$
in the transformed integral contributes
$(\Nm v)^{2(2-z)}$, because the determinant has degree two
and the central character is trivial. This proves \eqref{F:eqfe}
after summation.
\end{proof}

Define
\[
   k_d(t)=\frac{1}{2\pi i}\int_{\Rea z=c}G_d(z)t^{-z}\,dz
                \quad (c>0), \qquad
   \Theta_q(y)=\frac{1}{2\pi i}
        \int_{\Rea z=c'}Z_q(z)y^{-z}\,dz
\]
with $c'$ sufficiently large, and analogously $\Theta_q^*$.
For $t\ge1$ we have $k_d(t)\ll \exp(-c_0 t^{1/d})$ with $c_0>0$.
In fact this kernel is the $d$-fold multiplicative convolution
of $\exp(-2\pi t)$. In the convolution the $d$ positive arguments
have product $t$. Use half the exponent and the arithmetic-geometric
mean inequality to obtain the decay. The other half has bounded
integral for $t\ge1$, as follows by Mellin inversion on any positive
line. Contour displacement gives
\begin{equation}\label{F:theta}
       \Theta_q(y)=\epsilon H^{-1}y^{-2}
             \Theta_q^*\big((H b^2q^2 y)^{-1}\big).
\end{equation}
In particular the test functions in the two columns use precisely
the same measure convention. The factor $(bq)^4$ in
\eqref{F:eqfe} is absorbed in the argument of $\Theta_q^*$.

\begin{lem}\label{F:tail}
The coefficients $A_q(\aaI)$ and $A_q^*(\aaI)$ are
$O(q^{B}(\Nm\aaI)^{B})$ for some fixed $B$.
For $y=q^{-1/2}$ the terms with $\Nm\aaI\ge q/4^d$ in
$\Theta_q(y)$ and those with $\Nm\aaI\ge q^2/4^d$ in
$\Theta_q^*((H b^2 q^2 y)^{-1})$ are $O_J(q^{-J})$
for every $J>0$.
\end{lem}
\begin{proof}
At an unramified place away from the test places the coefficient
of order $m$ is bounded by $(m+1)(\Nm v)^{m/2}$. The integrals at
the two test places act on the subspace fixed by the kernel of
reduction. Its dimension is bounded by a fixed power of $\Nm v$.
For example one may use the restriction to $K_v$ of a principal
series, its special subquotient, or the compact induction from a
cuspidal representation of the finite group in the depth-zero
supercuspidal case. The latter has no further kernel-of-reduction
invariants on noncentral Cartan cosets by cuspidality of the
finite type. By unitarity the operator norm is at most the integral
of the absolute value of the test on the determinant shell.
The shell of integral matrices of determinant valuation $m$ has
multiplicative volume $O((\Nm v)^{2m})$, by comparison with
additive measure times $|\det|^{-2}$. This proves the claimed
polynomial bound after summing the collection.

Allow an additional ideal $\mm$ supported on $S$ from the fixed
Euler factors. The kernel arguments in the two tails are bounded
below by fixed positive multiples of $q^{1/2}\Nm\mm$.
The exponential decay absorbs the polynomial bounds and the
summation over ideals. More explicitly, on either range one can
bound the kernel by $O_L(t^{-L})$ for arbitrarily large $L$, and
sum by dyadic intervals in $\Nm\aaI$ starting at the stated lower
limit.
\end{proof}

\subsection{The scalar contribution}

\begin{proof}[Proof of Theorem~\ref{F:crit}]
Take $y=q^{-1/2}$. Condition \textup{(iii)}, Lemma~\ref{F:tail}
and \eqref{F:theta} give $\Theta_q(y)=O_J(q^{-J})$ for all $J$.
On the original side use \eqref{F:short} and extend its main term
to all ideals, with the same tail estimate. The resulting Mellin
integrand, before multiplication by $y^{-z}$, is
\begin{equation}\label{F:scalar}
  M\,G_d(z)\,\zeta_F(2z)
          \prod_{w\in S}\big(1+(\Nm w)^{-z}\big)
                      \frac{1-b^{1-2z}}{1-b}.
\end{equation}
At $w\in S$ the factor replaces a sum over even exponents by a
sum over all exponents. At $\bb$ the constant coefficient of the
sum over even exponents is changed to $-1/(b-1)$ while its other
coefficients stay one. These give exactly the two corrections
in \eqref{F:scalar}.

The factor at $\bb$ cancels the pole of $\zeta_F(2z)$ at $1/2$.
At zero, $\zeta_F(2z)$ has a zero of exact order $d-1$ and the
gamma product has a pole of order $d$. Every factor at $S$ has
value two, and the factor at $\bb$ has value one. Thus \eqref{F:scalar}
has a simple pole at zero with nonzero residue
\[
          M\,2^{\# S}\lim_{z\to0} z^{1-d}\zeta_F(2z).
\]
Move the contour to $\Rea z=-1/4$. The new integral is
$O(y^{1/4})$ by Stirling's formula and the usual strip estimates
for $\zeta_F$. Hence $\Theta_q(y)$ tends to this nonzero residue.
This contradicts its rapid decay.
\end{proof}

\begin{rem}
Fixing \emph{split} special parameters at $S$ matters in this
argument. With a negative special sign the factor at that place
would be $1-(\Nm w)^{-z}$ and would vanish at zero. The same
problem occurs if one simply deletes the Euler factor at an
uncontrolled place. The pole of the scalar term explains the
choice of local conditions.
\end{rem}

\subsection{The two short identities}\label{finish}

Return to $F,S,T$ of Lemma~\ref{seed} and the degree-one
places $\bb,\qq$ in Section~\ref{marker}. In weight $\bfz$
take for $\cC(q)$ all systems of our count with principal
congruence level one allowed at $\bb,\qq$ and good conditions
elsewhere outside $S$. For each ideal $\aaI$ in the respective
short ranges denote the tests defining $A_q(\aaI)$ and
$A_q^*(\aaI)$ by $f_{q,\aaI}$ and $f^*_{q,\aaI}$. Thus these
numbers are $D_{f_{q,\aaI}}(1)$ and $D_{f^*_{q,\aaI}}(1)$.

\begin{thm}[Contact with Eisenstein]\label{contact}
Assume \Hol\ for the members of $\cC(q)$ and suppose $D_1(1)>0$.
Then either $\delta_1\ne0$ or for every sufficiently large
allowed $q$ at least one of the following assertions holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\delta_{f_{q,\aaI}}\ne0$ for an ideal with
$\Nm\aaI<q/4^d$,
\item $\delta_{f^*_{q,\aaI}}\ne0$ for an ideal with
$\Nm\aaI<q^2/4^d$.
\end{enumerate}
All ideals are prime to $S$. In particular one may fix a test
for which Corollary~\ref{redcontact} produces a reducible
reduction with auxiliary type at every sufficiently large
allowed $r$.
\end{thm}

\subsubsection{The trace-unit test as an Iwahori operator}

Let $I$ be the upper triangular Iwahori in $K=\GL_2(\OO_\bb)$ and
let $t_m=\operatorname{diag}(1,\varpi_\bb^m)$.
For $m>0$ the set of integral matrices of determinant valuation
$m$ and unit trace is the disjoint union of $b+1$ conjugates of
$I t_m I$, indexed by lines in $\F_b^2$. Indeed reduction has
rank one with a unique image line and invertible action on this
line. In a basis with that line first, the upper left entry is a
unit and the lower left entry belongs to $\varpi_\bb\OO_\bb$.
Iwahori row and column operations put the matrix in the claimed
coset. Conversely the reduction of each such matrix has the
indicated image and trace. The stabilizer of the line is $I$.
As $\operatorname{vol}(I)=1/(b+1)$, the trace of the whole test is
the trace of the usual double coset operator giving $I$ volume one.
In particular $x$ has valuation $-m$ everywhere on the trace-unit part.

This verifies that the tests above lie in the linear span of the
tests in Section~\ref{marker}. In the first range the determinant
at $\qq$ is a unit. At $\bb$ a shell of positive valuation is
the spherical shell minus $b/(b-1)$ times the trace-unit test
when weighted by $\phi_\bb$. In the second range valuation at
least two at $\qq$ is impossible. Valuation one gives zero
because neither term in $\phi_\qq^*$ can contribute. A positive
valuation at $\bb$ gives zero for $\phi_\bb^*$ as well. The
remaining tests at $\bb,\qq$ are compact class functions on
the projective groups.

\begin{proof}[Proof of Theorem~\ref{contact}]
Suppose $\delta_1=0$ and that there is an unbounded sequence
of $q$ for which all the indicated defects vanish. Along that
sequence Lemma~\ref{avg} gives a common $M>0$. All the systems
in $\cC(q)$ are tempered by potential modularity, purity and
descent at the decomposition groups as in Appendix~\ref{app:A}.
Their number is polynomially bounded in $q$ by
Lemma~\ref{B:finite}. The realization in Section~\ref{realization}
and \Hol\ give condition \textup{(i)} of Theorem~\ref{F:crit}.

We verify the other two conditions on the same sequence.
The vanishing of the defects allows us to evaluate every
$A_q(\aaI)$ and $A_q^*(\aaI)$ using the corresponding
interpolant at $1$. For each $q$ the list of tests in the
two ranges and their constituent comparisons is finite.
We choose $r$ only after these tests are fixed. No uniformity
in $q$ is required of that choice.

By
Corollary~\ref{rational} each support point is described
by one $x\in\aaI^{-1}$. The restrictions at $b,q$ of
Corollary~\ref{B:local} pass to these points by
Proposition~\ref{grid} and Corollary~\ref{pass}, since
each is an exclusion of a point or an identity between
coefficients at that same point.

In the first range the determinant is a unit at $\qq$.
The test requires $x-4\in\qq\OO_{F_\qq}$. If $x\ne4$,
the nonzero integral ideal $(x-4)\aaI$ is divisible by
$\qq$ and
\[
            q\le|\Nm_{F/\Q}(x-4)|\Nm\aaI
                                     \le 4^d\Nm\aaI,
\]
contrary to the first range. In the second range valuation
one at $\qq$ gives zero by the table. At valuation zero
the transformed test requires trace divisible by $\qq$,
hence $x\in\qq^2\OO_{F_\qq}$. If $x\ne0$, the same argument
with $(x)\aaI$ gives $q^2\le4^d\Nm\aaI$. Thus only $x=4$
can contribute in the first range, and only $x=0$ in the second.

In the first case the coefficient at four agrees with
the one for a spherical condition at $\qq$. At $\bb$
the compact multiplier is $-1/(b-1)$ at four if the
determinant is a unit. Otherwise the trace-unit term has
$x$ of negative valuation and is absent at four. In the
second case the transformed test at $\bb$ requires an
invertible scalar reduction with $x\equiv4\bmod b$,
excluding the zero tuple. Thus the dual trace vanishes
and the original trace is its scalar coefficient, which
has the asserted value by Proposition~\ref{squares} and
the two local multipliers.

We have obtained the incompatible conditions of
Theorem~\ref{F:crit} along an unbounded sequence, a contradiction.
\end{proof}

\section{Conclusion of the proof}\label{conclude}
\begin{proof}[Proof of Theorem~\ref{desc}]
Suppose descent fails and choose a minimal counterexample.
Lemma~\ref{seed} prepares a universe with $D_1(1)>0$.
Theorem~\ref{contact} gives a fixed test with nonzero defect.
For this test Corollary~\ref{redcontact} gives reducible
reductions of type $\PS_1$ or $\SC_1$ at arbitrarily large
auxiliary primes. Proposition~\ref{nodefect} excludes all such
reductions. This contradiction proves descent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Proposition~\ref{A:main} and Theorem~\ref{desc}.
\end{proof}

\appendix
\section{Untwisted holomorphy and restrictions on poles}\label{app:A}
We first establish the meromorphic functional equation, then
prove Proposition~\ref{goel}. The last two subsections study
possible poles independently of \Hol\ and of the prime estimates.

\subsection{The meromorphic functional equation}
Let $V\in\cK(F)$ be potentially modular. By Lemma~\ref{A:lem:rm}
we may write it as the plane of a pair $(A,\lambda)$ as in
Definition~\ref{A:def:pair}. Write $d=[F:\Q]$.
We use unitary normalization throughout this appendix.

Fix a totally real Galois extension $T/F$ of modularity and put
$G=\Gal(T/F)$. For every soluble subgroup $H$ of $G$, $V$ is modular
over $T^H$ by soluble descent \cite[Lemma~2.2.2]{blggt} and strong irreducibility. In particular
this holds for every decomposition group and its conjugates. The
local parameters in unitary normalization are tempered. Indeed at
each finite place we can work over such a field of descent with the
original completion, and then use local--global compatibility and
purity in weight two. One can use an auxiliary Tate prime of $A$ for
the local parameters at the places above $p$.

Take a Brauer identity
\[
           1_G=\sum_i n_i\Ind_{H_i}^G\eta_i,\qquad
           n_i\in\Z,\qquad F_i=T^{H_i},
\]
with $H_i$ soluble and $\eta_i$ linear. Let $\pi_i$ be the cuspidal
representation over $F_i$ in unitary normalization. View $\eta_i$
as a finite order Hecke character, with Frobenius value at an
unramified place equal to its value on the local uniformizer. For
any unitary Hecke character $\chi$ of $F$ we obtain
\begin{equation}\label{A:eq:brauer}
 \Lambda(s,V\otimes\chi)
  =\prod_i\Lambda\big(s,\pi_i\otimes\eta_i
                  (\chi\circ\Nm_{F_i/F})\big)^{n_i}.
\end{equation}
This holds first in absolute convergence. The induction formula for
local parameters applies to the inertia invariants of the kernel of
monodromy as well. For the conductor one uses induction with the
relative discriminant, including $|\operatorname{disc}F|^2$ in
the completed conductor. Equivalently one can use induction of
local constants in virtual dimension zero and the global product
formula for the induction constants. This gives the standard
functional equation with contragredient and $\chi^{-1}$. In
particular it applies without assuming that $\chi$ is algebraic.

Each factor on the right is entire of finite order and nonzero on
$\Rea s\ge1$ by the nonvanishing theorem on the line one for cuspidal
standard $L$-functions. Thus poles of the quotient can occur only
in $0<\Rea s<1$. When it is entire, it is of finite order by the
quotient theorem for meromorphic functions of finite order. It is
bounded on closed vertical strips by the functional equation,
absolute convergence on the right, Stirling's formula and the
Phragm\'en--Lindel\"of principle.

\subsection{The prime estimate and entireness}
The untwisted case of the following argument proves
Proposition~\ref{goel}. We include finite order twists in the
calculation to record the scope of the estimate.

We give the precise use of the prime estimates of Goel. Only the
measured planes in \cite[Proposition~2.1 and Corollary~2.3]{Go}
are needed. In particular we need no comparison of the full
Mumford--Tate group with a compact group and no hypothesis that
the geometric endomorphism algebra is $E$.

Let $\chi$ have finite order. Include the normal closure of its
field in the finite Galois label of \cite[Proposition~2.1]{Go}.
On the group denoted $H_F$ there take the selected plane at the
chosen real embedding of $E$ and tensor with $\chi$ on the finite
label. At a retained place $v$, the power traces on this plane
are
\[
 b_\chi(v,j)=\chi(v)^j(\alpha_v^j+\beta_v^j),\qquad
             \alpha_v\beta_v=1,\quad
             \alpha_v+\beta_v=\frac{a_v}{\sqrt{q_v}} .
\]
This follows pointwise in the measurement, so averaging leaves
these numbers unchanged.

The twisted plane has no fixed vector. In fact choose a rational
prime $\ell$ splitting completely in the normal closure of the
finite label field, outside all exclusions and unramified in $E$.
At a place $v$ over it, $\chi(v)=1$ and $q_v=\ell$. An invariant
vector would force the determinant-one unitary matrix at this
place to have both eigenvalues one. It would follow that
$2\sqrt\ell=a_v\in E$. This contradicts ramification of
$\Q(\sqrt\ell)$ at $\ell$.

Remove the finitely many omitted primes $S$ and put $y=j\log q_v$.
We use just the one-sided estimate of
\cite[Corollary~2.3, (2.5)]{Go}, namely
\begin{equation}\label{A:eq:one}
 \Rea\sum_{\substack{v\notin S,\ j\ge1\\y<X}}
     (X-y)(\log q_v)b_\chi(v,j)e^{-y/2-i\alpha y}
       \ll_{A,\lambda,\chi,S} X\log(2+|\alpha|)
       \qquad (X\ge1,\ \alpha\in\R).
\end{equation}
The finite local factors at $S$ are holomorphic units on
$\Rea s>0$ by temperedness. At the places at infinity the gamma
factors of weight two are regular and have no zeros there.

\begin{lem}\label{A:lem:laplace}
Let $\chi$ be any unitary Hecke character, and omit a finite
set $S$ containing the bad places of $V$ and $\chi$.
Write $B_\alpha(X)$ for the real sum in \eqref{A:eq:one}.
Suppose only that for each fixed $\alpha\in\R$,
\begin{equation}\label{A:weakfejer}
                  \limsup_{X\to\infty}
                         \frac{B_\alpha(X)}{X^2}\le0 .
\end{equation}
Then $\Lambda(s,V\otimes\chi)$ has no zero or pole in
$\Rea s>1/2$ and has no pole on the boundary line.
\end{lem}
\begin{proof}
Put $D=-(L^S)'/L^S$ for the incomplete twisted function.
It is meromorphic by \eqref{A:eq:brauer}. For $\Rea z>1/2$
termwise integration gives
\begin{equation}\label{A:eq:laplace}
  z^2\int_0^\infty B_\alpha(X)e^{-zX}\,dX
  =\tfrac12\left(D(\tfrac12+z+i\alpha)+
           \overline{D(\tfrac12+\bar z+i\alpha)}\right).
\end{equation}
In fact each ramp $(X-y)_+$ contributes $e^{-zy}/z^2$.
The conjugated summand keeps the expression holomorphic
in $z$.

We use Landau's argument to justify convergence. By
\eqref{A:weakfejer} there is a constant $C_\alpha$ with
$G_\alpha(X)=C_\alpha+X^2-B_\alpha(X)\ge0$ on $[0,\infty)$.
If the right hand side of \eqref{A:eq:laplace} has no pole on
the positive real axis, the Laplace integral of $G_\alpha$
converges on $\Rea z>0$. Indeed a positive abscissa of
convergence would be a singularity. Otherwise one could
expand around a real point just to its right, with radius
reaching to its left. The Taylor coefficients in the
leftward increment are integrals of
$X^j e^{-zX}G_\alpha(X)/j!$. Monotone convergence at a
positive increment crossing the abscissa contradicts its
definition. This proves absolute convergence also for
$B_\alpha$, and \eqref{A:eq:laplace} holds on this half-plane.

Choose $\alpha$ outside the countable set of ordinates of
poles of $D$ and midpoints of pairs of such ordinates.
There is no pole on the positive real axis in
\eqref{A:eq:laplace}, and a pole of either summand in
$\Rea z>0$ cannot be cancelled by the other. The preceding
argument therefore rules out all poles of $D$ in
$\Rea s>1/2$.

Now the same convergence argument applies at \emph{every}
$\alpha$. For real $z>0$ multiply \eqref{A:eq:laplace} by
$z$. The left hand side has upper limit at most zero as
$z\downarrow0$, by \eqref{A:weakfejer} and
$z^3\int_0^\infty X^2 e^{-zX}\,dX=2$. A pole of $L^S$ of
order $m>0$ at $1/2+i\alpha$ would give limit $m$ on the
right. This proves the assertion, since all the factors
restored on completion are holomorphic units on
$\Rea s\ge1/2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{goel}]
Apply Lemma~\ref{A:lem:laplace} to $\chi=1$, using
\eqref{A:eq:one} to obtain \eqref{A:weakfejer}. Self-duality
in unitary normalization and the functional equation exclude
poles on the other half-plane. This proves \Hol.
\end{proof}

The same proof with $\chi$ and $\chi^{-1}$ gives entireness for
every finite order twist and confines the zeros to the critical
line. The sign in \eqref{A:eq:one} matters at the centre, where
zeros are permitted and poles must be excluded. Even for a fixed
twist no error term uniform in $\alpha$ is needed.

\subsection{A Heilbronn character for the plane}\label{heil}
We now use only potential modularity, soluble descent and the
standard properties of automorphic $L$-functions. The argument
adapts the method of Heilbronn, Stark and Foote--Murty
\cite{Heil,Stark,FM}. In place of the Dedekind zeta function of
the upper field we use the completed cuspidal function of the
plane there.

Let $\pi_T$ be the cuspidal representation associated with
$V|_{G_T}$. For a complex representation $\theta$ of $G$
write $\Lambda_F(s,V\otimes\theta)$ for the completed function
with the finite-image factor $\theta$ inflated to $G_F$. We
suppress the subscript $F$ when it is clear. Direct sums give
products. If $H\le G$, $L=T^H$ and $\psi$ is a representation
of $H$, induction gives
\begin{equation}\label{artind}
 \Lambda_F(s,V\otimes\Ind_H^G\psi)
       =\Lambda_L(s,V|_{G_L}\otimes\psi).
\end{equation}
The projection formula gives $V\otimes\Ind_H^G\psi\simeq
\Ind_{G_L}^{G_F}(V|_{G_L}\otimes\psi)$. At finite places
induction of the Weil--Deligne parameters gives the same Euler
factors on inertia invariants of the kernel of monodromy. For
$U=V|_{G_L}\otimes\psi$ of dimension $n=2\dim\psi$, the
conductor formula is
\[
  D_F^{n[L:F]}\Nm_F\mathfrak f(\Ind_{G_L}^{G_F} U)
                      =D_L^n\Nm_L\mathfrak f(U),
\]
where $D_J=|\operatorname{disc}J|$ and $\Nm_J$ is the absolute
ideal norm. The relative discriminant occurs to the power $n$.
Every real place splits into $[L:F]$ real places, giving precisely
the same archimedean factors. This proves \eqref{artind} first in
absolute convergence. Brauer induction by linear characters of
soluble subgroups gives meromorphic continuation of all the
functions, as in \eqref{A:eq:brauer}, and hence the identity
everywhere. In particular
\[
            \Lambda(s,V\otimes\reg_G)=\Lambda(s,\pi_T).
\]

Fix $s_0\in\C$ and define
\[
 n_\theta=\ord_{s=s_0}\Lambda(s,V\otimes\theta),\qquad
 \Theta=\sum_{\theta\in\Irr(G)}n_\theta\theta,\qquad
 m=\ord_{s=s_0}\Lambda(s,\pi_T)\ge0 .
\]
Thus a pole has negative order. By \eqref{artind} and
Frobenius reciprocity,
\begin{equation}\label{ordind}
 \ord_{s=s_0}\Lambda_L(s,V|_{G_L}\otimes\psi)
       =\langle\Theta,\Ind_H^G\psi\rangle_G
       =\langle\Theta|_H,\psi\rangle_H .
\end{equation}

\begin{prop}[Heilbronn bound]\label{heilbound}
One has
\[
       \Theta(1)=m,\qquad \sum_{\theta\in\Irr(G)} n_\theta^2\le m^2.
\]
A pole of $\Lambda(s,V)$ has order at most $m$. In particular
$\Lambda(s,V)$ is holomorphic at $s_0$ if $m\le1$.
\end{prop}
\begin{proof}
Taking $H=1$ gives the degree formula. For every cyclic subgroup
$C\le G$ the restriction of $V$ to $G_{T^C}$ is modular by
cyclic descent. Its twist by any character of $C$ is cuspidal
and has entire completed function. Hence \eqref{ordind} shows
that $\Theta|_C$ is a genuine character of degree $m$.
Taking $C=\langle g\rangle$ gives $|\Theta(g)|\le m$ for all
$g$. Orthogonality now yields
\[
   \sum_\theta n_\theta^2
       =\frac{1}{|G|}\sum_{g\in G}|\Theta(g)|^2\le m^2.
\]
If $m=0$ all orders are zero. If $m=1$ exactly one coefficient
is nonzero, and the degree formula forces that coefficient to be
$+1$ on a linear character.
\end{proof}

\subsection{Coincident zeros and the icosahedral group}
For $H\le G$ write $\Ind_H^G 1=1+\tau_H$.
\begin{prop}\label{coincident}
Suppose $V|_{G_{T^H}}$ is modular. For every linear character
$\eta$ of $H$ one has $\langle\Theta,\Ind_H^G\eta\rangle_G\ge0$.
If $\Lambda(s,V)$ has a pole of order $k>0$ at $s_0$, then
\[
               \ord_{s=s_0}\Lambda(s,V\otimes\tau_H)\ge k .
\]
\end{prop}
\begin{proof}
The first inequality follows from \eqref{ordind} by entireness
of the cuspidal twist. Take $\eta=1$ and subtract the order
$n_1=-k$ to obtain the second.
\end{proof}

This applies to every soluble subgroup. It therefore applies to
all proper subgroups whenever these are soluble. For the
weight-two members of a minimally prepared universe it applies to
all proper subgroups without any solubility requirement, by
Proposition~\ref{minimal}.

\begin{prop}\label{fivepoles}
Let $G\simeq A_5$ and denote its irreducible characters by
$1,\chi_3,\chi'_3,\chi_4,\chi_5$ according to degree. Write
$L_5=T^{A_4}$ and $L_6=T^{D_{10}}$, where $D_{10}$ has order ten.
For a nontrivial linear character $\omega$ of $A_4$ one has
\[
 \Lambda(s,V\otimes\chi_5)=
       \Lambda_{L_5}(s,V|_{G_{L_5}}\otimes\omega),
\]
an entire cuspidal function, and
\begin{equation}\label{a5quot}
 \Lambda(s,V)=
 \frac{\Lambda_{L_6}(s,V|_{G_{L_6}})}
      {\Lambda_{L_5}(s,V|_{G_{L_5}}\otimes\omega)}
 =
 \frac{\Lambda_{L_5}(s,V|_{G_{L_5}})}
      {\Lambda(s,V\otimes\chi_4)} .
\end{equation}
A pole of order $k\ge1$ forces $n_4,n_5\ge k$,
$n_3+n'_3\ge0$ and $m\ge8k$.
\end{prop}
\begin{proof}
For the sign character $\epsilon$ of $D_{10}$ the induced
characters have the following values, with columns indexed by
element orders and the two classes of order five.
\[
\begin{array}{c|rrrrr|l}
 &1&2&3&5a&5b&\text{decomposition}\\ \hline
 \Ind_{A_4}^G1        &5&1&2&0&0&1+\chi_4\\
 \Ind_{D_{10}}^G1    &6&2&0&1&1&1+\chi_5\\
 \Ind_{A_4}^G\omega  &5&1&-1&0&0&\chi_5\\
 \Ind_{D_{10}}^G\epsilon&6&-2&0&1&1&\chi_3+\chi'_3
\end{array}
\]
For example, the two fixed letters of a three-cycle in the
five-letter action contribute inverse nontrivial cube roots for
$\omega$. The sign on $D_{10}$ changes the involution values
and fixes the values on the rotations. The decompositions follow
from the character table of $A_5$.

Both subgroups are soluble. Apply \eqref{artind} to the first
three rows to obtain the identities, with cuspidality over
$L_5,L_6$ supplied by soluble descent. The first, second and
fourth rows and Proposition~\ref{coincident} give the three
inequalities. Thus
\[
              m=-k+3(n_3+n'_3)+4n_4+5n_5\ge8k .
\]
In particular a pole requires simultaneous zeros of both
denominators in \eqref{a5quot}. No global entireness assertion
about the $\chi_4$-factor is used.
\end{proof}

The lower bound $8k$ is sharp for these character inequalities.
The virtual character $-1+\chi_4+\chi_5$ has values
$(8,0,-1,-2,-2)$. On a proper subgroup its only possibly
negative multiplicity is that of the trivial character. Such a
subgroup cannot act transitively on both sets of sizes five
and six, since its order would be divisible by $30$ and $A_5$
has no subgroup of index two. One permutation character therefore
has at least two trivial constituents on restriction. The
displayed virtual character consequently restricts to a genuine
character on every proper subgroup. More generally
$\reg_G-2\cdot 1$ has this property for every nontrivial $G$,
since the restricted regular character is $[G:H]\reg_H$.
These examples concern the inequalities alone. They neither
produce a pole nor exclude the coincident zeros. The proof of
\Hol\ above uses the prime estimate to exclude poles.

\section{Trace comparisons in varying weights}\label{app:B}

\subsection{The systems and the comparisons}

Let $F$ be totally real of degree $d$, with embeddings
$\Sigma=\Hom(F,\bQ)$. Fix a totally real Galois extension $T/F$
of arbitrary degree. Consider rank-two regular strongly
compatible systems over $F$ with determinant the cyclotomic
character, in the Tate module convention. Thus with
$\eps_p$ of Hodge--Tate weight $-1$ the labelled weights are
\[
                        -1-a_i,\ a_i,\qquad i\in\Sigma,
                  \qquad \wt=(a_i)_{i\in\Sigma}\in\Z_{\ge0}^{\Sigma}.
\]
Throughout this appendix a system is required to be
\begin{itemize}
\item cuspidal Hilbert modular upon restriction to $T$, and
\item nonmodular over $F$.
\end{itemize}
The term modular allows algebraic twists. We count distinct
systems of good Frobenius polynomials in $\bQ$, counting distinct
conjugates separately. We use a fixed embedding in $\C$.
The systems have pure weight one. Their local representations
$\pi_v$ are in the unitary normalization with trivial central
character, so at a good place with $Q_v=\Nm v$ the roots of the
arithmetic polynomial are $\alpha_v,\beta_v$, of product $Q_v$,
and the unitary parameters are $Q_v^{-1/2}\alpha_v,Q_v^{-1/2}\beta_v$.

We prescribe an untwisted special representation at a nonempty
finite set $S$, and require good reduction except at $S$ and at a
finite list of further places. The extra conditions we use are
the following, or disjoint unions of them.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Good reduction, or its twist by a fixed quadratic character.
Only its restriction to inertia matters.
\item A special representation with either fixed unramified sign,
possibly twisted by a fixed quadratic character.
\item A regular tame type of principal series or of unramified
quadratic supercuspidal kind, with trivial central character.
\end{enumerate}
Here regular means that the two inertia characters are distinct.
For the ramified quadratic twists we take tame characters.
At a place of (b) with both signs allowed, the condition includes
only representations with nonzero monodromy. We explicitly mention
any enlargement to include good points.

For an integral ideal $\aaI$ supported at good places use the
spherical test of determinant ideal $\aaI$. Its local factor at
$v^j\Vert\aaI$ is the characteristic function of integral matrices
of determinant valuation $j$, with $\GL_2(\OO_{F_v})$ of volume one.
Its trace at an unramified representation is
\[
       B_j(\alpha_v,\beta_v)=\sum_{k=0}^j\alpha_v^k\beta_v^{j-k}.
\]
At another place one can insert the multiplicity of a smooth
representation $W$ inflated from $\PGL_2(k_v)$ in the local
representation. We then include all the local representations
admitting principal congruence invariants of exponent one.
Equivalently we use the trace of the compact test with character
$\chi_W(g^{-1})$. We also allow the trace of the translation
$[I_v\operatorname{diag}(1,\varpi_v^j)I_v]$, $j\ge1$, with the
Iwahori $I_v$ of volume one. In this case include good and
unramified special representations. Its trace is respectively
\begin{equation}\label{B:ci}
 C_j=\alpha_v^j+\beta_v^j,\qquad \delta_v^j,
\end{equation}
where $\delta_v=\pm1$ is the special sign. The translation
contributes $v^j$ to $\aaI$. We allow products at distinct places
and finite algebraic linear combinations.

Write $D_f(H_{\wt})$ for the sum in weight $\wt$ of these products
for a test $f$, with
\[
    H_{\wt}=\prod_{i\in\Sigma}h_{a_i}(X_i),\qquad
    h_a(2+u+u^{-1})=\sum_{k=-a}^a u^k .
\]
This defines a linear functional on polynomials since $h_a$ is
monic of degree $a$. The polynomial variable at $i$ is the
invariant $x(g)=(\tr g)^2/\det g$ for the embedding $i$ of the
local group. At a fixed embedding $\iota:\bQ\hookrightarrow\bQ_p$
write $v(i)$ for the place at $\iota i$, and on $\prod_{v\mid p}
\GL_2(F_v)$ put $x_i(g)=(\iota i)(x(g_{v(i)}))$. For each
place over $p$ let $K_v=\GL_2(\OO_{F_v})$.

\begin{defn}\label{B:good}
A prime $p\ge7$ outside the rational primes under $S$ is
\emph{admissible} for a comparison if every system entering it
has nonsoluble residual image on $G_T$ for the coefficient
embedding under consideration. Unless a set of weights is specified this
is required for all weights. At a place above $p$ with a variable
compact test we include the representations tested by its
constituents, even when their traces cancel in the combination.
\end{defn}

\begin{thm}\label{B:bound}
Let $p$ be admissible. At places over $p$ use the following
local tests.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A compact class function on $\PGL_2(k_v)$, inflated to
$K_v$, using $\operatorname{vol}(K_v)=1$.
\item A spherical determinant shell, or an individual spherical
double coset of integral matrices.
\item A positive Iwahori translation as in \eqref{B:ci}.
\end{enumerate}
At any of the compact places a special condition with both signs
is implemented by the virtual coefficient $\St-1$, with $\St$
the finite Steinberg representation. Use only tests fixed
independently of the weight away from $p$ as above. Write $U$
for the product of the compact groups in \textup{(i)} and the
specified domains in \textup{(ii)} and \textup{(iii)}. Fix
\textup{(ii)}, \textup{(iii)} and the away-from-$p$ data.
For a finite sum of products $P_\nu(X)w_\nu(g)$ of polynomials
and compact class functions in \textup{(i)} we have
\begin{equation}\label{B:estimate}
       \left|\sum_\nu D_{f(w_\nu)}(P_\nu)\right|_p
          \le A_p\sup_{g\in U}
             \left|\sum_\nu P_\nu((x_i(g))_i)\,w_\nu(g)\right|_p .
\end{equation}
Here $A_p$ can depend on the fixed data, but is independent of the
polynomials and their degrees. In using this estimate we require
admissibility for the finite collection of smooth types allowed
in the comparison. A zero value of a compact test on a conjugacy
class is thus taken into account before bounding the trace.
\end{thm}

\begin{rem}
At an unused place over $p$ one takes the constant function $1$
in (i), which imposes good reduction. The bound also holds when
one fixes a single irreducible compact type there and omits its
character on the right, with a possibly different constant.
For a spherical shell we only need the sum over its finitely
many double cosets. The hypotheses on admissibility are imposed
on the good representations for a spherical test.
\end{rem}

\begin{thm}\label{B:brauer}
Fix $p\ge7$ outside the rational primes below $S$, the
coefficient embedding, and the local conditions away from $p$.
Fix one residual class occurring in the count with nonsoluble
image on $G_T$. No image hypothesis is imposed on the other
classes. For products of compact types $W$ at $p$ the count
in the fixed class is a linear functional on the Grothendieck
group of reductions of
\begin{equation}\label{B:compact}
  V_{\wt}\otimes W,\qquad
  V_{\wt}=\bigotimes_{i\in\Sigma}(\Sym^{2a_i}\otimes\det^{-a_i}).
\end{equation}
Here the functional is $\Q$-valued, and the count uses the
multiplicity of $W$. For a finite identity one may sum the
equalities over any collection of these classes. At an admissible
prime this includes the entire count. A compact type here may
be trivial, a quadratic determinant, a twist of $\St$ by such
a character, or a regular principal series or cuspidal type.
The same assertion holds with any fixed multiplier depending
only on the residual class and the fixed away conditions.
\end{thm}

Only the last theorem is needed to compare systems \emph{modulo}
a varying prime. We will prove both theorems by one construction.
At primes split completely in $T/\Q$ a shorter proof of
Theorem~\ref{B:brauer} uses geometric Breuil--M\'ezard, as we explain
below. In particular its use there can be separated from patching
over nonsplit fields. The interpolation consequences of
Theorem~\ref{B:bound} are given in Section~\ref{B:interp}.

\subsection{Global points and automorphic components}\label{B:points}

We describe the uses of potential automorphy, including
\cite[Corollary~5.4.2]{blggt}, and of the lifting and
patching results of \cite{mf,gem}. In particular the version
of the latter inputs allowing ramification above $p$ and semistable
types is important here. The proofs below use these recent
preprints as theorems.

\begin{lem}\label{B:finite}
For fixed finite local data, the number of systems is bounded by
\[
                    A\prod_i(2a_i+1)^{[T:F]} .
\]
If one adds principal congruence level one at one degree-one
place of norm $q$, the constant can be taken
$O(q^{4[T:F]})$ times the original fixed-level bound. For fixed
$p$ the set of residual classes occurring with nonsoluble image
on $G_T$ is finite, over all weights and a fixed finite list
of local data.
Such a class remains nonsoluble on $G_{T(\zeta_p)}$.
\end{lem}
\begin{proof}
Restriction to $T$ retains the special places. At every place
the local data upstairs have bounded conductor. Use
Jacquet--Langlands over $T$ for the quaternion algebra ramified
at all infinite places and, when $[T:\Q]$ is odd, at one
place above $S$. At that place the special representation
transfers to a character unramified on the units of the
maximal order. Each of finitely many double cosets
contributes at most the dimension of the coefficient module.
Above a new place of norm $q$, triviality on the first
congruence subgroup is preserved under local restriction
since wild inertia remains trivial. The index introduced
above it is at most $q^{4\sum f_w}\le q^{4[T:F]}$, with $f_w$
the relative residue degrees. By absolute irreducibility over $T$ two
extensions with fixed determinant differ by a character of
$\Gal(T/F)$ of order dividing two.

For residual finiteness shrink a common level at $p$ to make
all the algebraic coefficients trivial on reduction. At other
places shrink further if necessary to make the level sufficiently
small. A primitive eigenvector in the lattice of quaternionic
forms has some nonzero scalar coordinate on reduction. Taking
this coordinate gives the same residual eigensystem away from
the level and $p$ in a single finite-dimensional scalar space,
as in \cite[Lemma~2.1]{sq}. The cyclotomic normalization of the
determinant is fixed. The actions on reduced algebraic
coefficients are trivial at this level even above ramified primes,
using the maximal ideal of the coefficient field.
There are finitely many resulting characters. Chebotarev gives
the semisimplified restrictions.

The cyclotomic extension has abelian group, so nonsolubility
over $T$ persists over $T(\zeta_p)$. The restriction to
$G_T$ is absolutely irreducible. As in characteristic zero
there are at most finitely many extensions of a given
restriction with fixed determinant.
\end{proof}

We give a useful way to check admissibility. For a finite
nonsoluble subgroup of $\PGL_2(\bF_p)$ every nontrivial
normal subgroup is nonsoluble. Otherwise there is a nontrivial
normal elementary abelian subgroup. A subgroup of this kind
of characteristic $p$ fixes a unique point, and one of order
prime to $p$ preserves the eigenline pair of any one of
its nonidentity elements. In the latter case the subgroup
is cyclic or a four-group. Indeed it lies in the normalizer
of a torus, where inversion is the action of the other coset.
The normalizer of the four-group is soluble as well, since
its centralizer lies in a torus normalizer and the automorphism
group is $S_3$. Thus the full group would be soluble.
Consequently it suffices to check nonsolubility over $F$
and nontrivial projective inertia at one place unramified
in $T/F$. This test applies in particular if $p$ splits
completely in $T$. Scalar inertia at a place above such a
$p$ would have to act by a character whose square is
$\bar\eps_p$. This character is invariant under Frobenius
and hence has order dividing $p-1$ on inertia, whereas
$\bar\eps_p$ itself has order $p-1$ there.

All members of the compatible systems in the count are strongly
irreducible. Indeed an irreducible rank-two representation
becoming reducible over a finite extension is potentially scalar
or induced from a character. Regularity excludes the first
alternative and the nonzero monodromy at $S$ excludes the second.
Irreducibility follows also from purity and regularity, since
a geometric character of a totally real field is a finite order
character times a Tate power.

\begin{lem}\label{B:closure}
Let $p\ge7$, let $\rb$ occur in the count with nonsoluble
image on $G_T$ and fix a lift $r$ of determinant $\eps_p$ over $F$,
finitely ramified and de Rham of regular weight. If it is
potentially modular, then it is nonmodular over $F$, belongs
to a pure compatible system and is modular over $T$. At split
$p$ in $T/\Q$ the same conclusion holds without assuming
potential modularity.
\end{lem}
\begin{proof}
The lift is strongly irreducible by the preceding Clifford
argument, since induction would give soluble residual image.
Its algebraic monodromy group is connected. Indeed the identity
component acts irreducibly, so its derived group contains
$\SL_2$, and the determinant is infinite. For a potentially
modular lift use \cite[Lemma~2.6]{sq}, applied to the dual in
the cohomological convention. This gives a compatible system,
including Frobenius-semisimplified Weil--Deligne parameters at
the coefficient places. For a place of any residue
characteristic one may descend over the soluble decomposition
group in the field of potential modularity and use local-global
compatibility at the resulting unchanged completion. In particular
this assertion includes the monodromy operator.

Over $F$ the common residue is nonmodular, by
\cite[Theorem~9.1]{gem} applied to the given system. Over $T$
it is modular. To apply the same theorem to $r|_{G_T}$ one
needs potential modularity there. The system just obtained
remains irreducible over $T$. Indeed all its members are
irreducible by purity of odd weight over $F$, and their
monodromy groups are connected by \cite[Lemma~5.3.1]{blggt}.
The restricted system is regular and totally oddly polarized
by the determinant pairing. Thus \cite[Corollary~5.4.2]{blggt}
applies over $T$. This gives the required potential modularity
and the image hypothesis for lifting follows from
Lemma~\ref{B:finite}.

If $p$ splits completely in $T$, use \cite[Theorem~4.7]{todd}
over $T$ directly and then the compatible system argument.
In this case the same theorem applies over $F$. Twists
in that theorem are algebraic. Indeed the twisting character
occurs in the tensor product of a geometric representation
and the dual of another. It is de Rham and finitely ramified,
so the rank-one argument above applies.
\end{proof}

At a place above $p$ consider the irreducible components of the
generic fibres of fixed determinant framed potentially semistable
rings of a given regular Hodge type and inertial type. We include
the crystalline or potentially crystalline version where specified.
We work after a finite coefficient extension sufficient for
geometric components. A component will be called realized if it
contains a point of a Hilbert modular system over some totally
real field with this completion, this local residue and determinant,
and nonsoluble global residual image. We identify the components
using the given identification of local representations. The
condition is independent of the frame. Indeed a change of
identification of the residue belongs to its centralizer,
the group of units of a finite dimensional algebra and hence
geometrically connected. Invariance of components under the
resulting conjugations is as in \cite[Remark~2.1.10]{ceg}.
It applies also with fixed determinant, or one can use the
unramified twist below to pass to the full ring.

\begin{lem}\label{B:real}
Suppose $\rb$ has nonsoluble image and $p\ge7$.
Any finitely ramified regular de Rham lift of determinant
$\eps_p$ over a totally real field which is on a realized
component at each place over $p$ is potentially modular.
Conversely each system in the count with nonsoluble residual
image on $G_T$ supplies a realized component through its point
at each of these places.
\end{lem}
\begin{proof}
For the first assertion we use \cite[Corollary~4.2.12]{ceg}
as in \cite[Lemma~5.2 and \S9]{gem}. Choose a quadratic CM
extension obtained by adjoining an imaginary quadratic field
split at $p$ and disjoint from the residual and cyclotomic
data. The restriction is polarized by its determinant, is odd,
and its reduction is reasonable in the sense of
\cite[Definition~2.1.6]{ceg}. In particular $p>6$, the CM
field does not contain $\zeta_p$, and the reduction is absolutely
irreducible on its cyclotomic extension. At a split place the
polarized local ring is the ordinary $\GL_2$ lifting ring with
variable determinant \cite[Remark~2.1.11]{ceg}. Forgetting the
fixed determinant adds an unramified parameter, by the square
root twist. The full component through the fixed one has the
same automorphic witness. For a potentially crystalline component
one may take a containing potentially semistable component,
since these rings have the same generic dimension.

Apply the same CM construction to each witness. Base change
is cuspidal by strong irreducibility, and supplies the compatible
system with reasonable residue in
\cite[Definition~2.1.9 and Lemma~2.1.15]{ceg}. Thus the local
components are globally realizable there, including in the case
of nonzero monodromy. The corollary gives automorphy over a finite
Galois CM extension. Its maximal real subfield is Galois over
the original totally real field, since complex conjugation
commutes with every embedding of a CM field. Cyclic descent
gives potential modularity. The ambiguity of the descent by a
quadratic twist causes no problem, as one can twist back to
the specified extension of the irreducible restriction.

Conversely fix $v\mid p$ and $w\mid v$ in $T$. Write
$D_w\subset\Gal(T/F)$ for the decomposition group and put
$U_v=T^{D_w}$. At $u=w|_{U_v}$ we have $(U_v)_u=F_v$.
Moreover $D_w$ is soluble, since wild inertia is a $p$-group
and the succeeding tame and unramified quotients are cyclic.
The given system is modular over $U_v$ by
\cite[Lemma~2.2.2]{blggt}, since it is irreducible over $T$.
Its residual image contains the nonsoluble image on $G_T$.
This gives a witness at the unchanged completion. Different
places can use different fields.
\end{proof}

\subsubsection{Local rings away from the coefficient prime}

We will tensor the patched functor with the local rings away
from $p$ over the original field. The following explicit
description avoids a smoothness hypothesis on their special
fibres. It also covers primes at which distinct inertia
characters agree on reduction.

\begin{lem}\label{B:cm}
For $v\nmid p$, each individual local condition \textup{(a)},
\textup{(b)}, \textup{(c)} with the specified type and, in
\textup{(b)}, specified sign has a reduced flat framed closure
of relative dimension three if nonempty, with fixed determinant.
It is Cohen--Macaulay and its generic fibre is regular. Here
one takes the closure of the nonzero monodromy locus in the
special case.
\end{lem}
\begin{proof}
Write $Q=\Nm v$, take arithmetic Frobenius $P$ of determinant
$Q$, and remove quadratic twists first. At a good place only
$P$ varies, giving the smooth assertion. In the other cases
wild inertia is trivial and we write $A$ for a tame inertia
generator. All descriptions below use completions at the given
residual matrices. In the generic fibre the indicated bounded
matrices give continuous representations, since the finite
inertia or unipotent inertia satisfies the tame relation.

For the special condition of sign $\delta$ put $B=P-\delta I$,
$M=A-I$ and $c=\delta(Q-1)$. Take the rank-at-most-one locus
of the $2$ by $4$ matrix $[B\mid M]$, with
\[
                         \tr B=c,\qquad \tr M=0 .
\]
The shared image line gives
$B^2=cB,\ BM=cM,\ MB=M^2=0$. These identities follow also
directly from the minors. Thus $PMP^{-1}=QM$ and the
determinants have the required values. In characteristic zero
the eigenlines of $P$ are distinct. Choosing them gives two
parameters, and the map from the $\delta$-line to the
$\delta Q$-line gives one more. Nonzero monodromy is dense.
Over the residue field, even when $c=0$ there, the image line
has one parameter and, for this line fixed, each of $B,M$
with the given trace has one. The zero matrix pair when present
does not increase this dimension. The determinantal ring is
Cohen--Macaulay of relative dimension five, so the two trace
equations and the uniformizer are a regular sequence locally
at the points of the special fibre. This proves flatness
and Cohen--Macaulayness.

For principal series write $A_0=A-\frac12\tr(A)I$,
$P_0=P-\frac12\tr(P)I$ and $u=\frac12\tr(P)$. If the inertia
eigenvalues are $\theta,\theta^{-1}$, the trace of $A$ is
fixed. Put $D(Z)=-\det Z$ on the space of traceless matrices.
Impose rank at most one on the $3$ by $2$ matrix with columns
$A_0,P_0$, and impose
\[
                 D(A_0)=(\theta-\theta^{-1})^2/4,\qquad
                 D(P_0)=u^2-Q .
\]
The columns condition is commutation. The ambient determinantal
ring with $u$ has relative dimension five. On the special
fibre where $A_0\ne0$, its first equation leaves two parameters,
$P_0$ is a scalar multiple, and $u$ is integral over these
parameters. Where $A_0=0$ the second equation gives dimension
three. The same regular sequence argument applies. The generic
fibre is smooth by the distinct inertia lines and the free
choice of one Frobenius eigenvalue.

For the cuspidal type, $\tr P=0$ and its eigenvalues are
distinct even on reduction, after a coefficient extension.
In a basis of its eigenlines $P A_0 P^{-1}=-A_0$ makes $A_0$
off-diagonal. The product of its two entries equals
$(\theta-\theta^{-1})^2/4$. The two line parameters and this
hypersurface give the assertion. In all cases flatness and
the smooth generic description identify the rings with the
reduced flat closures. We have used the Cohen--Macaulay theorem
for generic determinantal rings \cite{bv}.
\end{proof}

\subsubsection{Reduced global points}

Fix one residual class as in Lemma~\ref{B:closure}, a finite set
of places containing the $p$-adic places and all possible
ramification, and an individual condition at each of the other
places. Let $s$ be the cardinality of this finite set. Put
$R_p^\square$ for the completed product of the unrestricted
framed fixed determinant rings above $p$, $Y$ for the completed
product of the other local rings of Lemma~\ref{B:cm} with $g$
formal variables, and $R_p(V)$ for the local product prescribed
by \eqref{B:compact}, for an irreducible smooth coefficient at
each place. All completed products here are over the coefficient
ring $\OO$ unless specified otherwise. Use the potentially
crystalline ring for a regular tame type and for a character.
For $\St$ times a character take the potentially semistable
ring of the corresponding scalar type, which includes the
potentially crystalline points. This is the inertial
correspondence with the semistable convention of
\cite[\S9]{gem}. For example the untwisted $\St$ occurs
once on both a spherical generic representation and an
unramified twist of the special representation. On the former
the trivial compact coefficient occurs as well.

\begin{lem}\label{B:global}
There are $g$ and a fixed list $f$ of $g+3s+d$ elements in
$R_p^\square\widehat\otimes Y$ such that
\[
              (R_p(V)\widehat\otimes Y)/(f)
\]
is the unframed global ring for these conditions. It is finite
over $\OO$. Any characteristic-zero point with all its $p$-adic
components realized is a reduced point giving a system in the
count, and the prescribed local rings are regular at that point
after inverting $p$. Conversely a system with these data gives
one such geometric point.
\end{lem}
\begin{proof}
Use the presentation with framings at the $s$ places.
Before restriction on the local rings it has $g=u+s-1$
additional variables and $u+d$ equations for some $u\ge0$,
as in the proof of \cite[Proposition~6.2.1]{sno}.
In this tangent and obstruction calculation the term at
each real place is one by oddness, and the dual invariants
vanish by irreducibility on the cyclotomic field.
Choose a representative of the universal unframed lift.
The $s$ changes of frame contribute $4s$ entries with one
scalar redundancy, since its endomorphisms are scalar.
Killing these $4s-1$ formal variables gives a section back
to the unframed problem. Lift them to the presentation
algebra and append them to the equations. The resulting
length is
\[
                (u+d)+(4s-1)=g+3s+d.
\]
Only now impose the local conditions. They are invariant
under change of frame, so the same section works for all
of them. In particular $f$ does not change with the
weight or the type at $p$. The prescribed local rings
give unions of components of the rings of
\cite[Definition~2.1.2]{egpz} by their generic dimensions,
three at $v\nmid p$ and $3+[F_v:\Q_p]$ at $v\mid p$.
If any local condition is empty, the global ring is zero.
Otherwise finiteness is \cite[Theorem~4.2.1]{egpz}.
The numerical hypothesis of \cite[Proposition~2.1.4]{egpz}
holds by Lemma~\ref{B:finite}.

By Lemmas~\ref{B:closure} and \ref{B:real} a point with realized
components belongs to the required collection. In particular
it has pure Weil--Deligne parameters. The unramified boundary
of a special condition would have Frobenius eigenvalues of
unequal absolute values, so does not occur. Every local
representation is generic by compatibility after descent over
the decomposition group. The corresponding characteristic-zero
points above $p$ are smooth by \cite[Theorem~1.2.7]{All}.
One can first allow variable determinant and then remove
the formally smooth unramified twist factor. Lemma~\ref{B:cm} handles the other
places.

To check reducedness of the global ring, a tangent class at
such a point restricts over $T$ to the adjoint Bloch--Kato
group. At a finite inertia place outside $p$ it is unramified
as a cohomology class by rigidity of a finite group in
characteristic zero. At a special place it is locally zero,
as with sign and determinant fixed the nonzero-monodromy locus
is a single orbit under change of basis. Above $p$ the class
is de Rham, and $H^1_g=H^1_f$ for this adjoint by genericity,
using \cite[Remark~1.2.9]{All} over the completions of $T$.
Indeed the difference in dimensions is
$\dim D_{\mathrm{cris}}(\operatorname{ad}(r)(1))^{\varphi=1}$,
which vanishes for a generic Weil--Deligne representation. Over $T$ the form is non-CM
by the special place. The group vanishes by
\cite[Theorem~B]{nt}. Restriction followed by corestriction
is multiplication by $[T:F]$, so the original tangent class
vanishes. Finally absolute irreducibility of the reduction
makes the lattice and its residual identification unique up to
the scalar ambiguity. This proves the claimed correspondence.
\end{proof}

\subsection{Specializing the patching functor}\label{B:specialize}

We seek an exact functor for the given residual class,
whose ranks count the systems over $F$. We use an auxiliary
automorphic problem with the same local fields at $p$ and good
reduction everywhere away from $p$. It need only share
the \emph{residue} with the given system.

\subsubsection{The auxiliary automorphic problem}

First make the residual representation modular over a
totally real extension split at every place above $p$.
For this step choose a parallel weight-two lift by
\cite[Proposition~7.10.1]{sno}. The hypotheses \textup{(A1)}
and \textup{(A2)} there hold by Lemma~\ref{B:finite} and
$p\ge7$. This lift is odd and finitely ramified. Its
determinant may be taken to be $\eps_p$ as in that proof,
or by twisting by a finite character of $p$-power order.
Apply
\cite[Theorem~5.1.2 and Proposition~8.2.1]{sno} to
\emph{this} lift, with splitting at the places above $p$
and with the field of the residue and $\zeta_p$ as avoidance
field. We obtain a totally real Galois extension $B_0/F$
having the required splitting, over which the residue is
modular with unchanged image. The weights and types to
be tested impose no restrictions on the choice of this
weight-two lift.

Take a further soluble totally real extension $B/B_0$ of
even absolute degree, still split over $p$, making the
residue unramified away from $p$. Indeed at every other
ramified place the local field cut out by the residue
is soluble. Realize its cyclic layers of prime degree
by Grunwald--Wang, imposing splitting at $p$ and at all
real places, and prescribing the local steps above every
place in question. Take the normal closure over $B_0$,
which remains soluble. If parity requires it, take the
compositum with a totally real quadratic extension of
$B_0$ split at every place above $p$. The
residual image remains nonsoluble because the quotient by
its restricted image is soluble. Soluble base change of
the modular lift remains cuspidal by residual irreducibility.
There is no need to make this lift unramified.

This gives the global setting of \cite[Definition~3.1]{mf}
with $\Sigma$ there empty and with the extension to
ramified $p$ of \cite[\S2.1]{gem}.
Use the dual representation in their convention. Its
determinant is $\eps_p^{-1}$, the central character is
trivial and the twist of \cite[\S6.1]{mf} is trivial.
Indeed the dual weights at $i$ are $-a_i,1+a_i$, giving
the coefficient $\Sym^{2a_i}\otimes\det^{-a_i}$ of
\eqref{B:compact}. Dualizing identifies the local deformation
problems in the two conventions.

In $B$ designate one place above each place $v\mid p$ of
$F$. Together these have exactly the local problem over
$F$. Call all other places over $p$ extra places. Let $K_B$
be the product of the maximal compact groups above $p$
over $B$, considered
modulo their centres. We recall the following properties of
the patching functor $\mathcal M_\infty$ of
\cite[Proposition~3.4 and \S6]{mf}, \cite[\S\S2.1, 9]{gem}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The functor on finite length continuous
$\OO[K_B]$-modules is exact, extends to lattices, and
commutes with reduction modulo powers of a uniformizer
$\varpi$ of $\OO$. On simple modules it is free of finite
rank over the reduction of the Taylor--Wiles power series
ring, and on lattices it is free of finite rank over that ring.
\item On a tensor product of locally algebraic types the action
factors through the completed product of their local rings
with a power series ring in variables $z$. The dimension is the
dimension of the Taylor--Wiles power series ring. The value
of the functor is maximal Cohen--Macaulay there if nonzero.
\item The generic support is the union of the components
containing automorphic points for the prescribed global problem
over $B$. Each has generic rank two. At any smooth point
of this support lying on a unique component of the ambient
generic fibre the module is locally free of rank two.
\end{enumerate}

Here are details concerning mixtures of local types and the
multiplicity. The construction in \cite[\S3.2]{mf} patches
the category of finite coefficient modules at one time.
At each finite Taylor--Wiles level the action on a lattice
factors through the indicated local rings. This is condition
\textup{(F4)} there. It follows after inverting $p$ from
local-global compatibility, and then integrally by torsion
freeness. One checks it separately at each place, so that
the crystalline and semistable conventions can be used
at different places in the same tensor product. The
dimension is unchanged, and the factorization passes to the
patched module by reduction. Freeness over the Taylor--Wiles
ring gives the asserted depth.

At a semistable place the generic fibre need not be regular
everywhere. As in \cite[\S9]{gem}, the faithful image
algebra of the patched module lies in its endomorphism ring
over the Taylor--Wiles ring. It is finite and torsion free
over that ring. Hence each component of the support dominates
the Taylor--Wiles ring and meets its characteristic-zero
augmentation. There the point is automorphic, hence smooth.
By Auslander--Buchsbaum the module is locally free at the
point, so the fibre of the module calculates its rank.
At the augmentation the action factors through the reduced
spherical Hecke algebra. Strong multiplicity one and local
type multiplicity one give a line except for the auxiliary
level of \cite[\S3.1]{mf}, which contributes a plane.

One can see the last factor directly. Choose the auxiliary
place $v_1$ of sufficiently large residue characteristic
with norm $-1$ modulo $p$ and nonzero residual trace. Such
places exist by Chebotarev. Indeed the images of
$G_{B(\zeta_p)}$ span the matrix algebra by absolute
irreducibility. Multiplying them by a complex conjugation
therefore gives some nonzero trace. No ratio of residual
Frobenius eigenvalues is then $-1$. Every lift is unramified
at $v_1$, since the first nonzero term of tame inertia
would be an eigenvector of conjugation by Frobenius with
eigenvalue $-1$. Wild inertia is trivial by its order.
The unramified principal series at the auxiliary level
has dimension two in invariants, from the two orbits of
the upper unipotent subgroup on the residue projective line.
Thus the rank is two on every supported component. The
same depth argument gives freeness at any other smooth
point on a unique component.

A family of components above $p$ is in the support if and
only if each of its components is realized separately. The
forward implication follows from (iii) and nonsolubility of
the residual image over $B$. Conversely
\cite[Theorem~4.2.1]{egpz} gives a global lift over $B$ on
these components, taking the global ramification set to
consist only of the places over $p$.
Lemma~\ref{B:real} gives potential modularity, and
\cite[Theorem~9.1]{gem} gives modularity because the residue
over $B$ is modular. Thus there is a modular point with the
required good reduction away from $p$.
The level in the construction admits this automorphic point
by \cite[Lemma~3.3 and \S6]{mf} and the local type statement
of \cite[\S9]{gem}. To see that we recover the specified
family, take the point of the patched support over this
eigensystem at the augmentation, using
\cite[Proposition~3.4(2)]{mf}. At each $p$-adic place the
point is smooth by local genericity. Thus it determines
a unique geometric component, necessarily the chosen one.
Adjoining the formal variables creates no further components.
This criterion thus allows \emph{independent} choices of the
realized components at the designated and extra places.

\subsubsection{The auxiliary variables}

Choose once a witness for the residual class from the count
over $F$. At each extra place use its type and weights at the
corresponding place of $F$, using compact $\St$ at a semistable
special place and its twist when appropriate. These choices
supply realized components by Lemma~\ref{B:real}. They may be
imposed together by the support criterion just proved.
Let $R_{\rm ex}$ denote the completed product of the extra
local rings, of relative dimension $e_0$. Neither this ring
nor the auxiliary field needs to vary when the weights vary
at the designated places.

\begin{lem}\label{B:slice}
There are $e_0$ elements $h$ in $R_{\rm ex}$ such that
$R_{\rm ex}/(h)$ is finite over $\OO$ with reduced generic
fibre supported on smooth points, meeting every geometric
component. In particular the number $e$ of its geometric
points on the families with realized extra components is
positive.
\end{lem}
\begin{proof}
Work after a finite coefficient extension as usual. These
are flat reduced equidimensional local rings, and the
completed product has these properties by the product results
of \cite[Proposition~2.2.13 and Lemma~2.2.14]{eg} and
\cite[Lemma~9.3]{gem}, applied componentwise. Equivalently
take the injection into the product over tuples of geometric
components and use flatness of completed tensor product.
Lift parameters of the special fibre to obtain a finite map
from the power series ring $\OO[[y_1,\dots,y_{e_0}]]$ to
$R_{\rm ex}$. Each component dominates the base, by dimension.
After inverting a nonzero element of the base this map is
finite \'etale, by separability in characteristic zero and
generic freeness. Specialize the $y_i$ to elements of
$\varpi\OO$ avoiding the zero locus of this element. Such
tuples are dense for nonzero power series, by the one-variable
identity theorem and induction. This gives the proposed list
$h$. The witness supplies a realized family.
\end{proof}

\begin{rem}
We use only $e>0$. No assertion that $e$ is a $p$-adic unit
is necessary, and no multiplicity-one assertion for the
special fibre of the extra local rings is used.
\end{rem}

\subsubsection{The global equations}

Let $J=\prod_{v\mid p}\PGL_2(\OO_{F_v})$. For a $J$-module
$V$ tensor with the fixed lattices at the extra places, apply
$\mathcal M_\infty$, and take the completed tensor product with
$Y$ over $\OO$. Denote the resulting module by $\mathcal M(V)$.
Define
\begin{equation}\label{B:functor}
                   \mathcal L(V)=\mathcal M(V)/(z,h,f).
\end{equation}
All equations are taken in the common presentation algebra.
One may lift $h$ to the unrestricted local rings. This avoids
any need to impose a characteristic-zero type on a general
finite coefficient module.

We give two details about the operation before cutting.
First, completed tensor product with $Y$ is exact on compact
$\OO$-modules. In fact a flat compact $\OO$-module of this
kind is a product of copies of $\OO$. Its continuous dual
with values in $\operatorname{Frac}(\OO)/\OO$ is divisible
by duality applied to multiplication by $\varpi$. It is
therefore a direct sum of copies of $\operatorname{Frac}(\OO)/\OO$,
which gives the assertion by duality. Completed tensor product
with this product amounts to taking the corresponding product
of the given module, as one sees first on finite quotients.
The same reasoning applies to tensoring with the fixed free
lattices at the extra places.

Second, put $d_p=\#\{v\mid p\}$ in $F$. The relative dimension
of the ambient ring for an algebraic type after tensoring is
\[
  (3d_p+d)+e_0+\#z+3(s-d_p)+g=\#z+\#h+\#f.
\]
The first term comes from the designated places, and the last
two terms on the left come from $Y$. This equality is why
one cuts by the \emph{unframed} equations over $F$.

\begin{prop}\label{B:exact}
The functor $\mathcal L$ is exact on finite coefficient modules.
It takes the lattices of \eqref{B:compact} to finite free
$\OO$-modules, commutes there with every reduction modulo
$\varpi^n$, and has rank
\begin{equation}\label{B:rank}
              2e\ \#\{\text{systems with the fixed data}\}
\end{equation}
for an irreducible smooth coefficient at each place. The
formula counts multiplicities and extends by additivity.
\end{prop}
\begin{proof}
At a lattice the quotient is finite by Lemmas~\ref{B:global}
and \ref{B:slice}. Before cutting, the patched value, if nonzero,
is maximal Cohen--Macaulay of dimension
$1+\#z+\#h+\#f$ after tensoring with $Y$.
Indeed $Y$ is flat Cohen--Macaulay by Lemma~\ref{B:cm}, and
one can append parameters of its special fibre to parameters
for the original module ending in $\varpi$. Thus $z,h,f,\varpi$
is a system of parameters and is regular on the module. This
gives freeness of the finite quotient over $\OO$ and the
compatibility with reduction.

To check the cuts on simple modules it suffices to use
parallel weight two. Indeed every simple $J$-module in
characteristic $p$ factors through
$H=\prod_{v\mid p}\PGL_2(k_v)$, since the kernel is pro-$p$.
It is a quotient of the regular module over the residue
field. Filter $\OO[H]$ by intersecting with a composition
series of its generic fibre, over a splitting field. The
quotients are free lattices, so the filtration stays exact
on reduction. By the classification of irreducible
representations of $\GL_2(k_v)$ with trivial central
character, all the generic constituents are products of
the smooth types in Theorem~\ref{B:brauer}. Thus each simple
occurs in the reduction of one of the lattices just treated.
This step uses their local rings and finiteness alone,
without any image hypothesis on additional global systems.
Before cutting, exactness puts the value of the simple on
the support of a reduced lattice for which the cuts are
finite. Its nonzero value
after tensoring with $Y$ has depth $\#z+\#h+\#f$, by freeness
over the reduced Taylor--Wiles ring and the Cohen--Macaulay
property of $Y/\varpi$. The list $z,h,f$ is thus regular on
it. A composition series and the exact sequence of each
successive multiplication now show that the cuts preserve
exactness for all finite coefficient modules.

After inverting $p$ the support criterion above and
Lemmas~\ref{B:real} and \ref{B:global} identify the global points
on the support with precisely the systems being counted.
The equations over $F$ use only the designated places, $Y$
and the original unrestricted global presentation. Thus each
such point combines with all $e$ allowed auxiliary points,
and conversely. Every point is reduced, the local factors
are smooth there, and the patched rank is two. Geometric points count with
the degree of their residue field before splitting, so the
calculation gives the $\OO$-rank in \eqref{B:rank}.

In particular one fixes the witness, the auxiliary problem,
the projection and the specialization $h$ once for this
residue. The designated weights do not enter the definition
of $e$. The coefficient ring can be chosen to contain the
embeddings and to split the finite groups for the compact
types and the simple modules. Geometric points and components
can be counted after further scalar extension. In the trace
calculation one may likewise extend scalars on the values of
the functor to accommodate the coefficients of a finite
identity, keeping the same $e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B:brauer}]
Work throughout with the single specified class. A member in
that class supplies the witness for the construction common
to all terms. In Proposition~\ref{B:exact} the auxiliary problem
and $e$ are fixed for this class. Exactness on reduction and
the equality of rank with the dimension of the reduction give
an additive functional. Divide by $2e$ in characteristic zero.
An integral identity in the Grothendieck group thus gives an
equality of integral counts before reduction, even if $p$
divides $2e$. The construction involves no other residual class.
For a finite sum of such equalities, first separate the local
conditions away from $p$. One can then multiply each equality
by the appropriate class value. For multipliers constant only
modulo the maximal ideal one reduces the integral equalities
before multiplying, as in Theorem~\ref{uniform}.
\end{proof}

\subsubsection{Alternative proof of the split comparison}

When $p$ splits completely in $T/\Q$ there is a direct proof
of Theorem~\ref{B:brauer}. Fix the residue as before. By
Lemma~\ref{B:closure} every point of the characteristic-zero
global ring belongs to the count, with no restriction to a
specified support. Use $A=R_p(V)\widehat\otimes Y$. At these
points the generic fibre of $A$ is regular and the global
quotient is reduced, by the tangent calculation of
Lemma~\ref{B:global}. Hence the count is
\begin{equation}\label{B:kos}
                         e((\bar f),A/\varpi) ,
\end{equation}
the Hilbert--Samuel multiplicity of the parameter ideal.
Indeed the homology of the Koszul complex of $f$ is finite
over $\OO$, and the positive homology vanishes after inverting
$\varpi$ since the parameters are regular at the points in
question. The Euler characteristic of its reduction is the
alternating sum of these ranks, by flatness of its terms and
cancellation of the two contributions of each torsion summand.
The parameter ideal formula gives \eqref{B:kos}.

By associativity, \eqref{B:kos} is linear in the top cycle of
the special fibre in the common presentation ring. At each
place above $p$ use the geometric Breuil--M\'ezard formula
\cite[Theorem~1.2]{todd} in its crystalline or semistable
form. The product formula for cycles gives the claimed linear
relations. For any finite identity the equations cut out the
closed point on the union of the supports that occur, by
finiteness. Thus the same linear functional can be used without
needing to define multiplicities on components outside that
union.

\subsection{Traces of operators}\label{B:operators}

\subsubsection{Integral character comparisons}

Let $J$ be a profinite group and let $\mathcal L$ be exact
and $\OO$-linear from finite length continuous $\OO[J]$-modules
to finite length $\OO$-modules. Suppose we have free lattice
values commuting with reduction for the representations being
tested. For a natural endomorphism $U$ one has
\begin{equation}\label{B:char}
  \left|\sum_\nu c_\nu\Tr(U\mid\mathcal L(V_\nu))\right|_p
       \le \sup_{i\in J}
              \left|\sum_\nu c_\nu\tr V_\nu(i)\right|_p .
\end{equation}
We give the argument in a form allowing the $c_\nu$ to lie
in any finite extension of the coefficient field. For each
$n\ge1$ reduce the entire finite list modulo $\varpi^n$. Choose
a common finite quotient $H$ acting on the reduced lattices.
On modules over $\Lambda=(\OO/\varpi^n)[H]$ the functor is
tensor product with its value on the regular module, by using
presentations. This right module is projective by exactness,
since the ring is Artinian and all finitely generated left
modules in this argument have finite length.
Extend its endomorphism by zero on a projective complement
in a finite free module. The trace after tensoring is now a
fixed integral linear combination of group character values,
as seen from the diagonal entries of the matrix over $\Lambda$.
The same coefficients work for every $\nu$. Lifting those
coefficients to $\OO$ and using the ultrametric inequality,
the left side of \eqref{B:char} is bounded by the maximum of
its right side and $|\varpi|_p^n\max_\nu|c_\nu|_p$. Letting
$n$ tend to infinity proves the inequality.

In \eqref{B:functor} a polynomial of integral Frobenius traces
at good places away from $p$ gives such an endomorphism.
Use the universal matrices for the deformation problem over
$F$, lifting their traces to the presentation algebra. Fixed
special signs and fixed inertial data away from $p$ can be
handled separately and summed at the end. At a lattice the
trace of the endomorphism is $2e$ times the required trace
over the global points by the proof of
Proposition~\ref{B:exact}. For a compact class function, expand
it in the characters $\chi_W(g^{-1})$. The irreducible
representations of $\GL_2(k_v)$ with trivial central character
are self-dual. This follows also from conjugacy of a matrix
to its transpose and the inverse-transpose formula in rank two.
By character orthogonality the trace of this compact test is
the corresponding linear combination of multiplicities.
The same characters occur in \eqref{B:char}, since
$\tr V_{\wt}(g)=H_\wt(x(g))$. This proves
\eqref{B:estimate} for compact tests. The factor $|2e|_p^{-1}$
is harmless and there are only finitely many residual classes
by Lemma~\ref{B:finite}.

\subsubsection{The coefficient map for a double coset}

We detail the extension of \eqref{B:char} to a product of the
other two kinds of tests in Theorem~\ref{B:bound}. Write $I$
for the product of the Iwahoris for translations and the
maximal compacts elsewhere above $p$, modulo compact central
units. For $t$ a product of the diagonal representatives,
put $I'=I\cap t^{-1}It$. At places carrying variable smooth
coefficients take $t=1$. For an open subgroup $H$ of $J$ put
\[
             \mathcal L_H(L)=\mathcal L(\Ind_H^J L).
\]
Here induction is of finite index and exact. Before patching
this operation amounts to replacing the level at the designated
places by $H$, by evaluation at the identity in the induced
representation.

Write $I''=tI't^{-1}=I\cap tIt^{-1}$. On an $I$-module
$V$ consider the two $I'$-actions given by $i\mapsto V(i)$
and $i\mapsto V(tit^{-1})$. Denote the latter module by $V^t$.
For the lattices being tested, $V$ is the algebraic
coefficient tensored with a smooth coefficient $W$ at the
unchanged places. A common multiple $T=\varpi^a V_{\wt}(t)$
for any fixed finite list is integral, acts as the identity
on the smooth factor apart from the indicated scalar, and
intertwines the two actions. The scaled operator is the
composite
\[
 \mathcal L_I(V)
   \longrightarrow \mathcal L_{I'}(V|_{I'})
   \xrightarrow{\mathcal L_{I'}(T)}
            \mathcal L_{I'}(V^t)
   \longrightarrow \mathcal L_I(V).
\]
The first arrow is pullback to the smaller level. The last
uses right translation by $t$ to go from $I'$ to $I''$,
followed by summation back to $I$. Both outer arrows are
integral and natural in \emph{all} finite $I$-modules.
Only the middle arrow uses the algebraic coefficient.
Dividing by $\varpi^a$ in characteristic zero gives the
operator of $ItI$ with $\operatorname{vol}(I)=1$.
In the convention
$F(gu)=V(u)^{-1}F(g)$ the resulting operation is
\[
    F(g)\longmapsto
        \sum_{i\in I/(I\cap tIt^{-1})} V(i)\,V(t)\,F(git),
\]
where $V(i)$ also includes the unchanged smooth factors.
In particular each term uses a matrix from $ItI$ and
there is no scalar depending on the weight.
At every finite Taylor--Wiles level the outer arrows
are ordinary operations on functions. In the last arrow
$F(g)\mapsto F(gt)$ gives the asserted change of level
because $i''t=t(t^{-1}i''t)$ for $i''\in I''$.
All the maps commute with the diamond operators,
the away Hecke operators, and localization at the chosen
auxiliary eigenvalues. They also commute with the Galois
ring action, since the unframed ring for the absolutely
irreducible residue is topologically generated by the
Frobenius traces away from the finite data. Extend by
the identity on the common framing variables. This gives
linearity over the framed deformation ring and hence over
its common presentation algebra. In particular the maps
descend to the quotients by the same open ideals in the
Taylor--Wiles power series ring and pass through the
ultraproduct and inverse limit in \cite[\S3.2]{mf}.
Tensoring with $Y$ and performing the cuts
\eqref{B:functor} preserves them. There is no division by
the index of $I'$.

Consequently \eqref{B:char} holds for these operator traces
with the supremum taken over $ItI$. To see this, reduce
modulo $\varpi^n$ and choose an open normal subgroup $N$
of $I$ acting trivially on every reduced lattice in the
comparison. On the two middle terms use the finite quotient
of $I'$ by $I'\cap N\cap t^{-1}Nt$. Present each functor
as a summand of finite sums of the underlying-module functor
as in \eqref{B:char}. Use one and the same presentation of
$\mathcal L_{I'}$ on the two middle terms. On the ambient
sums the middle map is then componentwise $T$, restricted
to the summands, by naturality of the presentations.
All remaining maps, including the inclusions and projections
of the summands, are natural in modules over $I/N$.
After insertion of the summand presentations, each map
between the ambient sums is a matrix over
$(\OO/\varpi^n)[I/N]$, as one sees on the regular module.
The trace of the composite is therefore a linear combination of
\[
           \varpi^a\tr V_{\wt}(i_1 t i_2)\,
                        \chi_W(i_1 i_2),\qquad i_1,i_2\in I ,
\]
where the last character only concerns the unchanged factors.
The coefficients are integral and independent of the weight
and the smooth coefficient. Including an integral natural
endomorphism away from $p$ has the same property. Taking the limit in $n$ as in
\eqref{B:char} gives the bound with both sides multiplied
by $|\varpi|_p^a$. Cancelling this factor gives a bound
independent of how large a scaling the weights required.

\subsubsection{Identification of the traces}

We must verify that the operators just constructed give the
desired characteristic-zero traces \emph{after} the change of
global equations. Checking local-global compatibility only on
the original automorphic specialization of the patched module
would not justify this step.

At a spherical factor the double coset of
$\operatorname{diag}(1,\varpi_v^j)$, $j>0$, acts on the good
line by $B_j-B_{j-2}$, where $B_{-1}=0$. This follows from
the spherical recursion, or by partitioning the shell of
valuation $j$ according to divisibility by the central
uniformizer. A central shift acts trivially. At an Iwahori
factor the smooth coefficient is the permutation module
$\Ind_{I_v}^{K_v}1$. The projection onto the constants
is averaging on $Q_v+1$ points. Since $Q_v+1$ is a
$p$-adic unit this gives a decomposition even over $\OO$,
with the augmentation lattice giving $\St$ over the
fraction field. At a good point both lines occur, and at
a special point only the second. The trace on the good plane
is $C_j$ of \eqref{B:ci}. Indeed the two Iwahori cells of
normalized induction give diagonal entries
$Q_v^{1/2}\chi_1(\varpi_v),Q_v^{1/2}\chi_2(\varpi_v)$ for
the first translation, and positive translations multiply
by addition of lengths. At the reducible induction with roots
$\delta_v,Q_v\delta_v$, the one-dimensional constituent gives
$(Q_v\delta_v)^j$, leaving $\delta_v^j$ for the special
constituent.

More precisely the two diagonal blocks at an unramified
point are
\begin{equation}\label{B:blocks}
         L_j=\frac{Q_v}{Q_v+1}(B_j-B_{j-2}),
                \qquad C_j-L_j .
\end{equation}
Averaging the translation on both sides by $K_v$ gives
the ratio of its mass $Q_v^j$ to that of the spherical
coset $Q_v^j+Q_v^{j-1}$, proving the first formula.
At the special roots the second polynomial gives exactly
$\delta_v^j$. Thus the second block is expressed by the
same polynomial on the whole generic locus of the semistable
problem. Only diagonal blocks contribute to traces, also for
products at distinct places.

We explain why these polynomials give elements of the
local rings after inverting $p$. At every place where
$t$ is nontrivial the type is unramified and the point is
semistable over $F_v$ itself. Let $r$ be the universal
representation in the Tate module convention. Choose
$A\ge\max_{i:v(i)=v} a_i$. Apply
\cite[Theorem~2.5.5(2)]{Kis} to $r\otimes\eps_p^A$.
The theorem uses the contravariant module. With our
Hodge--Tate sign the corresponding covariant module is
that of $r^\vee\otimes\eps_p^{-A}$, with weights
$A-a_i,A+1+a_i$. Thus on the reduced semistable quotient
there is a finite projective module with semilinear
Frobenius $\Phi$ and the asserted specialization at closed
points. Put $f_v=[k_v:\F_p]$. In any unramified factor
of this module the function
\[
                    Q_v^{-A}\tr(\Phi^{f_v})
\]
is the geometric Frobenius trace for $r^\vee$, hence the
arithmetic trace used in \eqref{B:ci}. The fixed determinant
gives product $Q_v$ for the two roots after removing the
twist. Consequently all symmetric polynomials just used
belong to the localized ring, even across the intersection
of crystalline and special components. The same calculation
applies on the crystalline quotient.

We give the descent of the operator identity in detail.
At a place with Iwahori level use the integral tensor identity
\[
  \Ind_{I_v}^{K_v}(V|_{I_v})
                     \simeq V\otimes\Ind_{I_v}^{K_v}1 .
\]
The two projections on the second factor are natural operations
for the patching functor. In a product of places use the tensor
products of these projections. Fix one resulting summand $L$,
and let $P$ denote the product of the corresponding functions
on its local rings, using \eqref{B:blocks} for the translations
and the spherical polynomial for the other double cosets.
At each finite Taylor--Wiles level the compression of the
operator to $L$ agrees with $P$ by classical local-global
compatibility. The coefficient action
$V_{\wt}(t)$ converts the translation on forms with
algebraic coefficients to the smooth operator. Indeed the
change of variables $F(g)\mapsto V_{\wt}(g_p)F(g)$ removes
the algebraic matrices from the displayed coset sum. The
central twist is trivial.
Thus each diagonal block is scalar on the local multiplicity
line, with the same scalar on all copies contributed at the
other places. The decomposition into classical eigenspaces
in characteristic zero gives equality of operators on the
unframed space. Changing frames leaves the Frobenius traces
unchanged. Equivalently, equality on the framed module can
be checked by specializing the framing variables to arbitrary
elements of $\varpi\OO$, since these tuples detect power
series by the argument of Lemma~\ref{B:slice}.

Choose $c\ge a$ so that $\varpi^c P$ is integral and lift it
to the common unrestricted framed local ring. The same $c$
and the same lift work at every Taylor--Wiles level. On
the framed lattice the compression of the scaled double
coset operator, multiplied by $\varpi^{c-a}$, equals the
action of this lift, by torsion freeness. This is now an
identity of integral maps, valid modulo every open ideal
used in patching. Consequently it holds on the patched
summand, and then after tensoring and taking the quotient
in \eqref{B:functor}. On this quotient the action factors
through the prescribed local rings. Inverting $p$ recovers
the action of $P$ on each of the new global points.

At a good point both Iwahori blocks contribute with rank
$2e$, at a special point the second contributes with that
rank. This proves \eqref{B:estimate} for the full list of tests,
by the integral comparison above and the finite sum over
residual classes. Finite sums over the double cosets in a
spherical shell preserve the bound by the nonarchimedean
triangle inequality. This finishes the proof of
Theorem~\ref{B:bound}.

\subsection{Interpolation in the labelled weights}\label{B:interp}

We use the preceding bounds at a set of primes of positive
density. The argument only uses finitely many of the primes
to obtain a finite support. The remaining primes control its
field of definition.

\begin{thm}\label{B:grid}
Fix a test $f$ of determinant ideal $\aaI$ as above. Suppose the
counts and tests include their coefficient conjugates over the
normal closure of $F$, or more generally that the moments lie
in a fixed number field and their conjugates are of the same
form with permuted labels and a fixed finite list of conjugate
tests. Assume there is a set $\cP$ of primes split completely
in $F$ of lower Dirichlet density $\delta>0$, prime to the
finite data and $\aaI$, admissible at every coefficient
embedding. Then
\[
             D_f(P)=\sum_{X\in\cD_f} c_f(X)P(X)
\]
for a finite set of algebraic points in $[0,4]^\Sigma$ with
nonzero algebraic coefficients, uniquely determined. Every
archimedean conjugate of each coordinate belongs to $[0,4]$,
and at every finite embedding $\iota$ one has
\begin{equation}\label{B:den}
       v_p(\iota X_i)\ \ge\
           -\frac{\ord_{v(i)}\aaI}{e(v(i)/p)},\qquad v_p(p)=1.
\end{equation}
Every prime of $\cP$ splits completely in the field generated
by all the coordinates and their conjugates. In particular
for fixed $F,\aaI$ and a fixed positive lower bound for
$\delta$, a single finite grid contains all such supports,
independently of the other local data.
\end{thm}

\begin{proof}
There are two elementary growth estimates. For polynomials of
degree at most $n$, at each infinity embedding, one has
\begin{equation}\label{B:infg}
          |D_f(P)|\ll_f(1+n)^b
                         \max_{[0,4]^\Sigma}|P|
\end{equation}
with some $b$. Indeed
$h_a(2+2\cos t)=1+2\sum_{j=1}^a\cos(jt)$, so the coefficients
in the basis $H_\wt$ are iterated differences of Fourier
coefficients bounded by a fixed multiple of this maximum.
Use Lemma~\ref{B:finite} and purity to bound the moment of
each basis element polynomially. For a finite prime $p$ and
an embedding $\iota$, the other bound is
\begin{equation}\label{B:fing}
 v_p\left(D_f\left(\prod_i X_i^{n_i}\right)\right)
       \ \ge\ -b_p-
       \sum_i n_i\,\frac{\ord_{v(i)}\aaI}{e(v(i)/p)} ,
\end{equation}
with $b_p=0$ outside a finite set. We suppress $\iota$ on
the left. Away from $p$ the good traces are integral by a
stable lattice. At $v\mid p$ a good factor has both arithmetic
roots of valuation at least
$-\sum_{i:v(i)=v}a_i/e(v/p)$. This is the lowest Newton
bound from weak admissibility applied to the cohomological
dual, whose labelled weights are $-a_i,1+a_i$. Explicitly,
use the Frobenius-stable subobject for the smaller slope.
Its filtration at each label contributes at least $-a_i$.
For this subobject weak admissibility bounds the valuation
of the eigenvalue of the residue-degree power of crystalline
Frobenius \emph{below} by the sum of the labelled
contributions divided by the ramification index. Equality
is required for the full module. In the equal-slope case the bound follows
from the determinant. Multiplication by the degree of the
local polynomial gives the loss in \eqref{B:fing}.
A special sign contributes a unit. The triangular basis
change from monomials to the $h_a$ is integral and never
increases an individual index. The fixed test coefficients
account for $b_p$.

Choose positive integers $A,B$ so that all moments of
$B D_f$ on monomials in $Y_i=A X_i$ are algebraic integers.
For $\ell\in\cP$ we may discard the finitely many primes
dividing $AB$. Theorem~\ref{B:bound}, using the compact
constant function at every place over $\ell$, gives
\[
       |D_f(P)|_\ell\le C_\ell
                    \sup_{x\in\Z_\ell^\Sigma}|P(x)|_\ell
\]
at every embedding. Enlarge $C_\ell$ over the finitely many
embeddings of the moment field. In the next step only a fixed
finite set of these constants occurs.

Take $R>4A+1$ and a finite nonempty $L\subset\cP$ with
$\sum_{\ell\in L}(\log\ell)/(\ell-1)>\log R$, possible by
positive lower density. In one variable $Y$ use the lattice
of polynomials with basis
\[
            \frac{Y(Y-1)\cdots(Y-j+1)}
                  {\prod_{\ell\in L}\ell^{v_\ell(j!)}},
                    \qquad 0\le j\le n .
\]
They are integer-valued on $\Z_\ell$ at $\ell\in L$ and
have integral coefficients elsewhere. In the coordinates
$a_j R^j$ for $\sum_j a_jY^j$, the logarithm of the covolume is
\[
        \frac{n(n+1)}2
           \left(\log R-\sum_{\ell\in L}\frac{\log\ell}{\ell-1}\right)
                 +O_L(n\log(2n)).
\]
This follows by triangularity and Legendre's formula.
Minkowski's theorem applied to the box of radius $1/(2(n+1))$
gives a nonzero polynomial $G$ of supremum at most $1/2$
on $[-R,R]$. It is nonconstant since its constant term is
integral.

Let $m=\deg G$. For $0\le b_i<m$ the numbers
\[
         D_f\left(\prod_i Y_i^{b_i}G(Y_i)^{j_i}\right)
\]
have a common bounded denominator, independent of the $j_i$.
Away from $L$ this follows from $A,B$ and at $L$ from the
fixed constants $C_\ell$. By \eqref{B:infg} all conjugates
tend uniformly to zero as $\sum j_i$ tends to infinity.
The numbers are therefore zero beyond a common bound.
The indicated bounded monomials span the polynomial ring
as a module over the $G(Y_i)$ by univariate division, so
$D_f$ annihilates the ideal generated by sufficiently high
powers of $G(Y_i)$ for all $i$.

We justify the removal of derivatives. The $\ell$-adic
bound gives a continuous functional on continuous functions
on $\Z_\ell^\Sigma$ with values in a sufficiently large
finite extension of $\Q_\ell$, by polynomial density.
It annihilates continuous multiples of the same powers.
Outside their common zeros one of these powers is invertible
locally, so the functional vanishes on functions vanishing
on a neighborhood of the common zeros, by a clopen partition.
Continuity then gives dependence on the values at just the
finitely many common zeros. This yields the proposed formula,
with algebraic coefficients by interpolation in the algebraic
points using the algebraic moments. Transport to $\bQ$ and
use uniqueness. The same argument at every $\ell\in\cP$,
at each embedding, shows that all conjugates of all support
coordinates belong to $\Z_\ell$. Indeed if $A$ was divisible
by a discarded prime, one can still use the polynomials
$G(A X_i)$ on the original unit box there. This proves the
splitting assertion.

At infinity, multiply a fixed polynomial isolating a support
point by increasing degree Chebyshev polynomials on $[0,4]$
in one coordinate. A coordinate outside the real interval
would give exponential growth, contradicting \eqref{B:infg}.
This works at every conjugate embedding. Similarly multiply
an isolating polynomial by $X_i^n$ and use \eqref{B:fing} to
obtain \eqref{B:den}. The fixed denominator and the degrees of
the isolating polynomial disappear on division by $n$.
Finally Chebotarev bounds the degree of the normal field of
the coordinates by $1/\delta$. The archimedean and denominator
bounds give bounded height for fixed $\aaI$. Northcott's
theorem proves the assertion about a common grid.
\end{proof}

\subsubsection{Local restrictions on the support}

\begin{cor}\label{B:local}
Suppose Theorem~\ref{B:grid} applies to the tests under
consideration. At any additional admissible prime $p$,
including a ramified one, the support at the chosen embedding
belongs to the image by $(x_i)_i$ of the domain on the right
of \eqref{B:estimate} where the compact factors are nonzero.
For a compact test $w$ which is a continuous function of
$(x_i)_i$ on the domain, its coefficient at each point is
the coefficient with that test replaced by $1$, multiplied
by the value of $w$ there. In this assertion take admissibility
for the two tests together. Missing coefficients are zero.
\end{cor}
\begin{proof}
Work in a finite extension containing the images of the local
fields and the support coordinates. Polynomials are dense on
compact subsets of its finite Cartesian powers. For example
after scaling to the unit ball with residue cardinality $Q$
and uniformizer $\pi$, iterate the polynomial
$(x^Q-x)/\pi$. For two arguments congruent modulo $\pi$
the valuation of the difference drops by one under this map,
in the normalization $\ord(\pi)=1$. Thus finitely many
residues of successive iterates separate the classes modulo
any specified power. Residue field interpolation, followed
by large $p$-power exponents, approximates the corresponding
clopen indicators uniformly. Products and finite sums give
the assertion. Use \eqref{B:estimate} on the compact image
together with the finitely many support points. A clopen
set separating a point from the allowed image gives zero
coefficient there. For the second assertion approximate
$w$ by polynomials in the coordinates and apply
\eqref{B:estimate} to the difference, with the other factors
unchanged. This gives the claimed equality by interpolation.
\end{proof}

Let $c_4(f)$ denote the coefficient at $(4,\ldots,4)$.
We give three consequences. In each, suppose
that the finite support statements hold and the comparison
is admissible at the rational prime $p$ below $v$. Let $P$
denote fixed tests at other places, which may include other
places above $p$ of the kinds in Theorem~\ref{B:bound}.
Write $G_v$ for the good condition with no operator and
$J_v$ for the special condition with both signs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $j$ is odd, $c_4(B_j P)=0$. Indeed on the determinant
shell $x$ has odd valuation in $F_v$ or is zero, excluding $4$.
\item If $j\ge2$ is even, then
\begin{equation}\label{B:even}
                  c_4(C_jP)=-c_4(J_vP),
\end{equation}
where $C_j$ on the left is used on good representations.
On the positive Iwahori translation every matrix has trace
a unit and determinant valuation $j$, so that $x$ has
valuation $-j$. Apply Corollary~\ref{B:local} to the sum in
\eqref{B:ci} and use $\delta_v^j=1$.
\item If the other tests are only counts, then
\begin{equation}\label{B:special}
               c_4(J_v P)=(Q_v-1)c_4(G_v P).
\end{equation}
Choose a polynomial $R$ equal to one at $(4,\ldots,4)$
and zero at all other points in the union of the two
supports. Fix one label $i$ above $v$. Multiply $R$ by
the finite average
\[
       E_N(X_i)=N^{-2}\sum_{a=0}^{N-1}h_a(X_i),
                         \qquad N=Q_v^2-1.
\]
This leaves the interpolation values unchanged. At a
$p$-regular projective class at $v$ let $z$ be the
Teichm\"uller lift of the eigenvalue ratio at $i$.
The eigenvalues of a lift lie in the quadratic extension
of the residue field, so $z^N=1$. The Brauer character
of the average is
$N^{-2}(\sum_{j=0}^{N-1}z^j)(\sum_{k=0}^{N-1}z^{-k})$.
It vanishes unless $z=1$, which by semisimplicity is
precisely the projective identity. Hence in the rationalized
Grothendieck group
\[
        E_N(X_i)\otimes([\St]-[1])=(Q_v-1)E_N(X_i).
\]
One may clear $N^2$ before applying Theorem~\ref{B:brauer}.
Tensor with the other compact coefficients above $p$,
using $\St-1$ at the other special places, and multiply
by $R$ by linearity in the weight basis. The theorem
gives \eqref{B:special}, since $\St$ counts good and
special points and the trivial type counts good points.
\end{enumerate}
The last argument requires no continuity of operators away
from $p$. In particular the comparison of constants in
\eqref{B:special} only concerns counts, whereas \eqref{B:even}
allows additional spherical Hecke factors.

\section{Lifting with cyclotomic residual semisimplification}\label{app:C}

\subsection{Statement and strategy}

Write $\varepsilon:G_F\longrightarrow\Z_p^\times$ for the
cyclotomic character and $\omega$ for its reduction. We normalize
the Hodge--Tate number of $\varepsilon$ to be $-1$ and use the
Galois representation with determinant $\varepsilon^{-1}$ for
a Hilbert modular form of parallel weight two and trivial central
character. On geometric Frobenius at $w\nmid p$ the value of
$\varepsilon^{-1}$ is $q_w=\#k(w)$.

\begin{thm}\label{C:main}
Let $F$ be totally real of degree $d$ and let $Z$ be a
finite set of finite places with $d+\#Z$ even. Let $p\ge5$
split completely in $F$.
Suppose
\begin{equation}\label{C:avoid}
        p\nmid\#K_2(\OO_F),\qquad
        p\nmid q_w(q_w^2-1)\quad(w\in Z).
\end{equation}
Let $\rho:G_F\to\GL_2(\overline{\Q}_p)$ be continuous and absolutely
irreducible, defined over a finite extension of $\Q_p$.
Suppose that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\det\rho=\varepsilon^{-1}$, and
$\overline\rho^{\,\mathrm{ss}}\simeq 1\oplus\omega^{-1}$,
\item $\rho$ is unramified outside $Z$ and the places above $p$,
and $\rho|_{G_{F_w}}^{\mathrm{ss}}\simeq 1\oplus\varepsilon^{-1}$
at each $w\in Z$,
\item at each place above $p$, $\rho$ is de Rham with distinct
Hodge--Tate numbers, and, if reducible there, is a nonsplit extension.
\end{enumerate}
Then $\rho$ is modular.
\end{thm}

Here and below modularity means association to a regular algebraic
cuspidal automorphic representation of $\GL_2(\A_F)$ with the
indicated normalization. The theorem concerns fixed $F$ and $Z$,
so \eqref{C:avoid} costs only finitely many primes.

\begin{cor}\label{C:abelian}
In Theorem~\ref{C:main} replace \textup{(iii)} by either of
the following conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The representation is of parallel weight two, becomes
Hilbert modular over a totally real extension and has nonzero
monodromy at a place of $Z$.
\item It is the dual of a two-dimensional Tate-module factor
of a non-CM abelian variety of $\GL_2$-type over $F$, for a prime
of its multiplication field over $p$.
\end{enumerate}
Then $\rho$ is modular of parallel weight two.
\end{cor}

\begin{cor}\label{C:anylevel}
Fix any totally real field $K$ and any finite set $B$ of
finite places of $K$. For every sufficiently large prime $p$
split completely in $K$ the following holds. Let $\rho$ be a
continuous absolutely irreducible two-dimensional representation
of $G_K$ over a finite extension of $\Q_p$ with
\[
             \det\rho=\eps^{-1},\qquad
             \overline\rho^{\,\mathrm{ss}}\simeq 1\oplus\omega^{-1}.
\]
Suppose $\rho$ is unramified outside $B$ and the places above $p$.
Then $\rho$ is modular if it satisfies the local condition
\textup{(iii)} of Theorem~\ref{C:main}. The same conclusion holds
under condition \textup{(a)} or \textup{(b)} of
Corollary~\ref{C:abelian}, with $B$ in place of $Z$.
\end{cor}

There is no parity restriction or prescribed local type at
$B$ in Corollary~\ref{C:anylevel}. The finite exclusion on $p$
will be independent of $\rho$ and its weights.

There is no abelian hypothesis on $F/\Q$. The combination of
complete splitting, the fixed cyclotomic ratio and \eqref{C:avoid}
allows us to work with unrestricted deformations above
$p$ throughout. This gives room in the dimension estimates even
when the character cutting out the reducibility problem is
trivial on $G_{F(\zeta_p)}$. In particular the ordinary theorem
\cite[Theorem~1.2.1]{DT} does not apply directly.

We keep the deformation calculation over $F$. A second field
$F'$ serves a different purpose. A fixed soluble extension
suffices to make the tame representations on \emph{every}
characteristic-$p$ curve trivial at the prescribed places.
Consequently we can apply Pan's theorem at a one-dimensional
prime \cite[Theorem~4.1.7]{Pan} directly over $F'$. The ideal
we propagate over $F$ is the extension of the Hecke ideal
over $F'$. For the change of residual extension, compare
\cite[\S\S5.4--5.5]{Pan} and \cite[\S\S2.5, 3.4]{DT}.
For the role of a connected family compare also the
characteristic-two argument of \cite[Lemma~7.5]{OAI}.
Here we use the projectivization of one off-diagonal module
of the universal Cayley--Hamilton algebra. It is an
isomorphism on the irreducible locus. Its closed fibre is
the projective space of extensions and the completions
there are the unframed deformation rings, with unrestricted
ramification at $p$. Global duality controls their
connectedness. This proves a statement on the entire
pseudodeformation ring, Proposition~\ref{C:move}.
Finally we follow
\cite[\S\S3--4]{Die} at the places over $p$ and descend
modularity. No estimate on the tame kernel of $F'$ is needed.

\subsection{The direction of the extension}\label{C:sec:direction}

Let $S=Z\cup\{v:v\mid p\}$, and put $\G=G_{F,S}$, allowing
ramification at infinity. Fix a sufficiently large coefficient
ring $\OO$ with uniformizer $\varpi$ and residue field $k$. We
allow finite extensions when choosing residual lattices.
Write
\[
        \chi=\omega^{-1},\qquad
        V=H^1(\G,k(-1)),\qquad h=\dim_k V .
\]
An element $b\ne0$ gives a nonsplit extension of $1$ by $\chi$.
Fix a complex conjugation $c$ and represent each class by the
unique cocycle vanishing at $c$. Thus
\begin{equation}\label{C:res}
        \rb_b(g)=
        \begin{pmatrix}\chi(g)&b(g)\\0&1\end{pmatrix},
      \qquad
        \rb_b(c)=\operatorname{diag}(-1,1).
\end{equation}
The normalization is possible since $p$ is odd.

\begin{lem}\label{C:k2}
Restriction gives an isomorphism
\[
           V \longrightarrow
              \bigoplus_{v\mid p}H^1(F_v,k(-1)).
\]
In particular $h=d$.
\end{lem}
\begin{proof}
At $w\in Z$ the invariants of $k(-1)$ and of its Tate dual
$k(2)$ vanish by \eqref{C:avoid}. The local Euler characteristic
therefore gives $H^1(F_w,k(-1))=0$. Inflation identifies $V$
with the cohomology for the set of places above $p$ alone.
By Poitou--Tate duality the kernel in the statement is dual to
the kernel of localization in degree two for the latter set
with coefficients $k(2)$. We claim that even the global group
in degree two is zero.

In fact the degree-two Chern class, or the degree-two case of
Quillen--Lichtenbaum, gives a surjection
\[
 K_2(\OO_F[1/p])\otimes\Z_p\longrightarrow
 H^2(G_{F,\{v\mid p\}},\Z_p(2))
\]
at odd $p$ \cite{Soule}. By localization the cokernel of
$K_2(\OO_F)\to K_2(\OO_F[1/p])$ injects into
$\bigoplus_{v\mid p} k(v)^\times$, of order prime to $p$.
The tame kernel is finite and \eqref{C:avoid} kills its $p$-part.
As the $p$-cohomological dimension is at most two, reduction
gives the claimed vanishing also with coefficients $k(2)$.
At every $v\mid p$ both local invariant spaces vanish,
and $\dim_k H^1(F_v,k(-1))=[F_v:\Q_p]=1$. This gives
the bound $h\le d$ needed below. In fact the global
Euler characteristic for $k(-1)$ is $-d$, since every real
conjugation acts by $-1$. There are no global invariants,
so $h=d+\dim_k H^2(\G,k(-1))\ge d$, giving the isomorphism.
\end{proof}

This use of the tame kernel depends on choosing $\chi$ as
the subcharacter in \eqref{C:res}. The other direction would
lead to a localization problem for global units. We will not
need a uniform estimate on class groups in a tower of fields.

\subsection{Trace conditions and dimensions}

\subsubsection{Local deformations away from the coefficient prime}

Let $P$ denote the pseudodeformation ring of $1+\chi$ on
$\G$ with determinant $\varepsilon^{-1}$ and with
\begin{equation}\label{C:tame}
           t(g)=1+\varepsilon^{-1}(g)
                 \qquad(g\in G_{F_w},\ w\in Z).
\end{equation}
Let $R_b$ denote the deformation ring of \eqref{C:res} with the
same determinant and trace conditions. It is representable since
the endomorphism ring of \eqref{C:res} is $k$. We use the natural
map $P\to R_b$. Pseudorepresentations may be described by traces,
as $p>2$.

\begin{lem}\label{C:smooth}
At $w\in Z$ the framed deformation ring with fixed determinant
and \eqref{C:tame} is a power series ring over $\OO$ in three
variables. On the characteristic-zero fibre it parametrizes
the Steinberg lifts of the given sign and their unramified
boundary. Its formation is imposed by the same trace equations
on framed deformations and pseudodeformations.
\end{lem}
\begin{proof}
The residual restriction is split by the vanishing used in
Lemma~\ref{C:k2}. Put arithmetic Frobenius in an eigenbasis,
with eigenvalues $1,q_w^{-1}$ in that order. They are determined
by the trace and determinant, and their difference is a unit.
The two eigenlines vary freely in their formal neighborhoods,
giving two parameters. Inertia has pro-$p$ image on Artin
lifts, since it is residually trivial. Thus its action factors
through the tame $\Z_p$ quotient. Write the matrix of a generator
as $1+N$. Its trace and determinant give $N^2=0$. Conjugation
by Frobenius takes $N$ to $q_w N$. The two diagonal entries
and the lower left entry vanish since $q_w-1$ and $q_w^2-1$
are units. The upper right entry is free, and the resulting
matrices satisfy every equation in \eqref{C:tame}. This computation
also proves the assertion on the boundary. Since we used just
trace equations with fixed determinant, the restricted framed
global ring is the base change of its unrestricted counterpart
by the corresponding quotient of the pseudodeformation ring.
\end{proof}

\subsubsection{The reducible locus}

Let $\eis\subset P$ be the reducibility ideal. We work with
Krull dimension. Let $\Gamma$ be the maximal abelian pro-$p$
quotient of $\G$ modulo the closed subgroup generated by
Frobenius at $Z$, and put $m=\operatorname{rank}_{\Z_p}\Gamma$.
There is no inertia to include at $Z$ since $p\nmid q_w-1$.
We claim that
\begin{equation}\label{C:wal}
                         m\le d-1 .
\end{equation}
Indeed, by class field theory even before imposing
the Frobenius relations the rank is $d$ minus the $p$-adic
rank of the units. If $d\ge2$ there is a nontorsion unit.
Its image in a single completion above $p$ is still
nontorsion. If $d=1$, the parity assumption gives a place
$w\in Z$. Frobenius there has infinite order in the
cyclotomic $\Z_p$-extension, so killing it gives $m=0$.

With the usual idempotents of $c$ put
\[
 a(g)=\tfrac12(t(g)-t(cg)),\quad
 d_0(g)=\tfrac12(t(g)+t(cg)),\quad
 x(g,g')=a(gg')-a(g)a(g').
\]
They recover the two diagonal entries and the product of the
upper right entry at $g$ and lower left entry at $g'$ in any
realization in which $c=\operatorname{diag}(-1,1)$. The ideal
$\eis$ is generated by all the $x(g,g')$. 

\subsubsection{A projective space of extensions}

We use a projective morphism to keep track of the choice of
an extension while varying the trace. In particular no
choice of a line in the space of residual extensions has to
be preserved in passing between irreducible components.

\begin{lem}\label{C:chart}
There is a projective surjection $\pi:X\to\Sp P$ which
is an isomorphism outside $V(\eis)$. The closed fibre
parametrizes lines in $V$. Over the entire reducible locus
the morphism is a projective space bundle of relative
dimension $d-1$. At a closed point of the closed fibre
corresponding to a line $[b]$, the completed local ring
is $R_b$, using the unramified coefficient extension for
the residue field of the point.
\end{lem}
\begin{proof}
Use the universal Cayley--Hamilton algebra of
\cite[Theorems~2.2.10--2.2.11]{WWE}, base changed to $P$,
and denote it by $D$. Mazur's finiteness hypothesis follows
from class field theory for finite extensions of $F$ with
the given ramification set. Thus $D$ is finite over $P$ and
spanned by the images of group elements. The idempotents
$e_\pm=(1\pm c)/2$ give a generalized matrix algebra
\cite[Example~3.1.7 and Theorem~3.2.2]{WWE}
\[
                D=\begin{pmatrix}P&B\\ C&P\end{pmatrix},
      \qquad B=e_-De_+,\quad C=e_+De_- .
\]
Indeed each idempotent has trace one and determinant zero.
Applying Cayley--Hamilton to $e_\pm g$ and multiplying by
$g^{-1}$ gives $e_\pm g e_\pm=t(e_\pm g)e_\pm$.
The two off-diagonal products are given by the same pairing
$\langle\, ,\,\rangle:B\times C\to P$, by cyclicity of the
trace. Its image is $\eis$, by the formula for $x(g,g')$.
Associativity gives
\begin{equation}\label{C:pair}
      \langle b_0,c_0\rangle b_1
                 =\langle b_1,c_0\rangle b_0
         \quad (b_0,b_1\in B,\ c_0\in C).
\end{equation}

Take $X=\operatorname{Proj}\operatorname{Sym}_P B$,
parametrizing invertible quotients of $B$. Where a pairing
is a unit, \eqref{C:pair} makes $B$ free of rank one. On any
chart where the image of $b_0$ trivializes the quotient,
write $l:B\to A$ for the quotient coordinate over a
$P$-algebra $A$, with $l(b_0)=1$. Send the upper right
entry through $l$ and the lower left entry through
$c_0\mapsto\langle b_0,c_0\rangle$. This preserves
multiplication because \eqref{C:pair} gives
\[
           l(b_1)\langle b_0,c_0\rangle=\langle b_1,c_0\rangle .
\]
It gives a matrix representation with the specified trace
and determinant. Changing trivialization amounts to diagonal
conjugation.

Over $k$ the pairing is zero. The dual of $B/\mP B$
identifies with $V$. In fact any linear functional, including
zero, gives an upper triangular representation by taking
lower entry zero. The group has finite image in the units
of $D/\mP D$, so the resulting cocycle is continuous.
Conversely every normalized cocycle gives such a representation
by the universal property. These operations are inverse
and linear since the images of the group span the algebra.
This proves the assertion on the closed fibre. On Artin
local lifts of a chosen point, first diagonalize $c$ with
the two idempotents and then normalize the chosen upper
entry to one. These are strict changes of basis if we start
with the normalized residue. The remaining ambiguity is
scalar. Conversely the lower entry is forced by multiplication
with $b_0$. Thus the chart represents exactly the unframed
problem on these rings, which proves the assertion on
completions. At a point with finite residue extension use
its rational lift after the corresponding unramified
extension, which is \'etale with unchanged completed local
ring at that lift.

It remains to show that the image contains the reducible
locus. In fact
\[
                       P/\eis\simeq\OO[[\Gamma]] .
\]
The character lifting $1$ determines the other by the
determinant and must be trivial at the places of $Z$, by
the distinct roots in \eqref{C:tame}. Conversely every such
character gives the required trace. Put $A=P/\eis$ and
denote by $\delta$ the ratio of the two characters over $A$,
with the lift of $\chi$ in the numerator. The equality
$h=d$ and the Euler characteristic in Lemma~\ref{C:k2} give
\[
                        H^2(\G,k(-1))=0 .
\]
Thus every basis of $V$ lifts to normalized cocycles with
coefficients in $A(\delta)$. Indeed, lift successively modulo
powers of the maximal ideal of $A$. Each obstruction lies
in a direct sum of copies of this degree-two group, and
normalization at $c$ is unique. The resulting triangular
representations give $d$ functionals on $B/\eis B$ forming
a basis of the dual modulo the maximal ideal. Hence
$B/\eis B\simeq A^d$. To see this, lift a dual basis of
the source modulo the maximal ideal. It generates by
Nakayama's lemma and the matrix of pairings is invertible.
Projectivizing proves the bundle assertion and surjectivity.
\end{proof}

We will also use the construction over another totally
real field and with other trace conditions. The construction,
the isomorphism on the irreducible locus and the description
of the closed fibre use only the distinct characters separated
by $c$ and equations on the pseudorepresentation. In particular
a trace over a complete discrete valuation ring that is
irreducible over the fraction field gives a point over that
field, hence over the ring by properness. Trivializing the
quotient gives a lattice with nonsplit reduction in the
chosen direction.

\begin{lem}\label{C:redbound}
For $b\ne0$ we have
\[
 \dim P/(\varpi,\eis)\le m,\qquad
 \dim R_b/(\varpi,\eis)\le h+m-1 .
\]
\end{lem}
\begin{proof}
The first assertion follows from the description of $P/\eis$.
By Lemma~\ref{C:chart} the closed fibre of $P\to R_b$ is a
power series ring in $h-1$ variables over the residue field
of the point. Now apply the local dimension inequality.
\end{proof}

\subsubsection{Connectedness}

For a Noetherian local ring $A$ write $\cdim A$ for the minimum
dimension of the intersection of two nonempty unions of
irreducible components covering $\Sp A$. This number equals
$\dim A$ when the spectrum is irreducible.

\begin{lem}\label{C:dimensions}
For every $b\ne0$, every component of $\Sp R_b$ has dimension
at least $1+2d$ and
\[
                        \cdim R_b\ge 2d .
\]
If we add $j$ equations, each component of the result has
dimension at least $1+2d-j$.
\end{lem}
\begin{proof}
Put $M=\ad^0\rb_b$. At $w\in Z$ put $L_w\subset H^1(F_w,M)$
for the tangent space to the specified local condition.
We have
\[
  h^0(F_w,M)=h^2(F_w,M)=1,\qquad
  h^1(F_w,M)=2,\qquad \dim L_w=1 .
\]
Indeed $M$ has local characters $1,\omega,\omega^{-1}$.
Apply duality and the local Euler characteristic, then
subtract the two changes of frame from the three parameters
of Lemma~\ref{C:smooth}. Write
\[
   \theta:H^1(\G,M)\longrightarrow
        \bigoplus_{w\in Z} H^1(F_w,M)/L_w,\qquad
   \lambda:H^2(\G,M)\longrightarrow
        \bigoplus_{w\in Z} H^2(F_w,M).
\]
The important point is that $\lambda$ is onto. In fact
Poitou--Tate gives exactness at the middle term of
\[
 H^2(\G,M)\longrightarrow\bigoplus_{v\in S}H^2(F_v,M)
     \longrightarrow H^0(\G,M^\vee(1))^\vee .
\]
The summand at any one place above $p$ already maps onto
the last space by local duality and injectivity of restriction
on invariants. It can therefore absorb the sum of any
prescribed local obstructions at $Z$. There is no condition
to preserve above $p$.

The tangent dimension of $R_b$ is $g=\dim\ker\theta$.
We claim that a minimal presentation over $\OO$ needs at
most
\[
                     \dim\ker\lambda+\dim\coker\theta
\]
relations. We give the obstruction argument because retaining
one dimension here is useful. For a small extension with
kernel $I$ killed by the maximal ideal, the obstruction to
lifting the global representation with fixed determinant is in
$H^2(\G,M)\otimes I$. It is represented by the multiplicative
error of continuous matrix lifts with that determinant. Such
lifts of individual matrices exist since $p$ is odd.
The obstruction restricts to zero at $Z$ by formal smoothness.
Killing in $I$ its coefficients in a basis of $\ker\lambda$
therefore allows a global lift. For the new kernel $I_1$,
compare this lift with local lifts satisfying the conditions
at $Z$. The discrepancies modulo $L_w$ give an element of
$\coker\theta\otimes I_1$. Killing its coefficients permits
altering the global lift by a cocycle to meet all the local
conditions. Here the local lifts of a fixed representation
form a torsor under the local tangent space up to changes
of frame reducing to the identity, as is also seen directly
in Lemma~\ref{C:smooth}.

To see the relation count, write
$R_b=D/J$, $D=\OO[[X_1,\ldots,X_g]]$, with maximal ideal
$\m_D$ in $D$. Apply the preceding argument to
\[
 D/(\m_D J+\m_D^n)\longrightarrow D/(J+\m_D^n)
\]
for $n$ sufficiently large. Its kernel is $J/\m_D J$ by
Artin--Rees. Use the universal representation on the right.
The entire kernel must be killed to allow a lift. Indeed a
lift induces a map from $D$ killing $J$, differing from the
natural map on the variables by elements of the surviving
kernel. The two maps agree on $J$, since minimality gives
$J\subset(\varpi)+\m_D^2$. Thus the kernel has dimension
at most the claimed bound.

Each summand in the targets of $\theta,\lambda$ has
dimension one. Since $\lambda$ is onto, the number of
variables minus the bound on the number of relations is
\[
 \dim\ker\theta-\dim\coker\theta-\dim\ker\lambda
             = h^1(\G,M)-h^2(\G,M)=2d .
\]
The last equality is the global Euler characteristic
formula. There are no global invariants and every complex
conjugation has a two-dimensional negative eigenspace on
$M$. The dimension bounds follow from the principal ideal
theorem. The connectedness bound follows by applying
\cite[Theorem~2.4]{BR} to this presentation in the regular
local ring $D$.
\end{proof}

We will use
\begin{equation}\label{C:margin}
                  2d-1>h+m-1 ,
\end{equation}
which follows from $h=d$ and \eqref{C:wal}.

\begin{rem}\label{C:rankbound}
The exclusion involving $K_2$ in Theorem~\ref{C:main} can
be weakened to
\[
           \dim_{\F_p}\big(K_2(\OO_F)/p\big)+m<d .
\]
Indeed the proof of Lemma~\ref{C:k2} bounds the kernel of
localization by the first summand. Thus $h+m<2d$, which
is exactly \eqref{C:margin}. The projective morphism is still
surjective in Lemma~\ref{C:chart}, even if the bundle
assertion is dropped. Indeed the characteristic-zero points
with values in finite extensions of the coefficient field
are dense in $\Sp\OO[[\Gamma]]$. Split the finite torsion
subgroup in characteristic zero and vary the free generators
in $1+\varpi\OO$, using the power series identity theorem.
The group ring is $\OO$-torsion free. At such a point the
ratio $\delta$ is odd, so $h^1(\G,\delta)\ge d$ by global
Euler characteristic. Normalize a nonzero cocycle class
at $c$ and scale to have integral values, one of them a
unit. The corresponding upper triangular representation
gives a point of $X$. Now use properness. The other uses
of Lemma~\ref{C:k2} at $Z$ require only the exclusion on
residue cardinalities.

For example if $d\ge2$ and $Z$ is nonempty then $m\le d-2$.
Before imposing the Frobenius relations the rank is at most
$d-1$ by the unit argument. A Frobenius at $Z$ has infinite
order in the cyclotomic $\Z_p$-extension, so the relations
decrease the rank at least once more.
\end{rem}

\subsection{Soluble restriction and the automorphic locus}\label{C:patch}

The point of the auxiliary field below is that we impose
\eqref{C:tame} over $F$ and use a much larger deformation
problem over the auxiliary field. Connectedness and the
bound on the space of extensions are needed only over $F$.

\subsubsection{One extension for all the curves}

\begin{lem}\label{C:auxfield}
There is a totally real soluble Galois extension $F'/F$,
of even absolute degree, in which every place above $p$
splits completely, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The residue cardinalities above $Z$ are one modulo $p$.
\item Let $\rho_0$ be any two-dimensional representation
over a field of characteristic $p$ with determinant
$\chi=\omega^{-1}$ and with the traces \eqref{C:tame} modulo
$p$ at $Z$. Its restriction to every decomposition group
of $F'$ above $Z$ is trivial.
\end{enumerate}
\end{lem}
\begin{proof}
For $w\in Z$ put $K=F_w$, let $K_0/K$ be unramified of
degree $p-1$, and take
\[
                      K_1=K_0(\pi_w^{1/p})
\]
for a uniformizer $\pi_w$ of $K$. The field $K_0$ contains
the $p$-th roots of unity. The two characters $1,\chi$
are distinct at $w$. The trace and determinant give them
as the two local constituents, so after a choice of basis
inertia is upper unipotent. It factors through the quotient
of order $p$ of tame inertia. A Frobenius lift fixing
$\pi_w^{1/p}$ has distinct eigenvalues $1,q_w^{-1}$, so
its $(p-1)$-st power acts trivially. This power supplies a
Frobenius lift over $K_1$ and the inertia of $K_1$ also
acts trivially. This proves the required local assertion.

If $Z$ is nonempty, realize the unramified degrees by a
tower of cyclic extensions of prime degrees with product
$p-1$, prescribing the unramified extension of that degree
at every place over $Z$ at each step. Then prescribe the
indicated cyclic extensions of degree $p$. At every step
require splitting of the places over $p$ and of the real
places. These are simultaneous local prescriptions in the
prime-degree Grunwald--Wang theorem, without the exceptional
case. Take the normal closure over $F$. It is soluble,
since the conjugates at each stage form an abelian extension
over the normal closure of the preceding stage. It remains
totally real and split above $p$. Its completions over $Z$
contain the required local extensions. For $Z$ empty take
$F'=F$, which then has even degree.
\end{proof}

We will also use the following irreducibility observation.
An absolutely irreducible representation as above stays
absolutely irreducible over $F'$ if its residual
semisimplification is $1\oplus\chi$. This includes both
representations on characteristic-$p$ curves, with reduction
at the closed point, and representations in characteristic
zero. Indeed filter the soluble extension into cyclic steps
of prime degree. If irreducibility fails at the first such
step, the group permutes the invariant lines for the subgroup.
If the subgroup acts by scalars, the cyclic quotient supplies
a common eigenline. Otherwise the two lines must be interchanged
and the representation has a nontrivial quadratic self-twist.
Reducing traces gives the same self-twist of $1+\chi$. This
is impossible since $p$ is odd and $\chi$ has order $p-1$
even on inertia at every place above $p$. This argument also
excludes dihedral representations over $F'$.

\subsubsection{Two Hecke algebras}

We use the completed Hecke algebras of \cite[\S3]{Pan},
with trivial central character, at the maximal ideals with
spherical eigenvalues $1+q_v$ modulo $\varpi$. These ideals
occur since the constant functions on definite quaternion
algebras have the indicated eigenvalues. In both cases the
algebra is definite and split at the places over $p$.
\begin{itemize}
\item Over $F$ take the quaternion algebra ramified at all
real places and precisely at $Z$ among the finite places.
This uses the parity of $d+\#Z$. Take maximal compact level
away from $p$, in particular the units of the maximal order
at $Z$. Denote the localized completed Hecke algebra by
$\Tot$.
\item Over $F'$ take the algebra ramified at the real places
alone. At the places $Z'$ above $Z$ take Iwahori level and
at all other finite places away from $p$ take maximal compact
level. Denote the resulting algebra by $\Tot'$.
\end{itemize}
In each case use the spherical generators outside the places
over $p$ and $Z$. Write $P'$ for the pseudodeformation ring
over $F'$ with determinant $\eps^{-1}$, unramified outside
$p,Z'$, and with trace two on inertia at $Z'$. This is
$R^{\mathrm{ps},1}$ in \cite[\S4.1]{Pan}. Restriction of
the universal trace gives a local map $P'\to P$ because the
inertia conditions follow from \eqref{C:tame}. Define
\[
       \mathcal I'=\ker(P'\longrightarrow\Tot'),\qquad
       \mathcal I=\mathcal I' P .
\]
Thus $V(\mathcal I)$ is the closed locus in $\Sp P$ on
which restriction to $F'$ factors through the Hecke algebra
over $F'$. We call its primes \emph{pro-modular over $F'$}.

The restriction map $P'\to P$ is finite. To see this,
reduce modulo the maximal ideal of $P'$. At a geometric point
of this fibre the semisimple representation restricts to
$1\oplus\chi$ on $G_{F'}$. Indeed restriction to this normal
subgroup preserves semisimplicity, and the two constituents
are determined by the trace. They are distinct since the
places over $p$ split, and both are invariant under $G_F$.
Their lines are therefore stable under $G_F$. The two
characters differ from $1,\chi$ by characters of the
finite quotient, so every trace takes a value algebraic
over $k$. The trace differences from the residual values
belong to the maximal ideal of the local ring and hence
vanish at this point. Since they topologically generate
the maximal ideal modulo $\varpi$, the closed fibre has
dimension zero. Completeness gives finiteness.

\begin{lem}\label{C:hecke}
The natural surjection $P\to\Tot$ annihilates $\mathcal I$
and $\dim\Tot/\varpi\ge2d$.
\end{lem}
\begin{proof}
At finite level over $F$, a characteristic-zero eigensystem
comes either from a reduced-norm character or by
Jacquet--Langlands from a cuspidal Hilbert eigenform of
parallel weight two. At $w\in Z$ the local factor with
maximal-order unit invariants is an unramified character of
the reduced norm. Trivial central character leaves the two
signs. In both cases the local trace is an unramified
quadratic or trivial twist of $1+\eps^{-1}$, and only the
positive sign can survive the localization, as
$1+q_w\ne0$ in $k$. Thus \eqref{C:tame} holds on this
localization. The spherical operators are the traces in
the finite-level construction of \cite[\S3.3]{Pan}.

For each cuspidal system the representation remains
irreducible on $G_{F'}$ by the observation above. Soluble
base change gives a cuspidal system over $F'$ with the
restricted traces \cite[Lemma~2.2.2]{blggt}. At $Z'$
a special parameter remains an unramified twist of a
special parameter and has Iwahori invariants. Away from
$p,Z'$ an unramified parameter stays unramified, also
where $F'/F$ ramifies. At the real places it has weight
two. Thus it transfers to the indicated definite algebra
over $F'$ and occurs at some finite level at $p$ in
$\Tot'$. Reduced-norm characters likewise restrict by
the norm and give reduced-norm characters. Consequently
all these eigensystems kill $\mathcal I$.

The assertions on traces and on $\mathcal I$ pass to the
completed algebra. Indeed at each sufficiently deep finite
level the module of functions is torsion free, its reduction
gives the functions modulo $\varpi^n$, and the spherical
operators act semisimply in characteristic zero. The finite
level identities therefore hold integrally and on every
reduction. Taking the inverse limit gives the claim, with
surjectivity by the spherical generators. Finally each
component of $\Tot$ has dimension at least $1+2d$ by
\cite[Theorem~3.6.1]{Pan}. Its hypotheses in
\cite[Theorem~3.5.5]{Pan} allow any definite algebra split
at $p$ and the extra exclusion there concerns $p=3$.
\end{proof}

\subsubsection{The local assertion on the closed locus}

\begin{prop}\label{C:nice}
Let $\qq$ be a prime of $P$ pro-modular over $F'$,
of characteristic $p$ with $\dim P/\qq=1$. Suppose the
associated representation over $\overline{k(\qq)}$ is
irreducible. Then $\mathcal I P_\qq$ is nilpotent.
\end{prop}
\begin{proof}
Let $\qq'$ be the inverse image of $\qq$ in $P'$. It
contains $\mathcal I'$ and has $\dim P'/\qq'=1$ by
finiteness of restriction. Its representation is the
restriction to $F'$, absolutely irreducible by the preceding
observation. Apply the construction following
Lemma~\ref{C:chart} over $P'$ to the normalization of
$P'/\qq'$, a complete discrete valuation ring with finite
residue field. We obtain a lattice of the representation
over its fraction field, with nonsplit upper triangular
reduction.

We check \cite[Definition~4.1.4]{Pan} for the prime of
$\Tot'$ corresponding to $\qq'$. The lattice and its
nonsplit reduction give the first two conditions. A quadratic
self-twist was excluded above. By Lemma~\ref{C:auxfield} the
representation is trivial at every place in $Z'$, so on
the lattice it is exactly the trivial lift required in the
last condition. Also $F'$ has even degree and $p$ splits
completely there. The determinant $\eps^{-1}$ is totally
odd, unramified away from $p$ and one modulo $\varpi$
on Frobenius at $Z'$, where $q_{w'}\equiv1\bmod p$.
The tame characters of \cite[\S4.1]{Pan} are all trivial.
Thus \cite[Theorem~4.1.7]{Pan} gives
\[
                     \mathcal I' P'_{\qq'}\quad
                     \text{nilpotent}.
\]
If necessary first take the unramified coefficient
extension for the residue field of the normalization and
the prime defined by the same map to that normalization.
The trace rings and completed Hecke algebras commute with
this extension. For the latter use the modules of functions
at finite level and then pass to the limit under finite
free scalar extension. Nilpotence descends through the
faithfully flat local extension at the chosen prime.
Extending the ideal along $P'_{\qq'}\to P_\qq$ now gives
the assertion. There is no flatness requirement on restriction.
\end{proof}

\subsection{Propagation between residual extensions}\label{C:moving}

We give the argument in detail since the dimension that enters
here differs from that in the ordinary problem. If a
characteristic-$p$ quotient of one of our complete local rings
has larger dimension than its reducible locus, we can choose a
one-dimensional prime in it avoiding the reducible locus.
Indeed take a component of larger dimension, choose a nonzero
element of the reducibility ideal on it and complete the element
to a system of parameters. A one-dimensional component after
killing the other parameters has the required property.

\begin{prop}\label{C:move}
The ideal $\mathcal I$ of $P$ is nilpotent. In particular
$P_{\rm red}$ is a finite $\Tot'$-algebra via restriction.
\end{prop}
\begin{proof}
Use $X$ of Lemma~\ref{C:chart}. Write $X_1$ for the union of
its irreducible components mapped into $V(\mathcal I)$ and
$X_2$ for the union of the remaining components. Their
images are closed by projectivity.

First $X_1$ is nonempty. Indeed $\dim\Tot/\varpi\ge2d$
by Lemma~\ref{C:hecke}, whereas the reducible locus there has
dimension at most $m$. Choose a one-dimensional prime off
this locus. Its preimage $\qq$ in $P$ is pro-modular over
$F'$ by the same lemma. Proposition~\ref{C:nice} implies that
every component through a point above $\qq$ maps into
$V(\mathcal I)$, since the generic point of its image is
a generalization of $\qq$. There is such a point by
Lemma~\ref{C:chart}.

Suppose $X_2$ is nonempty. Each nonempty closed subset of
$X$ meets the closed fibre, since its image is closed in
a local scheme. By connectedness of this projective-space
fibre the two unions meet there. Take a closed point of
intersection, corresponding to $[b]$. In the completed
local ring $R_b$ both groups of components are present.
Indeed completion is faithfully flat, so each minimal prime
lifts to a minimal prime and every minimal prime contracts
to one. The two closed inverse images are exactly the
unions of the corresponding components, set-theoretically.
For this last assertion one can use going down for the
flat map, starting with a prime over one of the unions.

By Lemma~\ref{C:dimensions} the intersection in $\Sp R_b$
has dimension at least $2d$. Setting $\varpi=0$ leaves
dimension at least $2d-1$. By Lemma~\ref{C:redbound} and
\eqref{C:margin} it cannot be contained in the reducible
locus. Thus the closed image
\[
               \pi(X_1\cap X_2\cap V(\varpi))
\]
in $\Sp P$ contains a point outside $V(\eis)$. Choose in
this image a one-dimensional prime $\qq$ still outside
$V(\eis)$ by the parameter argument above. This prime
is pro-modular over $F'$ by $X_1$. But then
Proposition~\ref{C:nice} excludes any component of $X_2$
above it, a contradiction.

Thus $X=X_1$. Surjectivity of $\pi$ gives the assertion
on the ideal, and finiteness follows from that of $P'\to P$.
\end{proof}

\subsection{Classicality}

We explain a direct way to make the ordinary character
calculation in the mixed argument of \cite[\S\S3--4]{Die}.
In this section we work over $F'$, with the Hecke algebra
$\Tot'$ and quaternion algebra specified above. We write
$v$ for a place of $F'$ above $p$. It suffices to work
at one such place at a time.
Write $G=\GL_2(\Q_p)$, $N$ for its upper unipotent group,
$n(z)=\left(\begin{smallmatrix}1&z\\0&1\end{smallmatrix}\right)$,
$N_0=N(\Z_p)$ and $\overline B$ for the lower Borel.
Use local reciprocity $\mathrm{Art}$ taking a uniformizer to
geometric Frobenius, so that $\eps\circ\mathrm{Art}(x)=x|x|_p$.
Write $\cS$ for the localized space of continuous quaternionic
forms, with coefficients in $\OO$. On $N_0$-invariants put
\[
  U=\sum_{a\bmod p}\begin{pmatrix}p&a\\0&1\end{pmatrix},
  \qquad D(u)=\begin{pmatrix}u&0\\0&1\end{pmatrix}
                       \quad (u\in\Z_p^\times).
\]

\begin{lem}\label{C:ordinary}
Suppose $t_x$ is a system of global traces on $\cS[1/p]$
coming from an absolutely irreducible $\rho_x$. Enlarge
the finite coefficient field to contain the data.
Suppose there is a nonzero vector in its eigenspace fixed
by $N_0$ on which $U$ and $D(u)$ act by $\mu_1(p)$ and
$\mu_1(u)$ for a continuous unitary character $\mu_1$ of
$\Q_p^\times$. Then the character $\psi_1$ with
$\psi_1\circ\mathrm{Art}=\mu_1$ occurs as a subcharacter
of $\rho_x|_{G_{F'_v}}$.
\end{lem}
\begin{proof}
We first recall the finite-level identities, as in
\cite[Lemma~3.4]{Die}. Use level $I_c$ at $v$ given by
upper unipotent reduction modulo $p^c$, $c\ge1$, and
sufficiently small level at the other places over $p$.
For $t_p=\operatorname{diag}(p,1)$ the intersection
$I_c\cap t_p I_c t_p^{-1}$ has index $p$ in $I_c$, with
representatives $n(a)$, $a\bmod p$. Thus $U$ is the usual
double coset operator and preserves the level. The $D(u)$
normalize $I_c$ and commute with $U$ on its invariants.
On the ordinary summand,
where $U$ acts invertibly, use $U$ and $D(u)$ to define
the character $\Psi_1$ of $G_{F'_v}$ by reciprocity. Indeed
the unit group of the finite $\OO$-algebra generated on
that summand is profinite. Set $\Psi_2=\eps^{-1}\Psi_1^{-1}$.
For the global trace $t$ one has $t|_{G_{F'_v}}=\Psi_1+\Psi_2$
and
\begin{align}\label{C:ordid}
 t(\sigma\tau g)-\Psi_1(\sigma)t(\tau g)
      -\Psi_2(\tau)t(\sigma g)
      +\Psi_1(\sigma)\Psi_2(\tau)t(g)=0
\end{align}
for $\sigma,\tau\in G_{F'_v}$ and $g\in G_{F'}$.

Here are details on the normalization. The identities can
be checked in characteristic zero by torsion freeness.
Norm characters have $U$-eigenvalue $p$ times a unit.
For a cuspidal constituent the ordinary invariants inject
into the unnormalized $N$-coinvariants. Indeed a vector in
the kernel is killed by averaging over $n(p^{-j}\Z_p)$
for large $j$, hence by $U^j$, which on $N_0$-invariants
is this average times $p^j\operatorname{diag}(p^j,1)$.
On the coinvariants $U$ is $p\operatorname{diag}(p,1)$.
In normalized smooth principal series with characters
$\lambda_1,\lambda_2$, the two pairs of eigenvalues there
are $p^{1/2}\lambda_i(p),\lambda_i(u)$. In a special
representation twisted by $\lambda\circ\det$ the pair is
$\lambda(p),\lambda(u)$. Supercuspidals have zero
coinvariants. Thus at most one line is ordinary, since
in principal series the two roots have product $p$.
The operators on the ordinary part act by scalars on
each local factor.

The resulting ordinary character is a subcharacter
at $v$, as in \cite[Theorem~2]{Wiles}. We recall a direct
argument using $p$-adic local--global compatibility
\cite{Saito,Ski} for the finite-level forms.
In the cohomological normalization the indicated root and
unit character select the slope-zero line of the
Weil--Deligne module. In the special case this is the
kernel of monodromy. Over a finite extension giving
semistability, the line has Newton number zero and
nonnegative Hodge number, since the weights are $0,1$.
Weak admissibility forces equality. The line is stable
under descent and gives a character of weight zero with
precisely the stated reciprocity character. In an upper
triangular basis with this character first, the product
$(\rho(\sigma)-\Psi_1(\sigma))(\rho(\tau)-\Psi_2(\tau))$
is zero. This proves \eqref{C:ordid} on each constituent.

Scale the vector of the lemma into $\cS$ with nonzero
reduction. Its reduction modulo $\varpi^m$ is fixed by
$I_c$ for $c$ sufficiently large, by continuity and
$N_0$-invariance. At the other places one can take
arbitrarily deep level. Finite-level functions with trivial
central character lift modulo $\varpi^m$ simply by lifting
their values, and the ordinary projector $\lim_{j}U^{j!}$
commutes with reduction. The reductions thus belong to
the finite-level ordinary summands. All global traces act
there as on the original vector modulo $\varpi^m$, by
continuity from the spherical operators. Since some value
of the vector is a unit we can read off the two identities
modulo every $\varpi^m$, and hence for $t_x,\psi_1$ and
$\psi_2=\eps^{-1}\psi_1^{-1}$.

Finally the matrices $\rho_x(g)$ span the matrix algebra
by absolute irreducibility. The trace pairing and
\eqref{C:ordid} give
\[
  (\rho_x(\sigma)-\psi_1(\sigma))
             (\rho_x(\tau)-\psi_2(\tau))=0 .
\]
The image of any nonzero second factor consists of
$\psi_1$-eigenvectors. If all second factors vanish, the
local trace identity gives $\psi_1=\psi_2$, and the result
is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{C:main}]
The trace of $\rho$ defines a point of $P$ over the
integers of a finite coefficient extension. By
Proposition~\ref{C:move} its restriction to $F'$ factors
through $\Tot'$. This restriction is absolutely
irreducible, and since $p$ splits completely the hypotheses
at $p$ are unchanged. In what follows write $\rho_v$ for
its restriction at $v\mid p$.
The corresponding eigenspace in $\cS[1/p]$ is nonzero.
Indeed applying the projective generator of the residual
block to completed homology gives a faithful finite
$\Tot'$-module \cite[Corollary~3.5.10]{Pan}, with nonzero
fibre there. Passing to the fibre commutes with applying
the projective generator, by exactness and finite generation
of the ideal, and duality gives the assertion as in
\cite[proof of Corollary~3.5.12]{Pan}.

By local--global compatibility the centres of the local
blocks act at the points given by the restrictions of the
trace. We use \cite[Lemmas~3.1--3.2]{Die}. Although
the global field there is abelian over $\Q$, the first lemma
is local for a product of copies of $\GL_2(\Q_p)$ and the
second uses strong approximation for the norm-one group.
Both apply here by the splitting at $p$ and
\cite[Theorem~3.5.5]{Pan}. The eigenspace has finite length
and after extending coefficients contains an irreducible
completed tensor product of local factors $\Pi_v$. No
factor is a character through the determinant. Otherwise
strong approximation for the norm-one group at $v$ would
give functions factoring through reduced norm, contrary
to global irreducibility. Where $\rho_v$ is irreducible
the regular de Rham hypothesis gives dense locally
algebraic vectors in $\Pi_v$.

Suppose $\rho_v$ is reducible. Then $\Pi_v$ is a quotient
of a continuous unitary principal series
\[
  I(\mu)=\bigl(\Ind_{\overline B}^G
                         \mu_1\otimes\mu_2\bigr)_{\cts},
                    \qquad \mu_1\mu_2=1 ,
\]
using unnormalized induction. By fixing vectors in the
other factors we have a nonzero continuous $G$-map from
$I(\mu)$ to the eigenspace. Consider the section supported
on $\overline B N_0$ with $f(n(z))=\mathbf1_{\Z_p}(z)$.
Its translates span a dense subspace. Translations and
dilations give multiples of the indicators of all balls
in the affine chart of $\mathbf P^1(\Q_p)$, and a Weyl
translate gives the same assertion in the other chart.
Approximation on two disjoint compact open pieces now
gives density. In particular $f$ has nonzero image.
It is fixed by $N_0$ and has the two eigenvalues of
Lemma~\ref{C:ordinary}, since
\[
      n(z)\begin{pmatrix}p&a\\0&1\end{pmatrix}
           =\begin{pmatrix}p&0\\0&1\end{pmatrix}n((z+a)/p)
\]
and precisely one term contributes when $z\in\Z_p$.

Consequently $\mu_1$ comes from a subcharacter $\psi_1$
of $\rho_v$. This is where nonsplitting is used. It
forces $\psi_1$ to be the character of smaller Hodge--Tate
number by \cite[Lemma~2.1]{Die}. Write $h_1<h_2$ for the
two numbers. The algebraic exponents of $\mu_1,\mu_2$ on
units are $-h_1,1-h_2$, in decreasing order since
$h_2-h_1\ge1$. Thus locally algebraic vectors are dense
in $I(\mu)$, by \cite[Lemma~2.2]{Die}. Concretely, the
algebraic factor consists of homogeneous polynomials of
degree $h_2-h_1-1$ in the first row times $\det^{1-h_2}$.
On compact open charts one uses a nonvanishing such section
and approximates its continuous multipliers by locally
constant functions. Density passes to $\Pi_v$.

Taking tensors gives a nonzero locally algebraic vector
in the global eigenspace. Such vectors are classical
quaternionic forms with algebraic coefficients. Global
irreducibility excludes norm characters, and
Jacquet--Langlands gives the required cusp form over $F'$.
The determinant supplies the odd polarization.
Soluble descent \cite[Lemma~2.2.2]{blggt} now gives modularity
over $F$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{C:abelian}]
In (a) suppose a restriction at $v\mid p$ splits. Its
two characters are finite on inertia after removing powers
$1,\eps^{-1}$, since $F_v=\Q_p$ and the weights are $0,1$.
Over a totally real field giving modularity we may make a
further soluble totally real base change to kill these finite
inertia characters. For example adjoin
$\Q(\zeta_{4p^a})^+$ for $a$ large. Its inertia at $p$ maps
isomorphically to $(\Z/p^a)^\times$ via the lift acting
trivially on $\zeta_4$. This suffices by local reciprocity.
Nonzero monodromy persists at a place above $Z$, so the
base change remains cuspidal, is non-CM and has a
square-integrable finite component.

At the chosen place over $v$ the two characters are now
unramified and unramified times $\eps^{-1}$, respectively.
The form is unramified there by \cite{Saito,Ski}, and the
two Frobenius roots have valuations zero and the valuation
of the residue cardinality. Its Hecke eigenvalue is therefore
a unit. The local indecomposability theorem
\cite[Theorem~5.6]{Zhao} applies to this parallel weight-two
form at this one place. It contradicts splitting even on
inertia. No ordinarity at the other places over $p$ is
required.

In (b) the dual Tate factor has weights $0,1$.
At a place where it is reducible, nonsplitting follows
from \cite[Lemma~6.4]{Die}. The proof there uses
$F_v=\Q_p$, independent of whether $F/\Q$ is abelian.
It treats purely toric reduction by monodromy and the
potentially good case by \cite[Theorem~5.2]{Zhao} on the
individual ordinary factor. Both cases of the corollary
now follow from Theorem~\ref{C:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{C:anylevel}]
We first check what can happen away from $p$. Take $p\ge5$
with $p\nmid q_w(q_w^2-1)$ for $w\in B$, and keep only those
places $w$ where $\rho$ is ramified. In a lattice with
reduction an extension of $1$ by $\omega^{-1}$ the local
reduction is split, by $H^1(K_w,k(-1))=0$. Thus the inertia
image is pro-$p$. It comes from tame inertia. The eigenvalues
of a generator are permuted by raising to $q_w$, and reduce
to one. They have order dividing $q_w^2-1$ and so equal
one. The nonzero nilpotent part $N$ satisfies
$\Phi N\Phi^{-1}=q_w N$ for arithmetic Frobenius $\Phi$.
The ratio of the two eigenvalues of $\Phi$ is therefore $q_w$.
Their product is $q_w^{-1}$ and their sum reduces to
$1+q_w^{-1}\ne0$. Thus they are $1,q_w^{-1}$, with the
positive sign, and \eqref{C:tame} holds at every retained place.

Choose two distinct positive rational primes $\ell_1,\ell_2$
unramified in $K$ and one modulo eight and modulo every
rational prime below $B$. The three fields
\[
 K(\sqrt{\ell_1}),\qquad K(\sqrt{\ell_2}),\qquad
 K(\sqrt{\ell_1\ell_2})
\]
are totally real quadratic extensions of $K$ split at $B$.
For each remaining $p$ outside a finite set, at least one of
them, say $F$, splits at every place over $p$, since one of
the three quadratic symbols at $p$ is positive. We can
exclude in advance the primes dividing the orders of the
three tame kernels. Now $[F:\Q]$ is even and at least two,
and the places above the retained ramification set give
a set $Z$ of even cardinality, possibly zero. Irreducibility
is preserved by the same quadratic self-twist argument as
above. The local hypotheses at $p$ are unchanged. In case
\textup{(a)} use soluble base change of the form to the
compositum with $F$. Nonzero monodromy persists and excludes
a dihedral form. In case \textup{(b)} use nonsplitting already
over $K$ by \cite[Lemma~6.4]{Die}, as above. Thus
Theorem~\ref{C:main} or Corollary~\ref{C:abelian} gives modularity
over $F$, and quadratic descent \cite[Lemma~2.2.2]{blggt}
gives modularity over $K$.
\end{proof}

\section*{AI disclosure}
During the preparation of this article, the authors used ChatGPT
(OpenAI) as an assistant in mathematical research and manuscript
preparation. Its use included exploring proof strategies, checking
mathematical arguments, investigating possible simplifications,
assisting with computations and verification scripts, checking
references, and drafting and revising portions of the exposition.
AI-generated suggestions and calculations were critically examined
and revised where necessary. The authors take full responsibility
for the mathematical content, proofs, computations, and conclusions
of the article.

\end{document}